\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{Extreme zeta values in clusters of derivative zeros}
\newcommand{\TitleLines}{Extreme zeta values\\ in clusters of derivative zeros}
\newcommand{\ShortTitle}{Extreme values in clusters of derivative zeros}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Var}{Var}

\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\T}{\mathbb T}
\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\oa}[2]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/#1}{#2}}

\usepackage{tikz}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,d}
\newcommand{\area}{\,dA}
\newcommand{\disk}{\mathbb D}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}

\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}

\newcommand{\cL}{\mathcal L}

\newcommand{\cR}{\mathcal R}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\low}{\mathrm l}
\newcommand{\high}{\mathrm h}
\newcommand{\Gau}{\mathcal N}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\Arg}{\operatorname{Arg}}

\newcommand{\He}{\operatorname{He}}
\newcommand{\ts}{\mathsf T}
\newcommand{\law}{\ \Longrightarrow\ }
\newcommand{\cp}{\xrightarrow{\PP}}
\newcommand{\tor}{\mathrm{tor}}
\newcommand{\hgt}{\mathrm{ht}}

\newcommand{\del}{\partial}
\newcommand{\EEp}{\EE_P}

\newcommand{\sgn}{\operatorname{sgn}}
\begin{document}
\frontmatterRMF
\begin{abstract}
Fix $e=1$ for large values or $e=-1$ for small values.
At a zero $w$ of $\zeta^{(k)}$, require $\zeta(w)\ne0$,
$e\log|\zeta(w)|\ge T$ and at least $m-1$ other zeros of the
same derivative within distance $h$, counting multiplicities.
We count such starting zeros in a vertical strip with left edge
$1/2<s<1$. Fix $k,m\ge2$ and set $r=\lceil m/k\rceil$.
For $D\to\infty$ put $T=D^{1-s}/(\log D)^{m+1}$ and
$h=cD^{-(1-s)/(r+1)}$. Take $Y<\Im w\le2Y$, for instance
with $D=(\log Y)^{s/(2m)}$.

Two kinds of cluster compete. In one the complex logarithm
has size $T$ and the zeros nearly coincide on their natural
scale. In the other its size is greater by a factor of order
$(\log D)^{m-r}$ and ordinary spacings at this higher level
suffice. For each kind the count per unit height is
$\exp\{-(C+o(1))D/\log D\}$. We determine both constants
and the value of $c$ where they agree. The proportion of the
second kind increases from zero to one according to a
logistic law in a window of width comparable to $(\log D)/D$
in $c$. The unused part of the radius distinguishes the two
kinds with error probability tending to zero.

At the radius of equal rates the preference changes exactly
once as $s$ increases. We locate the change in
$(1/2,5/8)$ and give the window of order $(\log D)^2/D$
in $s$. For the second derivative and every fixed $m$, the
centre of the window in $c$ is eventually larger for $e=1$. For the third
derivative the ordering reverses between $m=2$ and
$m=7$. The proof for a random
Euler product uses a change of measure on Taylor coefficients,
then a dilation that moves all the zeros together even
at a multiple root. We transfer the counts to zeta and
to sums with completely multiplicative phases.
\end{abstract}
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\small
\tableofcontents
\endgroup
\section{How two zeros can meet}\label{sec:pilot}

Suppose $\zeta''(w)=0$ and $\zeta(w)$ is very large.
How much rarer is it to have another zero of $\zeta''$
close to $w$? One possibility is that two zeros have
almost merged. Another is that the function varies
so rapidly that two well separated zeros, in the natural
units of the function, already meet our distance test.
In this second case the value of the function may be far
larger than we asked for.

Here are the two calculations that lead to this distinction.
Write $g=\log\zeta$ locally and look at the variation
$P(v)$ of $g$ in units to be chosen. The equation to solve is
\[
       \e^{-P}(\e^P)''=(P')^2+P''=0.
\]
For a quadratic $P(v)=a v-zv^2/2$, $z\ne0$, putting a zero
at the origin forces $a=\pm\sqrt z$. The other zero is at
$2a/z$. A disc of radius $c$ about the first zero reaches
the second exactly when $|z|\ge4/c^2$.
Centring the disc halfway between them would give a
different price.

For a cubic $P(v)=a v+bv^2/2-zv^3/6$, it is possible to
make the two zeros coincide. The constant and linear terms
of $(P')^2+P''$ vanish if and only if
\begin{equation}\label{eq:pilot}
          b=-a^2,\qquad a^3=-z/2 .
\end{equation}
The quadratic coefficient $b^2-az=3a^4$ is nonzero.
There are three choices. By varying $a,b$ slightly we can
separate the zeros by an arbitrarily small amount.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
  \foreach \x in {0,7.4}{
    \begin{scope}[shift={(\x,0)}]
      \fill[link!6] (-.55,-1.67) rectangle (3.3,1.67);
      \draw[link!60] (-.55,-1.67) -- (-.55,1.67) node[above] {$s$};
      \draw[ink,thick] (0,0) circle (1.5);
      \draw[ink!60,->] (0,0) -- (1.5,0) node[midway,below] {$h$};
      \fill[ink] (0,0) circle (.052) node[above right] {$w$};
    \end{scope}
  }
  \fill[link] (-1.07,0) circle (.055);
  \draw[link,thick] (-1.5,-.11) -- (-1.5,.11)
            (-1.5,-.08) -- (-1.07,-.08) -- (-1.07,.08);
  \draw[link] (-1.285,-.08) -- (-1.8,-.76) node[left] {$h-h_2$};
  \fill[link] (6.04,0) circle (.055);
  \draw[link,thick] (5.9,-.11) -- (5.9,.11)
           (5.9,-.08) -- (6.04,-.08) -- (6.04,.08);
  \draw[link] (5.97,-.08) -- (5.5,-.76) node[left] {$h-h_2$};
  \node at (0,-2.02) {Compressed pair};
  \node at (7.4,-2.02) {Pair at a higher level};
\end{tikzpicture}
\caption{The same radius test for two starting zeros.
Only $w$ has to be in the shaded strip. The other zero
can be outside it. In both cases $h_2/h$ typically tends
to one, but the two short segments left unused have
different orders of magnitude. Distances and directions
are schematic.}\label{fig:two}
\end{figure}

Neither calculation assigns a probability to its Taylor
coefficients. To see what has to be paid for, take primes
near a large parameter $D$. Differentiating $p^{-w}$
multiplies it by $-\log p$. Adding $R=\log D$ to the
differentiation operator replaces this multiplier by
$\log(D/p)$, of order one for such primes. If a large
logarithm $g$ has small first derivative then
$(\del+R)g\approx Rg$. If the second derivative is also
small on the corresponding scale, then
$(\del+R)^2g\approx R^2g$. Thus if these two shifted
derivatives have the same bound, the resulting bounds
for $|g|$ differ by a factor $R$. In the first calculation the quadratic term survives.
In the second it is the cubic term that sets the scale.
The estimates over the full range of primes justify
this common bound. A restriction on consecutive vanishing
Taylor coefficients will exclude intermediate sizes.

We call the clusters arising from the second calculation
\emph{compressed}. Compression refers to the natural
spacing at that value of the logarithm. Figure~\ref{fig:two}
illustrates why the raw distance between the zeros can
be misleading. We call the other clusters \emph{extended}.
The two terms will always refer to a precise division by
size of the logarithm.

\section{The starting zero and its neighbours}\label{sec:sampling}

Fix integers $k,m\ge2$, $1/2<s<1$, $0<b\le\infty$ and
$\alpha>0$. Set
\[
               r=\lceil m/k\rceil,\qquad
                 k(r-1)<m\le kr,\qquad 1\le r<m .
\]
The meaning of the first inequality will become clear
when we count roots of a polynomial of degree $kr$.

\subsection{The four functions}

The following are the models of \cite[Section~2]{PoulyBranch}.
In all of them we use
\begin{equation}\label{eq:box}
           s\le\Re w\le s+b,\qquad U<\Im w\le U+Y.
\end{equation}
For $b=\infty$ omit the upper bound. The first three
cases will be called estimates in height.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Take $F=\zeta$, $\alpha=1$ and $U=Y\to\infty$,
or one of the intervals below.
\item Let $f$ be any completely multiplicative function
of modulus one. Take
\[
       F(w)=\sum_{n\le X}d_\alpha(n)f(n)n^{-w},
       \qquad \sum_{n\ge1}d_\alpha(n)n^{-w}=\zeta(w)^\alpha
                                      \quad(\Re w>1),
\]
using the power positive on the real axis to the right of one.
Assume $X,Y\to\infty$, $X\ge Y^\eps$,
$Y\ge X^{2(1-s)+\eps}$ for some fixed $\eps>0$.
Here $U$ is arbitrary.
\item With the same choice of phases take
\[
    F(w)=\exp\left(\alpha\sum_{p^d\le Y^{\delta_0}}
                       \frac{f(p)^d}{d p^{dw}}\right),
            \qquad 0<\delta_0<1/2
\]
for fixed $\delta_0$, arbitrary $U$ and $Y\to\infty$.
Here and below $p$ denotes a prime in sums over $p$
and $d$ ranges over positive integers.
\item On the product of circles with independent uniform
coordinates $\omega_p$ take $F=\exp g$, where
\begin{equation}\label{eq:euler}
 g(w)=\alpha\sum_{p,d}\frac{\omega_p^d}{d p^{dw}},
        \qquad \Re w>1/2 .
\end{equation}
For $d=1$ local uniform convergence holds almost surely
by the martingale inequality for the area $L^2$ norm
on rectangles and the submean inequality on smaller
rectangles. Indeed the sum of expected squared norms
is finite on each rectangle compactly inside the half-plane.
Use a countable exhaustion. The other terms converge
absolutely there. Vertical translations preserve the law.
We take $Y=1$ and any $U$ in this model, called the torus.
\end{enumerate}

For zeta the following additional choices are allowed
by the estimates in Section~\ref{sec:primes}.
Here $U\ge Y\to\infty$ and $\eps>0$ is fixed.
\begin{itemize}
\item One may take $Y\ge U^{2\nu(1-s)+\eps}$,
$\nu=1273/4053$.
\item Under the Lindel\"of hypothesis take $Y\ge U^\eps$.
Under the Riemann hypothesis take instead
$Y\ge(\log U)^B$ with fixed $B>4(1-s)/(2s-1)$.
\item As $V,Y_0\to\infty$, $Y_0\le V$, for $V\le U\le2V$
one may take all $Y_0\le Y\le V$ outside a single exceptional
set of origins $U$ of measure $O(VY_0^{-\epsilon_0})$,
with $\epsilon_0>0$ depending only on $s$.
\end{itemize}
The results on the dyadic interval are unconditional.

\subsection{Counting and sampling}

Count an index of a zero $w$ of $F^{(k)}$ in \eqref{eq:box}
if
\begin{equation}\label{eq:event}
      F(w)\ne0,\qquad e\log|F(w)|\ge T,\qquad h_m(w)\le h .
\end{equation}
Here $e=1$ or $-1$ is fixed and $\e$ denotes the exponential
base. The number $h_m(w)$ is the smallest radius of a
closed disc about $w$ containing at least $m$ indices of
zeros of $F^{(k)}$, including the starting index. We only
use distance tests in discs contained in the domain of
holomorphy. If there are too few zeros there the test fails.
A zero of multiplicity $l$ contributes $l$ indices.
The neighbours need not satisfy any of the other requirements
on $w$, including \eqref{eq:box}. Each starting index is
counted once, irrespective of the number of choices of its
neighbours. In particular this is a count of points and
not a count of unordered sets.

Let $\rho$ be the count divided by $Y$ in height and its
expectation on the torus. We sometimes write $\rho^\hgt$
and $\rho^\tor$. Probabilities for the starting index are
ratios of such frequencies. On the torus this means a ratio
of expectations. This convention also applies on restriction
to a class of points.

To separate the two contributions we use $g$ in \eqref{eq:euler}
and, in height, the logarithm of $F$ obtained along the
horizontal ray from $+\infty$, starting with the value
tending to zero. If this continuation meets a zero or a
pole, assign the index to the compressed class. The estimates
below show that this convention is immaterial.
On the good cells of Lemma~\ref{lem:cells} the continuation
defines a holomorphic logarithm. Assign any mark that
uses this logarithm an arbitrary value where the
continuation fails.

\section{Two rates}\label{sec:costs}

\subsection{The scales}

We use $D\to\infty$ to parametrize the threshold.
Put
\begin{equation}\label{eq:units}
 \begin{aligned}
 R&=\log D, &N&=D/R,& q&=\alpha D^{-s},& H&=qN,\\
 B_j&=H/R^j,& L_j&=B_j^{1/(j+1)},&
 \eta_j&=L_j^{-1},&
 \ell_j&=\eta_j/R=(\alpha D^{1-s})^{-1/(j+1)} .
 \end{aligned}
\end{equation}
In particular $N\eta_j=D\ell_j$. The main results use
\begin{equation}\label{eq:critical}
      T=B_m,\qquad h=c\ell_r,\qquad 0<c_1\le c\le c_2<\infty .
\end{equation}
Given $T\to\infty$ take the large solution of $B_m(D)=T$.
The two counts are
\begin{equation}\label{eq:split}
 \begin{aligned}
   \rho_m&\quad\text{for } |g(w)|\le\sqrt{B_m B_r}
                            \quad\text{(compressed)},\\
   \rho_r&\quad\text{for } |g(w)|>\sqrt{B_m B_r}
                            \quad\text{(extended)}.
 \end{aligned}
\end{equation}
Their sum is $\rho$. We separate the classes using the
\emph{complex} logarithm. In the second class the logarithm
can be almost imaginary, even though the threshold is on
its real part.

\subsection{A radius and a cost}

For a polynomial $P$ define
\[
              E_k(P)=\e^{-P}(\e^P)^{(k)} .
\]
If $P$ has degree $r+1$ this is a polynomial of degree $kr$.
Use the family
\begin{equation}\label{eq:poly}
 P(v)=\sum_{j=1}^r A_j v^j/j!-v^{r+1}/(r+1)! ,
            \qquad A_j\in\C,\qquad E_k(P)(0)=0 .
\end{equation}
Write $d_{k,m}$ for the minimum of the $m$th smallest
modulus of a root of $E_k(P)$, with multiplicity.
Thus a root at zero is included. We prove existence and
strict positivity in Section~\ref{sec:alternatives}.
For example,
\begin{equation}\label{eq:exd}
 d_{2,2}=2,\qquad 1.54399<d_{2,3}<1.54400,\qquad
                       d_{2,4}=4^{1/3}.
\end{equation}
The last two radii come from the same family of cubics.

Let $P(x)=\sum_j P_jx^j$ now denote a polynomial used to
test the prime sums. Define
\begin{align}
 f_0(v)&=\log I_0(v)=
      \log\int_{-\pi}^\pi \exp(v\cos u)\frac{\dd u}{2\pi},
               \qquad \mu(v)=f_0'(v),\label{eq:bessel}\\
 \cF(P)&=\int_\R \e^{-x}f_0(\e^{sx}|P(x)|)\dd x,\label{eq:price}\\
 C_{j+1}&=\max_{\deg P\le j}(\Re P_j-\cF(P))
             =(1-s)\beta_{j+1},\qquad
                  \gamma=1/(1-s).\label{eq:constant}
\end{align}
Here $\beta_{j+1}>0$ is the leading coefficient of
the unique optimizing polynomial $P_{[j]}$, which is real.
We recall the reasoning in Section~\ref{sec:moments}.
These constants have the normalization of
\cite[Section~3]{PoulyExtreme}. The subscript is the
number of complex coordinates in the optimization.

\begin{thm}[Frequencies]\label{thm:rates}
In \eqref{eq:critical} put
\[
       d=d_{k,m},\qquad p_c=(d/c)^{r+1}.
\]
On the torus, and in height for $L=\log Y$ with
\begin{equation}\label{eq:wide}
           D\le\kappa L,\qquad L^s Hh^m\ge K_0
\end{equation}
for sufficiently small fixed $\kappa>0$ and sufficiently
large fixed $K_0$, we have
\begin{equation}\label{eq:rates}
     -\frac{\log\rho_m}N=C_{m+1}+o(1),\qquad
     -\frac{\log\rho_r}N=C_{r+1}p_c^\gamma+o(1).
\end{equation}
The second estimate only needs $D\le\kappa L$ in height.
In the respective classes $|g(w)|/B_m\cp1$ and
$|g(w)|/B_r-p_c\cp0$. The logarithmic rate for $\rho$
is the smaller of the two rates. They coincide at
\begin{equation}\label{eq:centre}
       c_*=d\left(\frac{C_{r+1}}{C_{m+1}}\right)^{(1-s)/(r+1)}.
\end{equation}
\end{thm}

The second condition of \eqref{eq:wide} follows from the
first if $m(1-s)<r+1$, since
$D^sHh^m\asymp D^{1-m(1-s)/(r+1)}/R$. No $Y$ or $L$
condition applies on the torus. Constants may depend on
the fixed parameters, the interval hypotheses and the
compact sets. All asymptotics are uniform in the indicated
ranges of $c$, the phases $f$, the allowed intervals and
the two signs. The notation $\sim$ denotes a quotient
tending to one, and $\asymp$ two positive quantities whose
ratio is bounded above and away from zero.

For $c<c_*$ fixed, the compressed class accounts for
almost the entire count. For $c>c_*$ the extended class
does. The rates alone cannot settle the question at
$c=c_*$. They also give no way of seeing the two classes
from the positions of the zeros alone.

\section{The window and the unused radius}\label{sec:window}

For relative estimates in height assume
\begin{equation}\label{eq:relative}
   L^s\cE\to\infty,
      \qquad \cE=\frac{Hh^m}{(1+Dh)^{m/2}} .
\end{equation}
For example $D=L^{s/(2m)}$ suffices. This condition
controls the polynomial of the compressed neighbours
and implies $D=o(L)$ and \eqref{eq:wide}. For the
extended class we will need roots located to $o(1/N)$
in units of $\ell_r$. This requires only
$L^s/(\eta_rN^{l_*})\to\infty$ with the multiplicity
bound $l_*$ from \eqref{eq:rootindex}. Indeed
\[
 \cE\eta_r N^{l_*}\asymp
    R^{-l_*}D^{l_*-r+(r-m/2)(1+(1-s)/(r+1))}=o(1).
\]
For $2r\le m$ this follows already with $l_*=r$.
The only other case is $k=2$, $m=2r-1$, $r\ge2$,
where Lemma~\ref{lem:maximum} allows $l_*=r-1$.

\begin{thm}[Distances and transition]\label{thm:window}
Use \eqref{eq:critical} and, in height,
\eqref{eq:relative}. Put
\[
       \beta=\beta_{m+1},\qquad
       A_c=\beta_{r+1}p_c^\gamma,\qquad
       \lambda(c)=(r+1)A_c/c .
\]
For each class the frequency in height is asymptotic to
its frequency on the torus. In the compressed class
\begin{equation}\label{eq:marksC}
       \left(\beta D(\Re w-s),\
                \frac{m-1}{m}\beta D(h-h_m(w))\right)
                             \law (E_1,E_2),
\end{equation}
and in the extended class
\begin{equation}\label{eq:marksE}
       \left(A_c D(\Re w-s),\
             \lambda(c)\frac{D}{\eta_r}(h-h_m(w))\right)
                            \law(E_1,E_2),
\end{equation}
where $E_1,E_2$ are independent exponentials of mean
one. Consequently the rule assigning an index to the
extended class if $D(h-h_m(w))\le\sqrt{\eta_r}$ and to
the compressed class otherwise has probability of error
$o(1)$ in each class.

There is a centre $c_{D,e}\to c_*$ depending only on the
torus parameters. For bounded $x$ we have
\begin{equation}\label{eq:window}
    c=c_{D,e}+\frac{c_* x}{(r+1)\beta N}
      \qquad\Longrightarrow\qquad
          \frac{\rho_r}{\rho}=\frac1{1+\e^{-x}}+o(1).
\end{equation}
The proportion tends to one for $x\to+\infty$ and to zero
for $x\to-\infty$ as long as $c$ stays in a compact subset
of $(0,\infty)$. Any choice giving asymptotically equal
weights agrees with $c_{D,e}$ to $o(1/N)$.
\end{thm}

In \eqref{eq:window} with $x$ fixed, $D(h-h_m(w))$ thus
has an atom at zero in the limit, of mass $1/(1+\e^{-x})$.
The rest of the limit is exponential with rate
$\beta(m-1)/m$. Magnifying the first component by
$1/\eta_r$ reveals the law in \eqref{eq:marksE}.
Far from the transition, the ability to classify an index
with small conditional error need not give a relative
estimate of the rarer frequency by counting positive tests.

\begin{thm}[Location]\label{thm:location}
For fixed $m,r$ there is a real analytic function
$\Gamma_{m,r}(s)$ on $(1/2,1)$, given by \eqref{eq:gamma},
such that
\begin{equation}\label{eq:location}
      (r+1)\log(c_{D,e}/c_*)
             =\Gamma_{m,r}(s)/R+O(R^{-2}).
\end{equation}
It has exactly one zero $s_{m,r}$, with
$\Gamma_{m,r}'(s_{m,r})>0$. We have
\[
 \tfrac12<s_{m,r}<\tfrac58,\qquad
 s_{m,r}<\tfrac{11}{20}\quad\text{if }m\ge64 .
\]
At the zero the right side of \eqref{eq:location}
can be written $G_{m,r}(s_{m,r})/R^2+O(R^{-3})$
with $G_{m,r}(s_{m,r})>0$. At $c=c_*$ the extended
class prevails for $s<s_{m,r}$ and the compressed
class for $s\ge s_{m,r}$.

The expansion in powers of $1/R$ continues to all
fixed orders, is common to both signs and has radius
of convergence zero at each $s$. For
all sufficiently large $D$,
\begin{align*}
   c_{D,+}&>c_{D,-} &&\text{if }k=2\text{ or }(k,m)=(3,2),\\
   c_{D,+}&<c_{D,-} &&\text{if }(k,m)=(3,7).
\end{align*}
In each case the absolute difference is asymptotic
to a positive constant times $\eta_m$.
\end{thm}

The assertion on the unique zero uses a finite
interval calculation in degrees up to 63. We give
the inequalities and an algorithm using integer
arithmetic in Section~\ref{sec:certificate}.
The rates and distance laws in
Theorems~\ref{thm:rates} and \ref{thm:window}
are independent of this calculation.

To describe the effect of $r$, let $s_m^0$ be the
unique zero of the function denoted $\gamma_{m+1}$ in
\cite[Section~26]{PoulyExtreme}, using degree $m$ for
the larger optimization and zero for the smaller one.
Then
\begin{equation}\label{eq:largezero}
        2s_m^0-1\sim\frac1{2\log m},\qquad
        s_{m,r}-s_m^0\sim \frac{r}{4m^2\log m}.
\end{equation}
The first equivalent is from \cite[Section~31]{PoulyExtreme}.
We prove the second in Section~\ref{sec:orders}.
This is a limit of constants after the limit in $D$.

For the comparison of the signs with $k=2$,
Section~\ref{sec:newton} uses the Newton map of an
exponential to control simultaneous multiple roots.
The sign assertion at $c=c_*$ holds for the actual counts
under the hypotheses of Theorem~\ref{thm:window}.
The displacement common to the two signs, their separation
in these examples and the width of the window are of three
different orders. No fixed truncation of the expansion in
$1/R$ locates the window to the precision of \eqref{eq:window}.
We define the centre by a ratio of frequencies, and give a
finite-dimensional integral for locating it to $o(1/N)$
in Section~\ref{sec:movement}.

\subsection{Moving the left edge}

In a neighbourhood of $s_0=s_{m,r}$, vary $s$ with
$D$ held fixed during each comparison. In particular
$T=B_m$ and $h=c_*(s)\ell_r$ both move.
In height use \eqref{eq:relative} at the parameters
being compared. Keep a fixed margin in the interval
hypotheses of Section~\ref{sec:sampling} throughout
the neighbourhood.

\begin{thm}[Abscissa]\label{thm:abscissa}
There are centres $s_{D,e}\to s_0$ on the curve
$c=c_*(s)$, defined on the torus, with
\begin{equation}\label{eq:s0}
  s_{D,e}=s_0-
   \frac{G_{m,r}(s_0)}{\Gamma_{m,r}'(s_0)R}+O(R^{-2}).
\end{equation}
They have the same expansion to every fixed order in
$1/R$ for both signs. Put $\beta_0=\beta_{m+1}(s_0)$.
For bounded real $x,y$, on the torus and in height,
\begin{align}
     s&=s_{D,e}+Rx/N,\qquad
     c=c_*(s)\exp\{y/((r+1)N)\}\notag\\
   &\quad\Longrightarrow\quad
     \frac{\rho_r}{\rho}=
      \frac{1}{1+\exp\{\beta_0(\Gamma_{m,r}'(s_0)x-y)\}}+o(1).
                                                          \label{eq:swindow}
\end{align}
For $y$ bounded and $s$ in a sufficiently small
fixed neighbourhood of $s_0$, this proportion tends
to zero when $x\to+\infty$ and to one when $x\to-\infty$.
At $y=0$ asymptotic equality of the weights determines
the centre to $o(R/N)$.
\end{thm}

Thus at the critical choice of radius an increase in
$s$ by order $(\log D)^2/D$ suffices to move through
the transition. The same comparisons are needed in
height as for a fixed edge. Their uniformity will
be discussed in Section~\ref{sec:abscissa}.

For $m\le k$ the extended cluster can be analysed in more
detail. It comes from a list of Hermite roots. We give
relative asymptotics and show that the angular law can be
Gaussian, exponential or two-sided exponential
(Section~\ref{sec:hermite}). For one of the cases the
phase of the function itself has a further transition at
$s=3/5$. In the case of an exponential angular law,
several phases can keep a common angle even after
averaging over integer thresholds near $V$ in an
interval as long as $\sqrt{V\log V}$
(Sections~\ref{sec:integers}--\ref{sec:resonance}).
Section~\ref{sec:horizons} treats distances outside
\eqref{eq:critical}, up to order $1/\log D$.

\section{Comparison with earlier results}\label{sec:sources}

\subsection{Which point is being counted?}

Gonek and Montgomery \cite{GonMont} considered extreme
values of $\zeta$ at critical points to the right of one.
Chorge \cite[Theorems~2 and 4]{Chorge} obtains large and
small values at infinitely many critical points inside
the strip. For higher derivatives, Karabulut and
Y{\i}ld{\i}r{\i}m \cite{KarYil} study discrete averages
at zeros of $\zeta^{(k)}$, and Das and Pujahari
\cite[Theorem~1]{DasPuj} estimate sums of horizontal
distances from the critical line. The simultaneous
conclusions of Nagoshi \cite[Theorem~9]{Nagoshi} on
simple points in discs concern fixed targets.
In \eqref{eq:event} the value is tested at an actual
zero of the derivative, the modulus threshold moves
and the distance to further derivative zeros shrinks.

A related question on the critical line asks how often
a short interval contains several zeros of $\xi'$, where
$\xi$ is Riemann's entire xi function. Sodin
\cite[Corollary~1.3 and Theorem~2]{Sodin} gives an
asymptotic under the Riemann hypothesis and the multiple
correlation conjecture, and relates this event to crowding
of zeros of $\xi$ under the Riemann hypothesis alone.
There one samples the centre of the interval by length.
Here the centre is itself a zero of $\zeta^{(k)}$, the
abscissa stays to the right of the line and the radius
is tied to the value of $\zeta$ at the centre.

The effect of the distance test can be seen by dropping
it. For one starting zero, \cite[Theorems~3.1
and 3.2]{PoulyBranch} gives counts and selects among
the possible slopes of $g$. At level $B_1$ the slope
is indexed by a Hermite root. If $m\le k$, the neighbouring
zeros in that analysis give candidates for our extended
class. Here the imposed level is $B_m$. We must find the
price of reaching the distance test at a level which can
greatly exceed $B_m$, and compare with a different way
of satisfying it. For $m>k$ the Hermite list is too
short even if every one of its roots is used.

A deterministic precursor is
\cite[Section~10]{PoulyBranch}. It obtains a pointwise
bound under the Riemann hypothesis, and uses a polynomial
of degree $r+1$ to study how small a disc suffices.
There the centre is free. We incorporate the equation
at the starting point, prove a dichotomy across the
full range \eqref{eq:critical}, and estimate the
probabilities of both alternatives. The frequency
estimates on dyadic intervals are independent of that
pointwise estimate. We retain
the hypotheses in the short interval extensions of
Section~\ref{sec:sampling}. For context on the Riemann
hypothesis see the announcement by Alp\"oge
\cite{AlpogeRH} and, on taking the number field to be
$\Q$, the statements in OpenAI
\cite[Theorem~1.1]{OADedekind} and Liu
\cite[Theorem~1.1]{LiuDedekind}.

\subsection{Which ingredients enter the price?}

For a large projection of $\log\zeta$ at a fixed real
part see Lamzouri \cite[Theorem~1.1]{Lam}. For distributional
comparisons with Euler products see Lamzouri, Lester and
Radziwi\l\l\ \cite[Theorems~1.1 and~2.1]{LamLR}.
For moments of the derivative and for the logarithmic
derivative of a tilted Euler product see Najnudel and
Wei \cite[Theorem~1.3 and Proposition~1.5]{NajWei}.
Their Gaussian limit uses a tilt by a fixed power of the
modulus as the real part decreases to $1/2$. In our
problem the tilt grows at fixed real part and includes
several Taylor coefficients. We need an estimate relative
to a probability exponentially small in $N$. Our input uses the positive comparison of
\cite[Section~37]{PoulyExtreme} and
\cite[Sections~22--23]{PoulyBranch}.
Sections~\ref{sec:primes}--\ref{sec:lower} describe the
data, the allowed tests and the changes required for a
lower bound at the end of \eqref{eq:wide}.

The two costs in \cite[Section~3]{PoulyExtreme}
arise for several preimages of a prescribed value.
The logarithms there can differ by integral multiples
of $2\pi\ii$. This leads to an optimization in a
constant polynomial for one class and to a lattice in
one of the integrations. Both degrees $m,r$ in the
present comparison are positive. The compressed class
uses the same disc integral as in
\cite[Sections~14--16]{PoulyExtreme}. The equations
for the logarithm that lead to it now have several
solutions, and the multiplicity of each solution
matters in the change of variables.
We distinguish the regular sequence of power sums
in \cite[Proposition~2.9]{CKW} from the calculation
for the particular right hand side needed here in
Section~\ref{sec:power}.

\subsection{Two different uses of the roots}

For the extended class we will not need coordinates
on the set of minimizing polynomials. The key step
is to dilate an entire function of the local variable
in its finite Taylor model. This moves all the roots
together. Its effect on the density only requires one
coefficient beyond degree $r$
(Sections~\ref{sec:spread}--\ref{sec:transport}).
For the compressed class we instead change variables
to the roots themselves and integrate their squared
Vandermonde. This factor also describes local repulsion
in Gaussian models. For a $2m$-nondegenerate Gaussian
analytic function, Nazarov and Sodin
\cite[Theorem~1.1]{NazSod} bound the $m$-point function
above and below on compact sets by constant multiples
of the squared modulus of the Vandermonde. Here we need
the weight attached to each solution of the coefficient
equations and the integral on a shrinking part of the disc.
The two arguments come together in
Section~\ref{sec:movement}. The comparison of the
centres uses these frequency estimates but requires
neither an evaluation of $d_{k,m}$ nor the sharper
angular calculation for $r=1$.

The location problem separates into three parts.
For behaviour at a given radius one may stop at
Section~\ref{sec:movement}. The displacement to any
fixed order and the motion in $s$ are treated in
Sections~\ref{sec:variation}--\ref{sec:divergence},
with the difference between the signs in
Sections~\ref{sec:projective}--\ref{sec:third}.
The proof that the first displacement changes sign
only once occupies Sections~\ref{sec:speed}--\ref{sec:certificate}.
It uses the two limiting polynomials alone. The
separate results about Hermite roots and larger
radii can be read without this last comparison.

\section{Excluding intermediate sizes}\label{sec:alternatives}

We first work deterministically. Write $E_k(G)$ also
for a holomorphic $G$. Its recursion is
\[
          E_0(G)=1,\qquad E_{j+1}(G)=E_j(G)'+G'E_j(G).
\]
Consequently $M^{-k}E_k(G)\to(P')^k$ locally uniformly
if $G/M\to P$ locally uniformly and $M\to\infty$.
Only the product of $k$ first derivatives survives.

\begin{lem}[Coefficient gap]\label{lem:gap}
If $P$ is a polynomial of degree $d>0$, the series
$\exp P$ has no $d$ consecutive zero coefficients.
Every zero of $E_k(P)$ has multiplicity at most $d-1$.
\end{lem}

\begin{proof}
As in \cite[Lemma~10.2]{PoulyBranch}, write
$c_j=[v^j]\exp P$. Differentiation gives
\begin{equation}\label{eq:gap}
 (n+d)c_{n+d}=\sum_{i=1}^d iP_i c_{n+d-i},\qquad n\ge0 .
\end{equation}
Vanishing of $c_{n+1},\ldots,c_{n+d}$ forces $c_n=0$,
and iteration contradicts $c_0\ne0$. Translate a zero
to zero for the last claim.
\end{proof}

\begin{lem}\label{lem:exist}
The minimum defining $d_{k,m}$ is attained and positive.
With $-z$ in place of $-1$ in the last derivative of
\eqref{eq:poly}, $z\ne0$, the minimum is
$d_{k,m}|z|^{-1/(r+1)}$.
\end{lem}

\begin{proof}
Any root may be translated to zero by translating $P$
and subtracting a constant. A sequence with $m$ bounded
roots and $M=\max |A_j|\to\infty$ has a subsequence on
which $P/M$ tends to a nonconstant polynomial of degree
at most $r$. Its derivative raised to the $k$th power
has degree at most $k(r-1)<m$, contradicting Rouch\'e's
theorem on a large circle avoiding the limiting roots.
Thus the coefficients stay bounded. Continuity of the
multiset of roots gives attainment. A zero of multiplicity
$m>r$ is excluded by Lemma~\ref{lem:gap}. Substituting
$z^{1/(r+1)}v$ for $v$ gives the scaling.
\end{proof}

\subsection{Two normalizations}

At a point $w$, for $G(u)=g(w+u/R)$ use
\begin{equation}\label{eq:ab}
  a_j=G^{(j)}(0),\quad
  b_j=(\e^uG)^{(j)}(0)=\sum_{l=0}^j\binom jl a_l
                          =R^{-j}(\del+R)^jg(w).
\end{equation}
Assume on the fixed discs of $u$ used below that
\begin{equation}\label{eq:control}
        |(\e^uG)^{(j)}(u)|\ll B_j,\qquad 0\le j\le m+1 .
\end{equation}
The discs may be chosen before the constants in these
bounds. Only a neighbourhood of $|u|\le1$ is needed
in the next lemma.

\begin{lem}\label{lem:two}
Suppose $E_k(G)$ vanishes at zero and has at least $m$
zeros in $|u|\le c/L_r$ for bounded $c\ge0$. Suppose
also $|a_0|\ge B_m$. Under \eqref{eq:control}, in either
class of \eqref{eq:split}, with $j=m$ or $r$ its subscript,
\begin{equation}\label{eq:alternatives}
           |a_0|\asymp B_j,\qquad
                  |a_l|\ll L_j^l\quad(1\le l\le m).
\end{equation}
In either case pass to a subsequence with $a_0/B_j\to z$,
$c\to c_0$ and $a_l/L_j^l\to A_l$ for $1\le l\le j$.
Then locally uniformly
\begin{equation}\label{eq:limpoly}
 G(v/L_j)-G(0)\longrightarrow
        P_z(v)=\sum_{l=1}^j A_l v^l/l!-zv^{j+1}/(j+1)! .
\end{equation}
For $j=m$, $E_k(P_z)$ has a zero of multiplicity exactly
$m$ at zero. For $j=r$ it vanishes at zero and has at
least $m$ roots in $|v|\le c_0$. In particular
$c_0 |z|^{1/(r+1)}\ge d_{k,m}$ in the latter case.
\end{lem}

\begin{proof}
We recall the two rescalings of
\cite[Section~10]{PoulyBranch}, giving the argument for
the finite list of assumptions \eqref{eq:control}.
First $\max_{0\le i<r}|b_i|\ll B_r$. If the maximum
$M$ divided by $B_r$ tends to infinity along a sequence,
Taylor's formula for $\e^uG$ through degree $r-1$ has
remainder $O(B_r)$. Thus on a subsequence $G/M$ tends
to $\e^{-u}Q(u)$ on the disc, with $Q$ nonzero of
degree below $r$. The limit of $E_k(G)/M^k$ is
$\e^{-ku}(Q'-Q)^k$, with fewer than $m$ zeros.
Use Rouch\'e on a circle of fixed positive radius
free of limiting zeros to get a contradiction. In
particular $G=O(B_r)$ there.

Next $\max_{1\le i\le r}|a_i|/L_r^i\ll1$, with the
maximum taken over the quotients. Otherwise divide
$G(v/L_r)-G(0)$ by this maximum. Before division its
terms past degree $r$ are $O(B_r/L_r^{r+1})=O(1)$ on
fixed $v$-discs by Cauchy's estimate. A subsequential
limit after division is a nonconstant polynomial of
degree at most $r$. The same contradiction applies on
a circle enclosing all the specified roots in $v$.
For $i>r$, $a_i=O_i(B_r)$, so
\[
     \lambda=\max_{1\le i\le m}|a_i|^{1/i}\ll L_r,\qquad
                  |a_0|\ll B_m+1+\lambda^m
\]
by the equation for $b_m$.

\subsection*{Why the scale cannot stop in between}

If $\lambda/L_r$ has a positive limit along a subsequence,
then $b_{r+1}=O(B_r/R)$ forces
$a_{r+1}/B_r=-a_0/B_r+o(1)$. The terms past degree $r+1$
are $o(1)$ on the $v$-scale. The limit in
\eqref{eq:limpoly} for $j=r$ is nonconstant, since
the first $m$ coefficients in these units cannot all
tend to zero. If $z=0$, the degree of $E_k(P_z)$ is
at most $k(r-1)$, again impossible. This gives the
extended case with the stated root condition.

It remains to treat $\lambda=o(L_r)$. Suppose
$\lambda/L_m\to\infty$ along a subsequence. All $b_i$
for $i\le m$ are $O(B_m+1+\lambda^m)$. Expand $\e^uG$
through degree $m$ and multiply back by $\e^{-u}$.
The terms past degree $m$ in $G(v/\lambda)$ are
\[
       O\left(\frac{B_m+1+\lambda^m}{\lambda^{m+1}}
                  +\frac{B_m}{R\lambda^{m+1}}\right)=o(1)
\]
on compact sets. After subtracting the constant the
limit on a further subsequence is nonconstant and
has degree at most $m$. But the $m$ roots now lie in
$|v|\le c\lambda/L_r=o(1)$, contradicting
Lemma~\ref{lem:gap}.

Thus $\lambda\ll L_m$ in this case and
$B_m\le|a_0|\ll B_m$. Now $b_{m+1}=O(B_m/R)$ gives
$a_{m+1}/B_m=-a_0/B_m+o(1)$. The bound $G=O(B_m)$ on
a smaller fixed disc follows from the estimates on $b_i$
through $m$ and \eqref{eq:control}. This proves
\eqref{eq:limpoly} for $j=m$, and $L_m/L_r\to0$ puts
all $m$ roots at zero in the limit. The gap bound prevents
an extra one. Since $B_m/B_r\to0$, the two subsequential
possibilities force the uniform conclusions in
\eqref{eq:alternatives}.
\end{proof}

\section{A radius from a centred third moment}\label{sec:cubic}

For $k=m=2$ the quadratic calculation in
Section~\ref{sec:pilot} gives $d_{2,2}=2$.
The next two cases both use a cubic. We give full
calculations because the optimum for three indices
does not give the one for four. Readers interested
in the frequency estimates may go directly to
Section~\ref{sec:fibre}.

\begin{prop}\label{prop:cubic}
For $k\ge2$,
\[
        d_{k,2k}^3\ge\frac{6k(k-1)}{2k-1},\qquad
           d_{2,4}^3=4.
\]
\end{prop}

\begin{proof}
For $n$ points $v_i$ in the closed unit disc, one of
them zero, let $b$ be their mean. Then
\begin{equation}\label{eq:third}
       \sum_i |v_i-b|^3\le n-1-2|b|^2 .
\end{equation}
Rotate so that $b=t\in[0,1]$ and write $x_i=\Re v_i$.
Apart from the designated zero use
\[
 |v_i-t|^3\le (1+t^2-2tx_i)^{3/2}
                 \le 1+3t^2-(3t+t^3)x_i.
\]
The second bound is the chord on $[-1,1]$ of a convex
function. The sum is at most $n-1-3t^2+t^3-nt^4$
after inserting $t^3$ for the designated zero and using
$\sum_i x_i=nt$.

For $m=2k$ translate the cubic so that
$P'(u)=a-u^2/2$. The monic polynomial $(-2)^k E_k(P)$
of degree $2k$ has its next three coefficients
\[
                         0,\quad -2ka,\quad -2k(k-1).
\]
Indeed only $(P')^k$ and
$\binom k2(P')^{k-2}P''$ contribute at these degrees.
Newton's identities make the mean of the roots zero
and their sum of cubes $6k(k-1)$. Translate one root
to zero and divide the roots by the proposed radius.
Their centred cubes have sum equal to $6k(k-1)$
divided by the cube of that radius. Apply
\eqref{eq:third}. For $k=2$, $P=-u^3/6$ gives
$4E_2(P)=u(u^3-4)$, attaining the bound. Equality
forces the designated root to coincide with the mean.
\end{proof}

Thus the minimizing configuration for $d_{2,4}$
consists of the centre and an equilateral triangle.
It is natural to try the same configuration when
only two of the other three roots are needed.

\section{Three zeros of the second derivative}\label{sec:radius}

\begin{prop}\label{prop:three}
Let $y_0$ be the unique real root greater than $1/16$ of
\[
     S(y)=5971968y^3-463104y^2+1701y-4 .
\]
Then $d_{2,3}=y_0^{-1/6}<d_{2,4}$ and
\[
       1.54399961539810991<d_{2,3}<1.54399961539810992 .
\]
\end{prop}

\begin{proof}
The condition at zero determines
$P'(u)=a-a^2u-u^2/2$. After removing the root at zero,
$4E_2(P)/u$ is
\[
        p_a(u)=u^3+4a^2u^2+4(a^4-a)u-4(1+2a^3).
\]
We minimize the second smallest modulus of its roots.
At a minimum the first two moduli must be equal.
Otherwise keep the root strictly inside by continuity
and move a boundary root a little towards zero.
One can indeed choose a new $a$ arbitrarily close to the
old one giving this new root. For each fixed $u$, $p_a(u)$
is a nonconstant polynomial of $a$. Apply Rouch\'e on a
small circle about the old $a$ with no zero on the circle.

\subsection*{Eliminating the phase of the pair}

Write the two roots as $\lambda(x\pm\ii\sqrt{1-x^2})$
with $0\le x\le1$, choosing the sign of $\lambda$
accordingly. Put
\[
   A=a/\sqrt\lambda,\quad w=\lambda^{-3/2},
      \quad t=w^2,\quad d_0=2A^2+2x.
\]
Compare $p_a(\lambda u)/\lambda^3$ with
$(u^2-2xu+1)(u+4A^2+2x)$. The equations are
\[
    4Aw=d_0^2-1,\qquad -4A^2-2x=4(w^2+2A^3 w).
\]
They imply, with $d_0$ written as $l$,
\begin{align*}
     F&=3l^4-8xl^3+8x^2l^2-4xl+1=0,\\
     B&=8(l-2x)t-(l^2-1)^2=0.
\end{align*}
The resultant in $l$ is $256(4x^2-1)^2p(x,t)$, where
\begin{align*}
 p(x,t)={}&432t^4+(720x-640x^3)t^3\\
 &+(256x^6-576x^4+288x^2+36)t^2\\
 &+(32x^5-68x^3+36x)t+(x^2-1)^2 .
\end{align*}
Even at $x=1/2$, $p(x,t)=0$ for the original pair.
Indeed if $l=2x$ then $A=a=0$ and $t=-1/4$. Otherwise
substitute $(l^2-1)^2/(8(l-2x))$ for $t$ in $p$ and
clear $(8(l-2x))^4$. Polynomial division in $l$ gives
zero remainder modulo $F$.

Conversely, for $x\ne1/2$ any nonzero root $t$ of $p$
gives a common finite root $l$ of $F,B$ since their
leading coefficients are constant. As $F(2x)=(4x^2-1)^2$,
we have $l\ne2x$. Choose $\lambda^{-3}=t$ and a square
root of $\lambda$, giving $w$. Put $A=(l^2-1)/(4w)$.
Then $B=0$ gives $A^2=(l-2x)/2\ne0$ and $F=0$ gives
the remaining equation. Roots for $x=1/2$ are limits of
roots for other $x$ since the leading coefficient of $p$
in $t$ is constant. This proves
\[
           d_{2,3}^{-3}=\max_{0\le x\le1,\ p(x,t)=0}|t| .
\]

\subsection*{Why a complex root cannot win}

The following sign checks use only rational polynomial
operations. For the four roots $t_i$ of $p$ at fixed $x$,
expansion in elementary symmetric functions gives
\[
        \prod_{i<j}(1/16-t_i t_j)
                         =\frac{-H_0(x^2)}{2^{12}432^3},
\]
where
\begin{align*}
 H_0(y)={}&65536y^7-86016y^6-8192y^5-5376y^4\\
          &+19712y^3+912y^2-2496y-847 .
\end{align*}
It is negative throughout $[0,1]$. To check, replace
a polynomial $f$ of degree $j$ on $[l,u]$ by
$(1+z)^j f((l+uz)/(1+z))$. For $H_0$ all eight
coefficients are negative on each of $[0,1/2]$ and
$[1/2,1]$. Thus a root of modulus $1/4$ must be real
and simple, since otherwise two indices have product $1/16$.
The coefficients of $p$ are nonnegative, as seen for the
linear and quadratic terms by writing them as
$4x(1-x^2)(9-8x^2)$ and
$4(1+(1-x^2)(8+16x^2+64x^2(1-x^2)))$.

The only possible passage through the circle is therefore
at $-1/4$. We have
\[
 16p(x,-1/4)=(2x-1)(128x^5-280x^3+76x^2+166x-79).
\]
For the quintic the same substitutions on
$[0,1/2],[1/2,3/4],[3/4,1]$ give respectively zero,
one and zero sign changes. The endpoint values are
$-79,-8,1/2,11$. Descartes' rule gives just two parameters
of contact for $p$, including the one at $x=1/2$.
At $x=0$ all roots have modulus $432^{-1/4}<1/4$ and at
$x=1$ the polynomial is $4t^2(108t^2+20t+1)$, again
with all roots inside. At most one root can therefore
be outside, so it must be real, negative and simple.
Such a root exists since $p_x=-1$ and $p_t=-2$ at
$(1/2,-1/4)$.

At a maximum of its modulus $p_x=0$. Expanding the
Sylvester determinant gives
\[
       \operatorname{Res}_x(p,p_x)=
                  2^{40}t^{14}(48t^2-1)^6 S(t^2).
\]
Only the last factor can vanish. We have $S(1/16)<0$
and $S'(y)$ has strictly positive coefficients in powers
of $y-1/16$. This proves the formula. For the two decimal
bounds, substituting the inverse sixth powers of the two
displayed rationals into $S$ gives respectively a positive
and a negative number.
\end{proof}

\section{Ruling out a root of maximum multiplicity}
\label{sec:maximum}

A multiple root makes a radius test sensitive to errors
in the function. The worst possibility in
Lemma~\ref{lem:gap} is a root of order $r$. For the
second derivative this possibility can be removed near
the minimum. It is enough to compare sums of squares of
distances.

\begin{lem}\label{lem:maximum}
For $k=2$ and $r\ge2$, no polynomial attaining
$d_{2,m}$ gives a root of multiplicity $r$ anywhere in
$E_2(P)$. Here $m=2r-1$ or $2r$.
\end{lem}

\begin{proof}
Suppose there is such a root. Translate it to zero,
allowing the starting point to move with the translation.
Write $H=P'$, so $H'+H^2=O(v^r)$ and $[v^r]H=-1/r!$.
The equation determines the coefficients up to degree $r$
successively from $a=H(0)$, just as for $a/(1+av)$.
Hence
\[
       H(v)=a\sum_{j=0}^r(-av)^j,\qquad |a|^{r+1}=1/r! .
\]
In units $x=-av$, summing the geometric series gives
\[
   E_2(P)/a^2=x^r Q(x),\qquad
     Q(x)=\sum_{j=0}^r(r+1-j)x^j,\qquad
   (1-x)^2 Q(x)=x^{r+2}-(r+2)x+r+1 .
\]

The competitor $H(v)=-v^r/r!$ has $r-1$ indices at zero
and $r+1$ on the circle $|v|=(r\,r!)^{1/(r+1)}$.
Thus $R_0=r^{1/(r+1)}$ suffices in $x$ units.
Every root $x$ of $Q$ satisfies
\begin{equation}\label{eq:outer}
     1+1/r\le |x|\le M=(2r+3)^{1/(r+1)}<2 .
\end{equation}
Indeed $Q((1+1/r)z)$ has positive nonincreasing
coefficients. Multiply by $1-z$ and use the triangle
inequality for $|z|<1$. The upper bound follows from
the equation for $x^{r+2}$. If $|x|\le R_0$, squaring
the modulus in this equation gives
\[
         \Re x\ge\frac{4|x|^2+r+1}{2(r+2)}>\tfrac12 .
\]
Since the roots of $Q$ sum to $-2$, at least two
are outside $|x|\le R_0$. Starting at zero fails.

A start $p$ at a root of $Q$ must include the origin,
so $|p|\le R_0$. This is impossible for $r=2$ by
\eqref{eq:outer}. For $r\ge3$ we have $M^2\le3$ since
$2r+3\le3^{(r+1)/2}$ by induction. Sum over the roots
of $Q$ with multiplicity. Their product has modulus
$r+1$, so
\[
 \sum_x|x-p|^2
    =\sum_x|x|^2+r|p|^2+4\Re p
    > rR_0^2+r+4
\]
by $\sum_x|x|^2\ge r(r+1)^{2/r}>rR_0^2$ and
\eqref{eq:outer}. But at most one of them may lie
outside the prescribed disc. The start contributes zero
and the sum is at most
$(r-2)R_0^2+(M+R_0)^2\le rR_0^2+2M^2$, a contradiction.
\end{proof}

In the comparisons near the minimum we can thus use
the following multiplicity bound, with the general
case supplied by Lemma~\ref{lem:gap},
\begin{equation}\label{eq:rootindex}
       l_*=
       \begin{cases}
        r-1,&k=2,\quad r\ge2,\\
        r,&\text{otherwise}.
       \end{cases}
\end{equation}
The gain of one in this bound will remove a second
condition on height when $k=2$ and $m$ is odd.

\section{The local coordinates of a compressed cluster}\label{sec:fibre}

We now work on the scale $\ell_m$. The $m$ roots
coincide in the limit. A direct inversion in their
positions would have singular derivative there.
Instead we first use the coefficients of the monic
polynomial having these roots.

For $z\ne0$, let $\cA(z)$ be the solutions
$A=(A_1,\ldots,A_m)$ to
\begin{equation}\label{eq:fibre}
   c_k=\cdots=c_{k+m-1}=0,\qquad
   c_j=[v^j]\exp P,\qquad
   P(v)=\sum_{i=1}^m A_i v^i/i!-zv^{m+1}/(m+1)! .
\end{equation}
Here $c_j=0$ also for $j<0$ by convention.
A local continuation of a solution will be called a
branch. For $z$ near $z_0\ne0$, multiplying its $i$th
entry by $(z/z_0)^{i/(m+1)}$, with the root equal to
one at $z_0$, gives the corresponding branch at $z$.

\begin{prop}\label{prop:fibre}
There are $\binom{k+m-1}m$ solutions, all simple.
Near each of them consider the $m$ roots $\xi_i$ of
$(\exp P)^{(k)}$ close to zero, counted with multiplicity.
The coefficients other than the leading one of
$\prod_{i=0}^{m-1}(v-\xi_i)$ are holomorphic coordinates
in $A$. The absolute value of the complex Jacobian
from these coefficients to $A$ at coincidence is
\begin{equation}\label{eq:det}
       J_{k,m}|z|^m,\qquad
       J_{k,m}=\left(\frac{(k+m-1)!}{(m!)^2}\right)^m
                     \prod_{i=0}^{m-1}\frac{(i+1)!\,i!}{(k+i)!} .
\end{equation}
It is the same on every branch. In ordered positions as
variables we have, at coincidence,
\begin{equation}\label{eq:position}
                \frac{\del A_m}{\del\xi_i}=z/m .
\end{equation}
\end{prop}

\begin{proof}[Proof of the local assertions]
The count is proved in Section~\ref{sec:power}.
Lemma~\ref{lem:gap} gives $c_{k-1}\ne0$. By
\eqref{eq:gap},
\[
           (k+m)c_{k+m}=-zc_{k-1}/m!\ne0.
\]
In particular $\Phi=(\exp P)^{(k)}$ has multiplicity
exactly $m$. For $0\le i,j<m$,
\[
       \frac{\del [v^i]\Phi}{\del A_{j+1}}
         =\frac{(k+i)!}{i!}\frac{c_{k+i-j-1}}{(j+1)!}.
\]
This matrix is upper triangular with nonzero diagonal.
The corresponding assertion for the original system
is obtained by removing the row factors $(k+i)!/i!$.

On a sufficiently small fixed circle the function stays
nonzero after perturbing $A$. Integrating the logarithmic
derivative against $v^l$ there gives the power sums of
the inside roots, hence the monic factor by Newton's
identities. Its coefficients are holomorphic functions
of the data even at collision. The quotient of $\Phi$
by this factor is also holomorphic in the data inside
the circle, by Cauchy's formula on it. At coincidence
the differential from variations of the lower coefficients
of the factor to those of $\Phi$ is triangular with
constant diagonal
\[
              [v^m]\Phi=-\frac{(k+m-1)!}{(m!)^2}z c_{k-1}.
\]
Indeed a variation of the quotient is multiplied by
$v^m$. Taking the ratio of determinants cancels $c_{k-1}^m$
and gives \eqref{eq:det}. This proves local invertibility.
To translate all roots by $l$ replace $P$ by
$P(v-l)-P(-l)$. The coefficient $A_m$ increases by $zl$.
Symmetry in the $m$ variables now gives \eqref{eq:position}.
\end{proof}

Write $\Delta(\xi)=\prod_{i<j}(\xi_i-\xi_j)$.
In area coordinates the additional factor for ordered
roots is $|\Delta(\xi)|^2$. For instance differentiate
the monic polynomial with respect to its roots and evaluate
at each root. The resulting diagonal entries are signed
products of differences, and evaluation from coefficients
has determinant a Vandermonde. This proves the formula
off the diagonals and thus everywhere by continuity.
Crucially \eqref{eq:det} gives a relative approximation
to the Jacobian \emph{after} this exact factor has been
taken out. No separation of the small roots is needed.

\section{A special fibre of consecutive power sums}\label{sec:power}

Let $n=k-1$ and write $p_j(x)=\sum_{i=1}^n x_i^j$.
The power sums enter through the last nonzero term
before the gap in \eqref{eq:fibre}. The truncated series
$Q(v)=\sum_{j=0}^{k-1} c_jv^j$ has degree $n$.
Factoring it as $\prod_{i=1}^n(1-x_i v)$, we have
$\log Q=P+O(v^{k+m})$. Comparing coefficients gives
\begin{align}
        p_{m+1}&=z/m!,&
        p_{m+2}&=\cdots=p_{m+n}=0,\label{eq:power}\\
        A_j&=-(j-1)!\,p_j &&(1\le j\le m).
                                                   \label{eq:powersA}
\end{align}
For $n=1$ only the first power sum in \eqref{eq:power}
is prescribed. Conversely the equations give the indicated
agreement of the logarithms, hence the gap, and recover
$Q$ uniquely.

\begin{proof}[Proof of the count in Proposition~\ref{prop:fibre}]
By \cite[Proposition~2.9]{CKW}, the consecutive power
sums $p_{m+1},\ldots,p_{m+n}$ form a regular sequence. For the square problem of
recovering numbers from power sums and the role of
solutions at infinity, see
\cite[Section~3, Proposition~8 and Remark~9]{MSW}.
Here the right hand side is special. We give details that
also show that no polynomial of degree at most $m$, other
than zero, vanishes on all the ordered solutions.

All the coordinates of a solution are distinct and
nonzero. Indeed if there were only $l$ distinct nonzero
values, $1\le l<n$, use the first $l$ equations with zero
right hand side. The multiplicities of these values would
be killed by a Vandermonde times an invertible diagonal
matrix. The nonzero right hand side excludes $l=0$.
The Jacobian of \eqref{eq:power} is now invertible by
the same Vandermonde argument. The homogeneous system
has no nonzero common zero, as is also seen by using the
same argument starting with power $m+1$.

For clarity one can compute the length without any
genericity assumption. In $\C[x_1,\ldots,x_n]$ quotient
by the equations of \eqref{eq:power} in their indicated
order, filtering by total degree. After each step the
associated graded algebra is the quotient by the
homogeneous equations used so far. Indeed the next
leading form is a non-zero-divisor there by regularity.
Multiplication by the next equation therefore adds exactly
its degree to the filtered degree of every nonzero element.
Thus the ideal it generates has initial ideal generated
by that leading form, proving the assertion by induction.
The Hilbert series of the resulting graded algebra is
\[
                 \frac{\prod_{i=1}^n(1-t^{m+i})}{(1-t)^n}
\]
by successive injective multiplications. Its dimension,
also the length of the filtered quotient, is
$\prod_{i=1}^n(m+i)$. Every point is simple by the
Jacobian computation, so the quotient is the algebra of
functions on this number of points. Equivalently, in
each local factor of the finite-dimensional algebra,
invertibility makes the maximal ideal equal to its square,
hence zero by nilpotence. The graded calculation also
shows that there is no relation of degree at most $m$.
Finally divide by $n!$ for the orderings of the $x_i$.
\end{proof}

\begin{cor}\label{cor:Me}
For $z=e=\pm1$, set
\begin{equation}\label{eq:Me}
     M_e=\max_{A\in\cA(e)}(-e\Re A_m)
           =\frac1m\max_{\eqref{eq:power}}\Re\sum_{i=1}^n\frac1{x_i}.
\end{equation}
Both numbers are strictly positive.
\end{cor}

\begin{proof}
The equations give the quadrature formula
$\sum_i x_i^{m+1}B(x_i)=(z/m!)B(0)$ for $\deg B<n$.
Use $B(x)=(1-\prod_i(1-x/x_i))/x$. We obtain
$A_m=-(z/m)\sum_i 1/x_i$. Since $p_m$ is a nonzero
polynomial of degree $m$, it cannot vanish on all the
solutions. Common rotation of the $x_i$ by an
$(m+1)$st root of unity preserves \eqref{eq:power}
and rotates the reciprocal sum in the opposite direction.
There are at least three directions, giving a strictly
positive maximum for either sign.
\end{proof}

\section{Replacing the function by a short logarithm}\label{sec:primes}

The transition from \eqref{eq:control} to a frequency
has two requirements. One must find a logarithm even at
very small values, and the exceptional set for this
replacement must be negligible compared with each rare
count. We record the input with the precise normalization
used below.

Average the vertical translation $w\mapsto w+\ii t$
over the height interval enlarged by a fixed constant
at both ends. On the torus use stationarity. In formulas
at the translated argument suppress $t$ and put
\begin{equation}\label{eq:jets}
        X_j=(\del+R)^j g,\qquad U_j=X_j/H,\qquad
                U=(U_0,\ldots,U_J).
\end{equation}
The vector $U$ will be used locally, distinct from the
scalar lower endpoint in \eqref{eq:box}. All vectors of
complex data have real scalar product
$P\cdot U=\Re\sum_j\overline{P_j}U_j$. Derivatives of
real functions are taken in these real coordinates.

Define, for large fixed $B$,
\begin{equation}\label{eq:short}
         g_0(w)=\alpha\sum_{p^l\le D^B}
                           \frac{\theta_p^l}{l p^{lw}},
\end{equation}
where $\theta_p=f(p)p^{-\ii t}$ in height, using $f=1$
for $\zeta$, and the phases are independent uniform
on the torus.

\begin{lem}[Input on rectangles]\label{lem:cells}
Fix the orders $0\le j\le J$, a left margin $C/R$
with fixed $C>0$, constants $A,K>0$ and $\epsilon>0$.
A cell has bounded height and extends horizontally from
$s-C/R$ to a sufficiently large fixed real part. It may
have any fixed height needed below. Except on a set of
translations or outcomes of probability $O(\e^{-AN})$,
the cell has a holomorphic logarithm normalized from the
right on a rectangle with fixed margins. With $B$ sufficiently
large in \eqref{eq:short}, it satisfies
\begin{align}
    \sup |g|&\ll N,\qquad
       \del^j(g-g_0)=O(D^{-K}),\label{eq:accuracy}\\
    |X_j|&\le C' H,\qquad
    |X_j|\le\epsilon H\quad\text{if }\Re w\ge s+C''/R .
                                                     \label{eq:bounds}
\end{align}
The bound on $g$ holds with fixed margins, the derivative
approximation on a slightly smaller rectangle still
with margins, and \eqref{eq:bounds} on the cell.
The number of indices in a cell has bounded second moment
before any exclusion and is $O(N)$ on the good cells.
There are no indices beyond a fixed right endpoint.
The assertions apply on the torus and for $D=o(L)$ in
height. For any fixed choices of the parameters they apply
in height also for $D\le\kappa L$ with $\kappa$ sufficiently
small.
\end{lem}

\begin{proof}
These are \cite[Lemma~11.1]{PoulyBranch}, with the same
$D,R,q,N,H$. We explain the uniformities and the change
of left margin. The analytic input in that lemma is a
mean square approximation with a power saving on a
rectangle of fixed size reaching some $s_0<s$.
It applies directly to the function for the partial
sums and to the logarithm for the exponential of a
finite sum. For zeta the possible inputs are those of
\cite[Sections~2.2 and 35]{PoulyExtreme}. They give
exactly the interval options in Section~\ref{sec:sampling}.
The argument for the logarithm uses the inverse section
with coefficients $d_{-\alpha}$ and the logarithmic
derivative of the section. This is where the margin
$s_0<s$ is used. The exceptional set of origins in the
last interval option enters at this step and the argument
afterwards does not enlarge it.

For the precision in \eqref{eq:accuracy}, on first
powers in a dyadic block of size $P>D^B$ the proof of
\cite[Lemma~11.1]{PoulyBranch} takes moment $2l$,
$l=\lceil C_A N/\log P\rceil$, up to the initial power
cutoff $Y^{\delta'}$ with $\delta'<1/2$. The norm bound
$\ll\sqrt l\,P^{1/2-s_0}$ permits arbitrary $K$ by increasing
$B$ after $C_A$. The Dirichlet polynomials in that moment
have length at most $2P\exp(2C_A N)\ll Y$ throughout
$D\le\kappa L$. For the short sum itself the powers of
order $O_A(N)$ have length $D^{O_A(BN)}\le Y^{1/4}$
by decreasing $\kappa$. These checks allow the same
precision for any required finite number of derivatives
by leaving fixed margins.

For \eqref{eq:bounds}, the proof uses exponential moments
of the real projections of $X_j/q$ and discs of radius
$1/R$. In moving to $s-(C+1)/R$ the moduli of the terms
of \eqref{eq:short} increase by at most $\exp(B(C+1))$
relative to $s$. The exponential moment bounds hold for
arbitrary fixed coefficient bounds. The longer tail is
already covered by \eqref{eq:accuracy}. The estimate
farther right is unchanged. For the second moment of the
number, in the Jensen argument of the same lemma a squared
horizontal distance $(\sigma_1-s+1/R)^2$ from a fixed
large $\sigma_1$ becomes $(\sigma_1-s+C/R)^2$, still
within the reserved fixed margin. The first nonconstant
Dirichlet term dominates on the right, uniformly by
absolute convergence.
\end{proof}

We will repeatedly discard indices with no good
neighbourhood. The loss per unit height is
$O(\exp(-AN/2))$. Indeed a given index can be placed
in a cell with all required margins for a set of
translations of length one. Use the bad-cell bound and
Cauchy--Schwarz before integrating the count in the cell.
The same estimate works for integrals on cells weighted
by their counts. Height endpoints cause an additional
$O(1/Y)$ for bounded tests on translations. When counting
zeros one can bound the two endpoint cells by
$O(N/Y)+O(\exp(-AN/2))$ by the same integration with
fixed margins. Since $L/N\to\infty$ in our ranges,
these errors tolerate all fixed polynomial losses in $D$.
First take $A$ larger than twice any rate to be retained,
with a fixed margin. All subsequent comparisons at
exponential precision use this convention.

The right normalization of the logarithm agrees on overlaps.
By \eqref{eq:bounds} we have \eqref{eq:control} on the
needed discs, since
$(\e^uG)^{(j)}(u)=\e^u R^{-j}X_j(w+u/R)$.
In each class of Lemma~\ref{lem:two}, for its subscript $j$,
\begin{equation}\label{eq:target}
       U_j=z+o(1),\quad U_i=o(1)\ (i<j),\qquad
                                    z=g(w)/B_j .
\end{equation}
In fact $U_i=R^{i-j}(z+O(\eta_j))$ for $i\le j$ by
\eqref{eq:ab}. For \eqref{eq:critical} both lower bounds
on $|z|$ are fixed, so the second bound in \eqref{eq:bounds}
confines the starts to
\[
                           a=R(\Re w-s)=O(1).
\]

\section{The limiting optimization}\label{sec:moments}

At $\sigma=s+a/R$ on the torus use the full logarithm
\eqref{eq:euler}. For real $a$ bounded define
\begin{equation}\label{eq:tilt}
 \Phi_a(P)=\frac1N\log\EE\exp(NP\cdot U),\qquad
             \frac{d\PP_P}{d\PP}=\exp(NP\cdot U-N\Phi_a(P)).
\end{equation}
Then $\nabla\Phi_a(P)=\EEp U$ and the real Hessian is
$N$ times the covariance under $\PP_P$.
The superscript $0$ will mean that only the first
harmonic of every prime is used, in the data as well
as in the exponent. With $x_l=R-l\log p$, $x=x_1$,
the contribution of prime $p$ to $NU$ is the vector
\begin{equation}\label{eq:prime}
         Y_{p,j}=\sum_{l\ge1}
           \frac{\e^{s x_l-a+a x_l/R}}l x_l^j\omega_p^l,
                 \qquad 0\le j\le J.
\end{equation}
In particular
\[
       \Phi_a^0(P)=\frac1N\sum_p
             f_0(\e^{s x-a+a x/R}|P(x)|).
\]
The factor $\e^{-x}$ in \eqref{eq:price} comes from
the density of these primes in $x$, after division by $N$.
We put $\cF_a(P)=\cF(\e^{-a}P)$ for the limiting functional.

\subsection{The last coefficient}

For reference we give the argument of
\cite[Lemma~7.1]{PoulyExtreme}. We have on $v\ge0$
\begin{equation}\label{eq:BesselBounds}
  0\le f_0(v)\le\min(v,v^2/4),\quad
  0\le\mu(v)\ll\min(v,1),\quad
                 0<\mu'(v)\ll (1+v)^{-2}.
\end{equation}
Use the series for $I_0$ and the interpretation of
$\mu,\mu'$ as the mean and variance of $\cos u$ under
the angular weight $\exp(v\cos u)$. The second moment
of $1-\cos u$ under that weight is $O((1+v)^{-2})$ by
$1-\cos u\asymp u^2$ on $[-\pi,\pi]$. The bounds in
\eqref{eq:BesselBounds} give integrability of
\eqref{eq:price} and its first derivatives, with polynomial
factors, using the linear estimate at $+\infty$ and
the quadratic one at $-\infty$. The positive variance
of any nonconstant real projection of a tilted circle
gives strict convexity.

For $P$ of coefficient norm one and $t\to\infty$,
$\cF(tP)/t$ increases to
$\int_\R \e^{-(1-s)x}|P(x)|\dd x=\infty$ by monotone
convergence. The divergence is uniform by compactness.
Thus \eqref{eq:constant} has a unique maximizer, real
by conjugation. With $v=\e^{sx}|P_{[j]}(x)|$ it satisfies
\begin{equation}\label{eq:orthog}
    \int_\R x^i P_{[j]}(x)\e^{(2s-1)x}
                 \frac{\mu(v)}v\dd x=\one_{\{i=j\}}
                         \qquad(0\le i\le j),
\end{equation}
with the quotient continued at zero. Testing against
$P_{[j]}$ gives positivity of its leading coefficient.
If there were fewer than $j$ sign changes, a product
of the linear factors at these changes would give a
test of degree less than $j$ with nonzero integral.
Thus all $j$ roots are simple and real.

The map $P(x)\mapsto\e^{s b_0}P(x+b_0)$ multiplies
$\cF$ by $\e^{b_0}$. Differentiating at $b_0=0$ for the
maximizer gives $\cF(P_{[j]})=s\beta_{j+1}$. By the same
translation, rotation and scaling, for $z\in\C$,
\begin{equation}\label{eq:dual}
   \max_{\deg P\le j}\{\Re(\overline{P_j}z)-\cF_a(P)\}
             =C_{j+1}\e^{\gamma a}|z|^\gamma .
\end{equation}
For $z\ne0$ the last coefficient is
$\beta_{j+1}\e^{\gamma a}|z|^{\gamma-1}z/|z|$.
Let $K_{j+1}$ denote the real Hessian of $\cF$ at
$P_{[j]}$ on the space of polynomials of degree at most
$j$. It is positive definite. More generally, at any
such optimum with $z\ne0$ we can integrate the Hessians
of the circular logarithmic moments in all $J+1$
complex coefficient directions. Indeed at positive
infinity the polynomial is bounded below in modulus
by a multiple of $x^j$ and the two radial and transverse
eigenvalues are $\mu'(v)$ and $\mu(v)/v$. With the factor
$\e^{(2s-1)x}$ both bounds are integrable with all fixed
polynomial weights. Positivity follows already on bounded
intervals. We use this integrated matrix also when the
degree at the evaluation point is less than $J$.

\section{Two families of prime weights}\label{sec:local}

The change of measure for the extended class will involve
a test polynomial that vanishes at $R$. For fixed small
primes its first harmonic sees only a small fraction of
the polynomial's usual size. One has to check the local
limit estimate again with this cancellation.

Fix $J$ and $1\le j\le J$. Let $Q$ have degree $j$ with
bounded coefficients and $|Q_j|$ bounded below. Use
the following two families, with $a$ bounded.
\begin{align}
 \text{I}\quad
    &P=Q+\sum_{l=j+1}^J P_l x^l,\qquad
                 |P_l|\ll(\epsilon_D/R)^{l-j},\
                            \epsilon_D\to0 .\label{eq:typeI}\\
 \text{II}\quad
    &P=(1-x/R)Q+E,\qquad
          j<J,\quad\deg E\le J,\quad |E|\le R^{-J-2}.
                                                       \label{eq:typeII}
\end{align}
Here and below absolute values of coefficient vectors
denote Euclidean norms. The bounds referring to polynomials
inside integrals are on their values.

\begin{prop}\label{prop:local}
In either family $\Phi_a$ and $\Phi_a^0$, with any
fixed orders of differentiation in $a$ and in all real
coefficient variables, converge to the corresponding
integrals for $\cF_a$ evaluated at $Q$. For derivatives
in the extra directions one differentiates the integrand
before setting the higher coefficients to zero.
The difference of the two logarithmic moments with these
derivatives satisfies
\begin{equation}\label{eq:harm}
                 \Phi_a-\Phi_a^0=O(R^{C_0}D^{s-1})
\end{equation}
for some fixed $C_0$ depending on the orders.

Under $\PP_P$ the vector $Z_P=\sqrt N(U-\EEp U)$ has
a density $p_P$. If $\Sigma_P=\nabla^2\Phi_a(P)$ and
$\varphi_\Sigma$ denotes the centred real Gaussian density,
then
\begin{equation}\label{eq:density}
    \sup_y |p_P(y)-\varphi_{\Sigma_P}(y)|=o(1),\qquad
    p_P(y)\ll\e^{-c_0|y|^2},\qquad
    \log\EEp\exp(t\cdot Z_P)\ll |t|^2 .
\end{equation}
Here $c_0>0$ is fixed and $t$ is arbitrary.
All estimates hold uniformly in the stated families,
also for $s$ in a compact subinterval of $(1/2,1)$.
\end{prop}

\begin{proof}
We adapt \cite[Lemma~14.1 and Proposition~15.1]{PoulyBranch},
specifying the changes affecting small primes, high
coordinates and the error in \eqref{eq:harm}.
On bounded $x$-intervals the powers in \eqref{eq:prime}
past the first are $o(1)$ with any fixed derivatives,
including angular ones. Apply the prime number theorem
there. At large negative $x$ the local data and their
derivatives are bounded by
\[
              (1+|x|)^{C_1}\e^{s x+C_1|x|/R}
\]
up to a constant. The logarithmic integral and its
derivatives have the square of this bound because every
linear term averages to zero.

\subsection*{The two small-prime curves}

Take $x\ge B_0$ for a sufficiently large fixed $B_0$.
In I, $|P(x)|\asymp x^j$ up to $R$.
In II, for $x\le R-\log2$,
\[
                 |P(x)|\asymp x^j(1-x/R)\gg1 .
\]
In both cases normalize the local exponent $P\cdot Y_p$
by $v_p=\e^{sx-a+ax/R}|P(x)|$. The first term is a
translated cosine. In I the ratios $|P(x_l)/P(x)|$ are
$\ll(1+l\log p)^J$ by \eqref{eq:typeI} and $x\le R$.
In II the ratio of the factors $1-x_l/R$ and $1-x/R$
is $l$. The error polynomial at $x_l$ divided by
$|P(x)|$ costs $O(R^{-2}(1+l)^J)$. Thus a bound by
$C_2 l(1+l\log p)^J$ suffices. For large $p$ the remaining
terms of the normalized exponent are small in every
fixed angular norm since they have the additional
factor $p^{-(l-1)\sigma}/l$.

For fixed $p,l$ the complex ratio $P(x_l)/P(x)$ tends
to one in I and to $l$ in II. Up to rotation, the
normalized curves whose real projections give the
exponents tend respectively to
\begin{equation}\label{eq:curves}
       -\frac{\log(1-b\e^{\ii t})}{b},
                  \qquad \frac{\e^{\ii t}}{1-b\e^{\ii t}},
                     \qquad b=p^{-s}.
\end{equation}
In the first case the tangent angle increases with
derivative $\Re(1-b\e^{\ii t})^{-1}$ and turns once.
In the second the curve is a circle parametrized once
with speed bounded above and below by positive constants.
Every unit projection has a unique maximum with negative
second derivative there and a loss comparable to squared
circular distance from it. The bounds persist for
nearby exponents in angular $C^2$, by the strict gap
away from the maximum. Use the cosine comparison above
a fixed large prime and \eqref{eq:curves} for the finite
remaining set.

For parameter derivatives at a given point keep the
normalizing $v_p$ fixed there. The divided exponent and
its mixed derivatives are bounded by powers of $1+x$.
For instance in II one uses $1-x/R\ge1/2$ for $x\le R/2$
and $R\le2x$ otherwise. Thus the maximum persists in a
neighbourhood of radius a small inverse power of $1+x$,
and has derivatives bounded by powers of $1+x$.
After translating it to zero and subtracting its value,
all parameter derivatives of the normalized exponent
vanish to order two at zero. Integrating the resulting
powers of $v_p t^2$ against $\exp(-c_1v_p t^2)$ shows
that the local logarithmic moment with derivatives
is $O(v_p(1+x)^{C_3})$, as in
\cite[Section~14]{PoulyBranch}. The same argument works
with higher harmonics omitted. These estimates suffice
for convergence. For $x\le R/2$ there are $O(N\e^{-x})$
primes per unit $x$-interval. For $p<\sqrt D$ the positive
tail majorant, summed even over integers and divided
by $N$, is $O(R^{C_4}D^{-(1-s)/2})$.

\subsection*{The precision of the harmonic approximation}

For \eqref{eq:harm}, the finitely many small primes just
discussed cost $O(D^sR^{C_5})$ before division by $N$.
For the other primes with $x\ge B_0$ insert a multiplier
$\tau\in[0,1]$ on all the higher harmonics. The cosine
comparison holds throughout. In the divided exponent
a derivative in $\tau$ gains $O(R^{C_6}p^{-\sigma})$,
including fixed angular and parameter derivatives.
Implicit differentiation gives the same gain for each
derivative of the maximizer involving one $\tau$ derivative.
The centred loss retains its double zero. Hence the
previous integration gives $O(D^s R^{C_7}p^{-2\sigma})$
for the difference with any of the prescribed derivatives.
For $x<B_0$ differentiate the angular integral directly.
The exponent is bounded and the additional harmonics cost
$O(D^s(R+\log p)^{C_8}p^{-2\sigma})$. Sum over primes
using $\sigma$ bounded away from $1/2$, and divide by $N$.

\subsection*{Density on all the coordinates}

Here are the bounds needed to apply the proof of
\cite[Proposition~15.1]{PoulyBranch}. For $x\ge B_0$
the density of the angle under the tilt is bounded by
$C_9\sqrt{v_p}\exp(-c_2 v_p t^2)$ in coordinates about
the maximum. The Lipschitz bound from \eqref{eq:prime}
therefore gives a Gaussian tail for each centred unit
projection of $Y_p$ on scale
\[
             b_p=C_{10}\e^{sx}(1+x)^J/\sqrt{v_p}.
\]
For the other primes take the absolute bound in the first
paragraph of this proof. The prime estimates give
$\sum b_p^2\ll N$ and $\max b_p\ll D^{s/2}R^{C_{11}}=o(\sqrt N)$.
Indeed $v_p\gg\e^{sx}$ on the positive tail even in II.
The centred moment bound follows by multiplying the
one-prime bounds $\exp(C_{12}|t|^2 b_p^2/N)$.
For these bounds use a second-order remainder when
$|t|b_p\le\sqrt N$ and integrate the Gaussian tail otherwise.

On primes in a fixed bounded $x$-interval of positive
length, angular densities have bounded $C^1$ norms and are
bounded below. In any unit projection, interpolation at
$J+1$ distinct points gives a subinterval of fixed minimum
length with first harmonic amplitude bounded below. All
other harmonics there are $o(1)$ in angular $C^2$. The
Fourier bounds of \cite[Proposition~15.1]{PoulyBranch}
apply to $\gg N$ factors. At frequency $\lambda$ in
$Z_P$, with $b=|\lambda|/\sqrt N$, their moduli are
at most $1-c_3 b^2$ for small $b$, bounded strictly
below one on compact positive ranges of $b$, and
$O(b^{-1/2})$ for large $b$ by the two nondegenerate
stationary points. This gives integrable tails with
any fixed polynomial weight. On compact frequency sets
use the third moment error
$O(\sum b_p^3/N^{3/2})=o(1)$ and invert. For the
Gaussian upper bound split into two independent sums
each containing a smoothing interval. Both have bounded
densities and Gaussian tails. In the convolution at $y$
one argument must have modulus at least $|y|/2$, proving
\eqref{eq:density}.
\end{proof}

If a polynomial in I or II is changed by adding
an arbitrary bounded vector $\Delta$ we still have
\begin{equation}\label{eq:quadratic}
 \Phi_a(P+\Delta)\le\Phi_a(P)+\nabla\Phi_a(P)\cdot\Delta
                                      +C_{13}|\Delta|^2
\end{equation}
by the last bound of \eqref{eq:density}. This does not
require regularity at the new polynomial. We shall use
it to penalize a displacement of coordinates that were
left free by the change of measure.

\section{Positive tests on short Taylor data}\label{sec:compare}

To transport a probability of order $\exp(-C N)$
the error of the comparison must retain this factor.
We use the following consequences of
\cite[Sections~22--23]{PoulyBranch}. The precision in
the Taylor coordinates and the cost of the weight in
those coordinates play different roles.

Take $L_0=\min(L,D^{B_0})$ for fixed $B_0>1$ sufficiently
large and set $R_0=\log L_0$, $\Delta_0=1+|R_0-R|$.
On the torus one may choose an auxiliary $D\le L_0\le D^{B_0}$.
For $\sigma=s+a/R$ with bounded $a$ use the short data
\[
       \cU_i=(\del+R_0)^ig_0(\sigma),\qquad 0\le i\le J.
\]
Denote their laws in height and on the torus by
$\mu_\hgt,\mu_\tor$. Use the same letters $X_i,U_i$
as in \eqref{eq:jets} with superscript $\mathrm{sh}$
for the short logarithm at shift $R$.
For bounded coefficients of degree at most $J$ put
\begin{equation}\label{eq:linear}
       Q=NP\cdot U^{\mathrm{sh}},\qquad
                       \Psi=\log\EE_{\tor}\exp Q .
\end{equation}
A change of size $h_0$ in $\cU$ changes
$X_i^{\mathrm{sh}}$ by $O(\Delta_0^i h_0)$,
and $\del^i g_0$ by $O(R^i h_0)$. In particular
$\|Q\|_{\mathrm{op}}\ll\Delta_0^J/q$ on these data.
The cutoff exponent $B$ in \eqref{eq:short} can be
chosen for any fixed $K$ so that
\begin{equation}\label{eq:psi}
           \Psi=N\Phi_a(P)+O(D^{-K})
\end{equation}
with any fixed number of coefficient derivatives. This
is \cite[(22.3)]{PoulyBranch}. The proof bounds the
omitted first harmonics quadratically and gains a
power on every omitted higher harmonic by decreasing
the exponent slightly while keeping it above $1/2$.

\begin{lem}\label{lem:fourier}
For any fixed $A>0$ and coefficient bounds, put
$l=\lceil K_1N\rceil$ and
$E_{2l}(x)=\sum_{j=0}^{2l}x^j/j!$. For sufficiently
large fixed $K_1$ use the positive measures
\begin{equation}\label{eq:nu}
       \dd\nu_\hgt=\e^{-\Psi}E_{2l}(Q)\dd\mu_\hgt,
           \qquad
       \dd\nu_\tor=\e^{Q-\Psi}\dd\mu_\tor .
\end{equation}
For a fixed $c_0>0$ sufficiently small,
$M=c_0L_0^s$ and $D\le\kappa L$, with $\kappa$ sufficiently
small, we have
\begin{equation}\label{eq:fourier}
   \sup_{|\lambda|\le M}
       |\widehat\nu_\hgt(\lambda)-\widehat\nu_\tor(\lambda)|
                                    \ll\exp(-AN).
\end{equation}
On any prescribed range $|Q|\le C_0N$ the weight in
height agrees with $\e^{Q-\Psi}$ to relative error
$O(\exp(-AN))$ for $K_1$ large enough.
\end{lem}

\begin{proof}
We detail why the argument for \cite[(22.8)]{PoulyBranch}
continues to the stated endpoint. The bound for arbitrary
fixed coefficient norms in \cite[Section~22]{PoulyBranch}
gives $\EE_{\tor}\exp(4|Q|)\le\exp(C_1N)$ and
$\|Q\|_{8l+4}\ll(1+\sqrt{K_1})N$. These follow by summing
the first harmonics absolutely to $D$, using the squared
bounds and independence above $D$, and summing all higher
harmonics absolutely. Thus the $L^2$ error of replacing
$\e^Q$ by the positive even truncation is
$O(\exp(-AN))$ for $K_1$ large by Taylor's formula and
the factorial bound. The pointwise assertion follows
from the same formula. The normalized weight has $L^2$
norm at most $\exp(C_2N)$.

Let $l_0=\lfloor c_1 L_0/R\rfloor$. For $c_1>0$ small,
then $\kappa$ small, the indices and sums of absolute
coefficients of the polynomial comparisons up to degree
$2l_0+4l$ are at most
$\exp(C_3(l_0+l)R)\le Y^{1/4}$, including factors
$|\lambda|\le M$ since $\log L_0\ll R$. Indeed each
single factor costs a fixed power of $D$. A frequency
$\log(a_1/a_2)$ with $a_1=a_2$ gives the torus
average by unique factorization. Every other frequency
has modulus $\gg Y^{-1/4}$ and mean exponential
$O(Y^{-3/4})$. The total comparison error $O(Y^{-1/2})$
also transfers the $L^2$ bound for polynomial weights.

In either model $\|\cU\|_{2l_0}\ll L_0^{1-s}/R$.
First powers to $L_0$ are summed absolutely, using the
weights $(1+\log(L_0/p))^J$. Above $L_0$ the moment
bound is
\[
     \ll\sqrt{l_0}
       \left(\sum_{p>L_0}p^{-2\sigma}
           (1+\log(p/L_0))^{2J}\right)^{1/2}
                               \ll L_0^{1-s}/R
\]
by the multinomial bound and the polynomial comparison.
Higher powers cost $O(R^J)$. The $L^2$ Taylor error of
degree $l_0-1$ for $\exp(\ii\lambda\cdot\cU)$ is at
most $(C_4 M L_0^{1-s}/R)^{l_0}/l_0!\le4^{-l_0}$ for
$c_0$ small after $c_1$. Use Cauchy--Schwarz with the
weight. Only $4^{-l_0}\exp(C_2N)\ll\exp(-AN)$ is required.
Since $l_0/N$ can be made larger than any fixed constant
by decreasing $\kappa$, the conclusion follows. In
particular the frequency-zero bound holds for all these
tests, without the restrictions I and II.
\end{proof}

\subsection{The relative form}

For a set $E$ in the $\cU$ coordinates write $E^b$ for its
open $b$-neighbourhood. In this paragraph $D=o(L)$.
Let $b_0,b_0^{-1}$ be bounded by fixed powers of $D$ with
$M b_0\to\infty$, and let $E$ lie within a fixed power
of $D$ of the origin. Suppose that at each $y\in E^{b_0}$
there is a test \eqref{eq:linear} with uniformly bounded
coefficients such that
\begin{equation}\label{eq:witness}
     |Q(y)|\ll N,\qquad Q(y)-\Psi\ge W_0-O(R),\qquad
                         \|Q\|_{\mathrm{op}} b_0=o(1).
\end{equation}
By \cite[Lemma~23.1]{PoulyBranch}, for arbitrary fixed
$A_0>0$,
\begin{equation}\label{eq:relativecomp}
       \mu_1(E)\le(1+o(1))\mu_2(E^{2b_0})
                            +O(D^{-A_0}\e^{-W_0})
\end{equation}
in either order of $\mu_\hgt,\mu_\tor$. It is important
that the test may depend on the point. The proof compares
the same positive convolution at that point on the two
sides before removing the weights. To check its hypotheses,
\eqref{eq:fourier} gives the Fourier estimate. Under
$\nu_\tor$ the block of primes with $x$ in a bounded
interval gives the smoothing bound used in that lemma
for every bounded test. Indeed the bounded-interval argument
in Proposition~\ref{prop:local} does not involve the
behaviour of $P$ at large positive $x$. Changing from
$X^{\mathrm{sh}}$ to $\cU$ costs fixed powers of $R$ in the
derivatives of that density. All needed tests have
$\sigma=s+O(1/R)$ and use a fixed $J$. These checks allow
\eqref{eq:relativecomp} also for the tests perturbed in
\eqref{eq:quadratic}.

\subsection*{Why no rate of divergence is required}

Here is the local argument of \cite[Section~23]{PoulyBranch}
in the present coordinates. Write $d_0=2(J+1)$ and
$\Omega=q\sqrt N$. For the density $p$ of $\nu_\tor$
the prime block above gives
\[
  \|\nabla^l p\|_\infty
   \ll_l R^{C_1(1+l)}\Omega^{-d_0-l}
   \ll_l D^{C_2}(M D^{-c_2})^l
\]
for each fixed integer $l\ge0$, with $C_2,c_2>0$
independent of $l$. Indeed the Fourier bounds on the
block allow the weight $|\lambda|^l$ at the normalized
scale, and $M\Omega\gg\sqrt N$. The other independent
summands act by convolution.

Take a nonnegative Schwartz function $K$ of integral
one positive near zero, with smooth Fourier transform
supported in the unit ball, as constructed below.
Put $K_M(v)=M^{d_0}K(Mv)$. At each $y\in E^{b_0}$
use the two measures in \eqref{eq:nu} with the test
chosen there. Convolve with $K_M$ truncated to
$|v|\le b_0$. The truncated kernel lies between
$K_M(v)(1-|v|^2/b_0^2)$ and $K_M(v)$. For each
of these full kernels the two convolutions agree up
to an arbitrary inverse power of $D$ by
\eqref{eq:fourier}, since their Fourier support lies
in $|\lambda|\le M$ and the Fourier $L^1$ norms are
$O(M^{d_0})$.

On the torus the difference between upper and lower
bounds at $y$ is
\[
         (Mb_0)^{-2}\int |x|^2K(x)p(y-x/M)\dd x .
\]
The integral is bounded by a constant times the
truncated convolution plus $O(D^{-A_1})$ for any
fixed $A_1$. In fact the Taylor polynomial $P_l(x)$
of $p(y-x/M)$ through order $l-1$ has error
$O_l(D^{C_2-c_2l}|x|^l)$. By equivalence of norms on
this finite-dimensional polynomial space,
\[
   \int |x|^2K(x)|P_l(x)|\dd x
                   \ll_l\int_{|x|\le1}K(x)|P_l(x)|\dd x .
\]
Use $l$ sufficiently large, return to $p$ on the
right and use $Mb_0>1$. This gives relative error
$O((Mb_0)^{-2})$ plus arbitrary polynomial saving
between the two truncated convolutions.

Within each truncated convolution the weight is
$(1+o(1))\exp(Q(y)-\Psi)$ by \eqref{eq:witness} and
Lemma~\ref{lem:fourier}. Divide by it before
integrating in $y$. The reciprocal costs at most
a polynomial times $\exp(-W_0)$. The resulting
pointwise inequalities involve only the original
measures, so no measurable choice of the tests is
needed. Integrate over $E^{b_0}$, taking $A_1$
large enough for all polynomial losses. Each point
of $E$ contributes the truncated mass $1+o(1)$
and points outside $E^{2b_0}$ contribute zero.
This gives \eqref{eq:relativecomp} in both directions.

\subsection{Upper bounds by a grid}\label{sec:grid}

For later use, if every eligible point of a good cell
admits a bounded test with $Q-\Psi\ge W$, then the
frequency contributed by these points is
\begin{equation}\label{eq:grid}
                          \ll \exp(-W+O(R)).
\end{equation}
Here $|Q|\ll N$ follows from \eqref{eq:bounds}. Use
a grid in the point in the cell and in the coefficients,
with mesh $D^{-C_5}$ for a sufficiently large fixed $C_5$.
All first derivatives of the short data are polynomially
bounded by absolute summation. The same is true for
$\Psi$, since derivatives of the exponent are bounded
before averaging. Thus the test loses $O(1)$ at a grid
point. Translation by a bounded imaginary offset only
rotates prime phases. Use \eqref{eq:nu} at frequency zero,
pay the polynomial number of grid points and the $O(N)$
indices per good cell, and integrate over translations.
These losses give $O(R)$ in the exponent. On the torus
one can use the exponential itself. Costs computed with
the full data can be used here by \eqref{eq:accuracy}
and \eqref{eq:psi} with precision chosen first.

\section{A lower bound at a single mean}\label{sec:lower}

The grid gives the upper estimates in the larger
range \eqref{eq:wide}. For a lower estimate there
it would be wasteful to request a relative comparison
over every position of the roots. It is enough to
force a suitable configuration at one mean.

\begin{lem}\label{lem:one}
Let $P$ be of type I or II. Set $U_*=\nabla\Phi_a(P)$
and
\[
         I_*=N(P\cdot U_*-\Phi_a(P)).
\]
Let $\cU_*$ be the image of $HU_*$ on changing shift
from $R$ to $R_0$. For a sufficiently large fixed $K_2$,
the probability of
\begin{equation}\label{eq:ball}
             |\cU-\cU_*|\le K_2 L_0^{-s}
\end{equation}
is at least $\exp(-I_*-O(R))$ on the torus and in
height for $D\le\kappa L$ with $\kappa$ sufficiently
small. The same is true with $\cU$ formed from $g$ on
good cells if the precision and exceptional rate in
Lemma~\ref{lem:cells} are taken sufficiently large.
\end{lem}

\begin{proof}
In real dimension $d_0=2(J+1)$ take a nonnegative
Schwartz function $K$ of integral one with Fourier
transform supported in the unit ball. One can use
the normalized squared modulus of the Fourier transform
of a smooth bump in the half ball. Fix $b_0$ large
enough that
\[
           f(y)=K(y)(1-|y|^2/b_0^2),\qquad
                              \int f\ge1/2 .
\]
The Fourier support is unchanged as a bound. This
function is nonpositive off the ball of radius $b_0$.

Put $\Omega=q\sqrt N$. The change of shift is triangular
with real determinant one and inverse of norm
$O(\Delta_0^J)$. Under $\nu_\tor$ we have
\begin{equation}\label{eq:minor}
 \int f(M(\cU-\cU_*))\dd\nu_\tor
 =(M\Omega)^{-d_0}
       \left(\varphi_{\Sigma_P}(0)\int f+o(1)\right).
\end{equation}
Indeed the local limit in \eqref{eq:density} holds also
for the short data. The same proof omits the tail
beyond $D^B$, with mean and covariance differences
controlled by \eqref{eq:psi}. Alternatively the
Fourier domination only uses a prime block retained in
the short sum and the omitted terms in the logarithmic
moment and its derivatives are arbitrarily small.
After the change of variables in \eqref{eq:minor}
the argument of the density differs from zero by
$o(1)+O(\Delta_0^J |y|/(M\Omega))$,
since $M\Omega\gg\sqrt N$. The uniform density bound
and integrability give \eqref{eq:minor}.

The Fourier $L^1$ norm of the test is invariant under
translation and dilation. Lemma~\ref{lem:fourier}
thus gives the same lower bound up to a constant
factor for $\nu_\hgt$. Everything in the prefactor of
\eqref{eq:minor} is bounded above and below by fixed
powers of $D$ in the respective directions. Positivity
of the measures and boundedness of $f$ give a polynomial
lower bound on the mass of the ball of radius $b_0/M$.
There
\[
         Q-\Psi=I_*+O(1+\Delta_0^J/(Mq))=I_*+O(1)
\]
because $(1+\log(L_0/D))^J(D/L_0)^s$ is bounded.
Also $|Q|\ll N$. Remove the weight and use
Lemma~\ref{lem:cells} with $A$ larger than the rate
$I_*/N$ by a fixed margin. Its approximation error in
the shifted data is $o(L_0^{-s})$ for sufficiently
large $K$, absorbed by increasing $K_2$.
\end{proof}

We will use \eqref{eq:ball} to move from the mean to
actual zeros. In a disc of fixed radius in the variable
$v$ at scale $\ell_j$, Taylor's formula for
$g(w+\ell_jv)-g(w)$ through degree $J$ has error
\begin{equation}\label{eq:taylor}
                 O_{C_6,J}(N\eta_j^{J+1})
                              \qquad (|v|\le C_6)
\end{equation}
on good cells, by \eqref{eq:accuracy} on the larger
physical disc of radius $1/R$. The same holds for any
fixed number of derivatives on a smaller $v$-disc.
At fixed $s<1$, both $\eta_r,\eta_m$ decrease as powers
of $D$ up to logarithms. Thus we may first specify
any fixed power precision, then $J$, then the bounds
for the data. In the estimates for $D\le\kappa L$
we fix the Taylor precision and the cap exponent $B_0$,
then the required orders and the precision for the
short logarithm. After the good-cell and test bounds
have been fixed we decrease $\kappa$ for the polynomial
lengths in Lemma~\ref{lem:fourier}. The variations in \eqref{eq:ball} of
$\ell_j^i g^{(i)}$ for $1\le i\le J$ are
$O(\eta_j^iL_0^{-s})$. All uses of Taylor approximation
in an exponential after subtracting the constant term
will be on bounded ranges of that variation of $g$.

To pass from probability to a lower bound for the
frequency, choose the height of the centre uniformly
in the interval with one unit removed at each end.
An index within distance less than one of such a centre
can serve at most a length two of translations. Hence
the probability of forcing an admissible index there
is at most a constant times the frequency. On the
torus use stationarity and the same integration over
translations. This suffices for logarithmic estimates.

\section{Proof of the two rates}\label{sec:rates}

In the following formulas $j$ is $m$ or $r$ and the scale
always corresponds to that subscript. At a prospective
starting point put
\[
          z=g/B_j,\qquad A_i=\ell_j^i g^{(i)}
                              \quad (1\le i\le J).
\]
The exact triangular relations are
\begin{align}
 U_i&=R^{i-j}\left(z+\sum_{l=1}^i\binom il
                       \eta_j^{j+1-l}A_l\right)
                                      &&(0\le i\le j),\label{eq:low}\\
 A_{j+1}&=-z-\sum_{l=1}^j\binom{j+1}l\eta_j^{j+1-l}A_l
                     +U_{j+1}/R .                    \label{eq:next}
\end{align}
For $i>j$ the formula is $\eta_j^{i-j-1}$ times
a fixed linear combination of $z$, the
$\eta_j^{j+1-l}A_l$ for $l\le j$, and
$U_b/R^{b-j}$ for $j<b\le i$. This follows by binomial
inversion. In particular, for bounded data
$z,A_{1:j},U_{j+1:J}$ all the $A_i$ are bounded.
A subscript $i:l$ denotes the indicated list of indices
including both endpoints.

\begin{proof}[Proof of Theorem~\ref{thm:rates}]
On good cells the possibilities are those of
Lemma~\ref{lem:two}. Use \eqref{eq:grid} with the
degree $j$ test from \eqref{eq:dual} at the point in
\eqref{eq:target}. These tests have bounded coefficients
since $a,z$ are in compact sets, with $|z|$ bounded away
from zero. By Proposition~\ref{prop:local} their cost
divided by $N$ is
\[
                C_{j+1}\e^{\gamma a}|z|^\gamma+o(1).
\]
Here $a\ge0$ and $|z|\ge1$ for $j=m$, while
$|z|\ge p_c-o(1)$ for $j=r$. This gives both upper
bounds on frequency. With the corresponding lower
bounds it also proves the convergence in probability
of the two moduli, and $a\cp0$ in both classes, by the
strict increase of the cost. For $j=m$ it implies
$z\cp e$.

\subsection*{An extended cluster near a minimizing polynomial}

Pass to a sequence with $c\to c_0>0$. Fix $z$ real of
sign $e$ with $|z|>p_{c_0}$. Take a minimizing polynomial
in \eqref{eq:poly} and scale it as in
Lemma~\ref{lem:exist} so that its last derivative is
$-z$. Its $m$ specified roots lie strictly within radius
$c_0$. At $\sigma=s+1/R^2$ prescribe the means of
$U_{0:r}$ by \eqref{eq:low} with $j=r$ and the first
$r$ coefficients in derivative units of this polynomial.
A test of degree $r$ solving the mean equations exists.
Indeed on that degree space the mean maps converge
in $C^1$ near the optimizer in \eqref{eq:dual} by
Proposition~\ref{prop:local}, and the limiting Hessian
is positive definite. The remaining means are bounded.

In the ball of Lemma~\ref{lem:one},
\eqref{eq:next} and \eqref{eq:taylor} give convergence
of the local logarithm without constant to the chosen
polynomial. There is a root tending to zero in these
units, with $m-1$ neighbours strictly within the
required radius after recentering. This follows by
Rouch\'e on small disjoint circles about the limiting
roots, with no simplicity requirement. Since
$\ell_r=o(R^{-2})$ the starting root stays in the
strip. The logarithm changes by $O(1)$, immaterial
since $B_m/B_r\to0$. The bound from the ball has rate
$C_{r+1}|z|^\gamma+o(1)$. Let $|z|$ decrease to $p_{c_0}$.

\subsection*{A compressed cluster at a multiple root}

At the same $\sigma$ prescribe $z=e(1+1/R)$ and use
$j=m$ in \eqref{eq:low}. Take $A_{1:m}$ in a neighbourhood
of any solution of \eqref{eq:fibre} at $z=e$. Solve
again for the degree $m$ test. The remaining means
are bounded smooth functions of $A_{1:m}$ with uniformly
bounded first derivatives, by the inverse Hessian
and Proposition~\ref{prop:local}. Form
\[
         P_J(v)=\sum_{i=1}^J A_i v^i/i!
\]
from the mean data, using \eqref{eq:next} and its
continuations. The coefficients of $\exp P_J$ of
orders $k$ through $k+m-1$ converge in real $C^1$
to the map in \eqref{eq:fibre}. Its Jacobian at the
chosen solution is invertible. Adjust $A_{1:m}$ by
$o(1)$ to make the $m$ coefficients vanish exactly
at the mean. The coefficient of the next order stays
bounded away from zero.

Put $\delta_h=h/\ell_m=o(1)$. On $|v|=\delta_h/4$,
$|(\exp P_J)^{(k)}(v)|\gg\delta_h^m$ for the adjusted
mean. The error in \eqref{eq:ball} for the derivative
of the exponential after removal of the constant
is $O(\eta_m L_0^{-s})$ plus an arbitrarily small fixed
power of $D^{-1}$ by \eqref{eq:taylor} on a larger
fixed disc. Since
\begin{equation}\label{eq:small}
                    \delta_h^m/\eta_m=H h^m ,
\end{equation}
the second inequality of \eqref{eq:wide} with $K_0$
sufficiently large makes the error smaller than the
boundary modulus. Choose $B_0$ sufficiently large that
$D^{sB_0}H h^m\to\infty$ for the cap on $L_0$. Thus
$m$ indices lie within $h/4$ of the centre and each
can serve as a start. A change of $O(1)$ in $g$ is
smaller than the margin $B_m/R$. The rate is
$C_{m+1}+o(1)$. The subsequence argument for $c$ proves
uniformity.
\end{proof}

\section{The two reference costs at finite \texorpdfstring{$D$}{D}}\label{sec:large}

The errors in \eqref{eq:rates} have to be reduced twice.
To locate the transition roughly we shall need errors
smaller than any fixed power of $1/R$. To see the
transition itself we shall need $o(1)$ in a difference
of \emph{total} costs. We first describe the two
optimization problems giving the rough location.

\subsection{The coefficient setting the radius}

For the compressed class we shall prescribe $z=g/B_m$,
with $e\Re z\ge1$. Dropping terms of order $\eta_m$ in
\eqref{eq:low} leaves a prescribed mean $R^{i-m}z$
for $U_i$ up to $i=m$. This will give the first problem.

For the extended class put $z=g/B_r$ and $\eta=\eta_r$.
Here the relevant size is that of the last coefficient
in \eqref{eq:next}. An error of order $1/R$ in this
coefficient matters even for the first correction to
the centre. Use instead
\begin{equation}\label{eq:extended}
     Z=z-U_{r+1}/R,\qquad
       Y_i=U_i-U_{r+1}/R^{r+1-i}\qquad (0\le i\le r).
\end{equation}
Then
\begin{align}
  Y_i&=R^{i-r}\left(Z+\sum_{l=1}^i\binom il
                           \eta^{r+1-l} A_l\right),\label{eq:extendedY}\\
  A_{r+1}&=-Z-\sum_{l=1}^r\binom{r+1}l
                                  \eta^{r+1-l} A_l .\label{eq:extendedA}
\end{align}
On bounded data $Z,A_{1:r},U_{r+1:J}$ the polynomial
$G_J(v)=\sum_{l=1}^J A_l v^l/l!$ thus satisfies
\begin{equation}\label{eq:extapprox}
       G_J(v)=\sum_{l=1}^r A_l v^l/l!
                       -Zv^{r+1}/(r+1)!+O(\eta)
\end{equation}
on fixed compact sets with all fixed derivatives.
Dropping terms of order $\eta$ gives a prescribed
mean $R^{i-r}Z$ for $Y_i$ up to $i=r$.

\subsection{Definitions}

For $j=m$ or $r$, and $P$ of degree at most $j$, write
\begin{equation}\label{eq:tests}
  \begin{aligned}
   \cL_m P(x)&=P(x),\\
   \cL_r P(x)&=P(x)-P(R)(x/R)^{r+1}\\
       &=(1-x/R)\sum_{i=0}^r P_i x^i
                                    \sum_{b=0}^{r-i}(x/R)^b.
  \end{aligned}
\end{equation}
Thus $\cL_r P\cdot U=P\cdot Y$ for the vector of
\eqref{eq:extended}. For $\zeta_0\ne0$ with
$p=|\zeta_0|$, define
\begin{equation}\label{eq:reference}
 j_j^0(a,p)=\max_{\deg P\le j}
   \left\{\Re\left(\overline{P(R)}R^{-j}\zeta_0\right)
                                  -\Phi_a^0(\cL_j P)\right\}.
\end{equation}
The place of $\zeta_0$ will be taken by $z$ or $Z$.
Denote the maximizer by $P^0_{[j]}(a,\zeta_0)$,
its image under $\cL_j$ by $T_j^0$ and the full vector
$\nabla\Phi_a^0(T_j^0)$ by $M_j^0(a,\zeta_0)$.
These last three depend also on $D$. We write $T^0,M^0$
when $j=r$.

On compact sets of $a,\zeta_0$ with $\zeta_0\ne0$,
these definitions are valid for large $D$. The function
in \eqref{eq:reference} is strictly concave by positive
definiteness of the projection variance on the primes.
Near the limiting solution of \eqref{eq:dual} its mean
equations and all fixed derivatives converge to those
of the limiting problem, by I for $j=m$ and II for
$j=r$ in Proposition~\ref{prop:local}. Invert the
Hessian there. Rotation of $\zeta_0$ rotates the
maximizer, $T_j^0$ and $M_j^0$ by the same amount.
In particular, with convergence also in all fixed
derivatives,
\begin{align}
 j_j^0(a,p)&=C_{j+1}\e^{\gamma a}p^\gamma+o(1),
                                                   \label{eq:refcost}\\
 [x^j]T_j^0&=\big(\beta_{j+1}\e^{\gamma a}p^{\gamma-1}
                          +o(1)\big)\zeta_0/p .      \label{eq:refcoef}
\end{align}
The derivative of the cost with respect to $p$ has
the same limit as the modulus of this coefficient.
In particular $j_j^0$ increases strictly in both
arguments on these sets.

\section{Concentration for the extended class}\label{sec:spread}

In this section $\eta=\eta_r$. We give bounds uniformly
for $c$ in a fixed compact positive interval. All the
estimates of frequency apply on the torus and in height
for $D\le\kappa L$ with $\kappa$ small.

\begin{lem}[Matching roots]\label{lem:match}
Consider the compact family of polynomials on the right
of \eqref{eq:extapprox}, without the error, with coefficients
in fixed compact sets and $|Z|$ bounded below. Suppose
two logarithms without constant are sufficiently close
to the same member on a sufficiently large fixed disc
and differ by at most $\epsilon$ there. On a prescribed
smaller disc the roots of their $E_k$ can be matched
with errors $O(\epsilon^{1/r})$, with multiplicity.
The matching may use roots in a larger disc and covers
every root in the smaller disc on either side.
For the compact subfamily attaining the minimum
after scaling and translation, one can use $1/l_*$
in place of $1/r$.
\end{lem}

\begin{proof}
Choose an intermediate circle about zero free of roots
for one member, and disjoint small closed discs inside
it around its roots there, with root-free boundaries.
Each disc contains at most $r$ roots by Lemma~\ref{lem:gap}.
Boundary lower bounds and counts persist in a neighbourhood
by Cauchy's estimates and Rouch\'e. Inside each small
disc divide the first derivative expression $E_k$ by
the monic product of its root factors there. The
quotient has a positive lower bound in modulus from the
boundary bound by the minimum principle. On the complement
of the discs we have a direct lower bound. Hence at
distance at least $u\le1$ from the roots in the intermediate
circle, the modulus inside the circle is $\gg u^r$.
The change in $E_k$ is $O(\epsilon)$. Apply Rouch\'e
on each connected component of the union of discs of
radius $C\epsilon^{1/r}$ around the first roots, increasing
$C$ slightly to avoid tangencies if needed. The components
have diameter $O(\epsilon^{1/r})$. We may keep all these
discs inside the intermediate circle by shrinking the
neighbourhood first. Take a finite subcover, using
smaller neighbourhoods for the initial closeness.
For the last assertion apply the proof to that
subfamily with \eqref{eq:rootindex}. Its compactness
with the indicated coefficient bounds follows by
continuity of roots, since the starting root in any
such representation is bounded.
\end{proof}

\begin{prop}\label{prop:spread}
For the extended frequency,
\begin{equation}\label{eq:rough}
      -N^{-1}\log\rho_r=j_r^0(0,p_c)+O(\eta^{1/r}).
\end{equation}
For any fixed $B_1>2J+10$, put $\xi=R^{-B_1}$. Up to
an $o(1)$ fraction of this class we have
\begin{equation}\label{eq:frozen}
   0\le a\le\xi,\qquad
   \big||Z|-p_c\big|\le\xi,\qquad
                |U-M^0(a,Z)|\le\xi .
\end{equation}
The discarded fraction is $O(\exp(-c_0 N\xi^2))$ for
some $c_0>0$, also if $\xi$ in the restrictions is
multiplied by any fixed positive constant.
\end{prop}

\begin{proof}
On the good cells Lemma~\ref{lem:two} gives the compact
bounds needed in \eqref{eq:extapprox} with $|Z|\gg1$.
The Taylor error in \eqref{eq:taylor} can be taken smaller
than $\eta$. Match the $m$ specified roots to polynomial
roots and recenter on the matched starting root. By
Lemma~\ref{lem:exist},
\[
          d|Z|^{-1/(r+1)}\le c+O(\eta^{1/r}),
                \qquad |Z|\ge p_c-O(\eta^{1/r}).
\]
At such a point the test $T^0$ gives
\begin{equation}\label{eq:w0}
 T^0\cdot U-\Phi_a(T^0)=j_r^0(a,|Z|)+O(\eta)
\end{equation}
by \eqref{eq:extendedY} and \eqref{eq:harm}. Use
\eqref{eq:grid} and \eqref{eq:refcost}.

For the opposite bound choose a minimizer from
Lemma~\ref{lem:exist}, scaled to
$Z=e(p_c+C_1\eta^{1/r})$. At $a=\eta$ prescribe
the means of $Y$ by \eqref{eq:extendedY} using its
first $r$ derivatives $A_l$. In particular the first
mean fixes $Z$. Using the full $\Phi_a$ in the family
$\cL_r P$, the test achieving these means differs by
$O(\eta)$ from $T^0$ by Proposition~\ref{prop:local}
and inversion as in \eqref{eq:reference}.
The remaining coordinates have bounded means.

Use Lemma~\ref{lem:one}. On its ball the $A_{1:r}$
change by $O(\eta L_0^{-s})$, and $Z$ changes by
$O(L_0^{-s}/B_r)$, by \eqref{eq:extended} and the
change of shift. Thus the model differs from the chosen
polynomial by $O(\eta)$ on fixed discs. The constants
can be taken independently of fixed $C_1$ once $D$
is sufficiently large. The loss $O(\eta^{1/r})$ in
matching, including the change of start, is allowed
for by taking $C_1$ large. The start moves by
$O(\ell_r\eta^{1/r})$ and remains inside the strip.
Since $z=Z+O(1/R)$ and $B_m=o(B_r)$ the value condition
and class are automatic. The cost divided by $N$ is
$j_r^0(0,p_c)+O(\eta^{1/r})$, giving \eqref{eq:rough}.

The first two exclusions in \eqref{eq:frozen} cost
$\gg N\xi$ by \eqref{eq:w0} and \eqref{eq:refcost}.
For the last add $\Delta=t_0(U-M^0)$ to the test with
$t_0>0$ a small constant. The linear gain in the
cost per $N$ is
\[
 t_0|U-M^0|^2+O(t_0|U-M^0|R^{C_2}D^{s-1})
\]
by \eqref{eq:harm}, and the loss from curvature is
$O(t_0^2|U-M^0|^2)$ by \eqref{eq:quadratic}. The net
gain is $\gg\xi^2$ on the set being excluded. Use
\eqref{eq:grid} again, since $N\eta^{1/r}+R=o(N\xi^2)$.
\end{proof}

\subsection{The full density near the chosen means}

On the range \eqref{eq:frozen}, enlarged by fixed factors
and allowing $|a|\ll\xi$, let $P(a,U)$ solve
$\nabla\Phi_a(P)=U$. Such a test exists, with
$P(a,U)=T^0+O(\xi)$. Indeed on the ball of radius
$R^{-J-2}$ about $T^0$ the family II bounds give a
uniformly invertible Hessian and bounded third derivatives.
The error \eqref{eq:harm} is $o(\xi)$. Thus local inversion
on this ball covers the required range. Define
\begin{equation}\label{eq:full}
  j(a,U)=P(a,U)\cdot U-\Phi_a(P(a,U)),\qquad
             \Sigma(a,U)=\nabla^2\Phi_a(P(a,U)).
\end{equation}
The gradient in $U$ is $P(a,U)$ and the second
derivatives in $(a,U)$ are bounded. At fixed $U$,
\begin{equation}\label{eq:depth}
     \del_a j=-\del_a\Phi_a(P(a,U))=A_c+o(1)
\end{equation}
by \eqref{eq:refcost} and the convergence of the
derivatives. The untilted density of the full $U$ on
the torus is uniformly
\begin{equation}\label{eq:fulldens}
       (1+o(1))\left(\frac N{2\pi}\right)^{J+1}
           \frac{\exp(-Nj(a,U))}{\sqrt{\det\Sigma(a,U)}}
\end{equation}
by \eqref{eq:density} at the mean. This formula lets us
move high coefficients as well as the ones responsible
for the initial cost.

\section{Dilating the cluster}\label{sec:shift}

Suppose the list of minimizing configurations is
unknown. Several distances from the starting point
may equal the prescribed radius. Even the multiplicity
of the starting root could affect an integral over
root positions. A change of variables on the logarithm
bypasses both issues.

Let $\rho_r(c;u)$ use the additional restriction
$a=R(\Re w-s)\ge u/N$ at the starting index, for
bounded $u\ge0$. Thus $\rho_r(c;0)=\rho_r(c)$.

\begin{prop}\label{prop:shift}
For bounded real $x$ and bounded $u\ge0$,
\begin{equation}\label{eq:shift}
      \frac{\rho_r^\tor(c+x/N;u)}{\rho_r^\tor(c)}
                    =\exp(\lambda(c)x-A_c u)+o(1).
\end{equation}
\end{prop}

\subsection{The map on coefficients}

In the range of \eqref{eq:fulldens} with bounded $A_{1:r}$,
replace $G_J(v)$ by $G_J(v/t)$, $t=1+O(1/N)$, keeping
$g$ fixed. All roots of $E_k(G_J)$ are multiplied by
$t$, including multiplicity. The map on $U$ has real
Jacobian $t^{-J(J+1)}$ and satisfies
\begin{align}
 U'_j&=\sum_{i=0}^j\binom ji t^{-i}
                          [R(1-1/t)]^{j-i}U_i,\label{eq:linearshift}\\
 U'_j-U_j&=(t-1)j(RU_{j-1}-U_j)+O(R^2/N^2)
                                     \qquad(j\ge1).\label{eq:dshift}
\end{align}
Indeed the derivatives $\del^i g$ scale by $t^{-i}$.
For $1\le j\le r$ the linear coefficient in
\eqref{eq:dshift} is $O(\eta)$ by \eqref{eq:low}.
For $j=r+1$ it is $(r+1)RZ+O(R\eta)$.
Here and through the end of Section~\ref{sec:transport}
write $\eta=\eta_r$.

We have $[x^{r+1}]T^0=-[x^r]T^0/R+O(R^{-2})$ by
\eqref{eq:tests} and all higher coefficients vanish.
Using \eqref{eq:refcoef} in the first variation gives
\begin{equation}\label{eq:dilcost}
   N(j(a,U')-j(a,U))
        =-N(t-1)(r+1)A_c+o(1).
\end{equation}
The gradient error contributes $O(R\xi)$ and the
quadratic remainder $O(R^2/N)$. Changing $a$ at fixed
data by $u/N+O(\eta/N)$ adds $A_c u+o(1)$ to the total
cost, also for signed $u$, by \eqref{eq:depth}.
We may simultaneously increase $e\Re g$ by any
signed constant $b_0$ with
\begin{equation}\label{eq:levelcost}
                          R^J|b_0|/q=o(1).
\end{equation}
Indeed this adds $eR^j b_0/H$ to $U_j$ and leaves
$G_J$ unchanged. In particular $b_0=O(1/N)$ is allowed.
The new data stay in the range with slightly larger
fixed margins, since $M^0$ has bounded derivatives and
the changes in $U,Z,a$ are $o(\xi)$. The same is true
along the paths used for the first variations.
The Jacobian and ratio of determinants in
\eqref{eq:fulldens} are $1+o(1)$.

\subsection{Area measured near a start}

Distribute the mass of each admissible index uniformly
on the disc of radius $\omega\ell_r$ about it, with
$\omega=1/N$. After this distribution, the expected
mass per unit height on the torus is still the
frequency, by vertical stationarity and Fubini. At a
measuring point of abscissa $s+a/R$, integrate the
number of admissible starts within the disc against
\begin{equation}\label{eq:area}
                         \frac{\dd a}{R\pi\omega^2\ell_r^2}
\end{equation}
and take the expectation. The abscissas of measuring
points here are allowed to run outside the strip.
Equivalently one can integrate on a long height
interval and let its length tend to infinity with the
parameters fixed. In height the analogous formula
uses the normalized height measure, with the endpoint
error of Section~\ref{sec:primes}.

On good cells a start satisfying \eqref{eq:frozen}
gives measuring data satisfying the enlarged bounds
with $|a|\le2\xi$, and bounded $A_{1:r}$. Indeed the
translations are $O(\eta/N)$ in $a$, $O(1/N)$ in $g$
by boundedness of the local logarithm without constant,
and $O_J(\eta/N)$ in $U$ by
$\del X_i=X_{i+1}-RX_i$ and \eqref{eq:bounds}, using
one extra order there. In the other direction, on
bounded measuring data as in \eqref{eq:extapprox} the
same bounds for $a,g$ hold at all roots at distance
$O(1/N)$ in $v$. Compare true and polynomial roots by
Lemma~\ref{lem:match}, using first \eqref{eq:extapprox}
for proximity to the family and then \eqref{eq:taylor}
for the error. With $J$ large enough the matching costs
at most $\epsilon_N=N^{-2}$ in $v$.

\begin{proof}[Proof of Proposition~\ref{prop:shift}]
Compare $(c_1,u_1)$ with $(c_2,u_2)$ where
$c_1=c$, $c_2=c+x/N$, with both $u_i\ge0$ bounded.
For the first use, take $u_1=0$. In the area formula
for the first count, discard indices as in
Proposition~\ref{prop:spread}. On the retained range
bound the count above by the number of polynomial
roots satisfying the following tests, integrated
at the measuring point.
\begin{itemize}
\item The root has modulus at most $\omega+\epsilon_N$
and $m$ roots including itself lie within $c_1+2\epsilon_N$
of it, in units of $\ell_r$.
\item The data satisfy $a\ge u_1/N-C_1\eta/N$ and
$e\Re g\ge B_m-C_1/N$.
\item The enlarged bounds just described hold.
\end{itemize}
Here $C_1$ is sufficiently large and the upper cutoff
on the starting abscissa is automatic for small $|a|$.
We bound each contributing index once. The local number
of roots is bounded in this test by the compact family
argument in Lemma~\ref{lem:match}.

In the integral of \eqref{eq:fulldens} apply the map
above with
\[
      t=\frac{c_2-2\epsilon_N}{c_1+2\epsilon_N},\qquad
      \Delta a=(u_2-u_1)/N+C_2\eta/N,\qquad b_0=C_2/N.
\]
Take $C_2$ large enough for both passages between
measuring point and root. The transformed integral
has gained a factor
$\exp(\lambda(c)x-A_c(u_2-u_1))+o(1)$.
On good cells each image start gives a true index at
the new thresholds within radius
$\omega'\ell_r$, where
\[
              \omega'=t(\omega+\epsilon_N)+\epsilon_N
                                      =(1+o(1))\omega.
\]
It belongs to the extended class since
$|g|/B_r=p_c+o(1)$. The injection is on indices, even
at a common root. The integral now has an upper bound
given by the true frequency for $(c_2,u_2)$ times
$(\omega'/\omega)^2$, apart from the negligible
bad-cell errors of Section~\ref{sec:primes}. Here
one uses the total area with the \emph{new} measuring
radius. This avoids a boundary estimate for the
number of starts inside the first disc.

The result first gives a lower bound of the asserted
size for $\rho_r^\tor(c_2;u_2)$ relative to
$\rho_r^\tor(c_1)$. Thus the absolute exclusions of
Proposition~\ref{prop:spread} for $c_2$ are negligible
also with the depth restriction, since their bound
using \eqref{eq:rough} and \eqref{eq:w0} allows the
bounded change in $Nj_r^0(0,p_c)$. We may interchange
the two tests to conclude.
\end{proof}

\section{Transport of the extended count}\label{sec:transport}

\begin{prop}\label{prop:transport}
For $L^s/(\eta_r N^{l_*})\to\infty$ and bounded $u\ge0$,
\[
                     \rho_r^\hgt(c;u)\sim\rho_r^\tor(c;u).
\]
In particular \eqref{eq:shift} holds in height as well.
In both models the extended class has law \eqref{eq:marksE}.
\end{prop}

\begin{proof}
We will compare areas before returning to the true
zeros. The extra difficulty here is that the density
\eqref{eq:fulldens} is available only on the torus.

\subsection*{Choosing the precision}

We have $\eta N^{l_*}/D^s=D^{l_*-s-(1-s)/(r+1)}R^{1-l_*}
\alpha^{-1/(r+1)}$, which grows at a power rate, so
$D=o(L)$. With $B_0$ large in Section~\ref{sec:compare}
we can choose $\epsilon$ between two fixed powers of
$D$ with
\begin{equation}\label{eq:extsmooth}
    M\epsilon\to\infty,\qquad
    \eta N^{l_*}\epsilon=o(1),\qquad R^J\epsilon/q=o(1).
\end{equation}
Smoothing at this precision in $\cU$ changes $g$ by
$O(\epsilon)$ and the derivative data $A_i$ by
$O(\eta^i\epsilon)$ for $i\ge1$, while $U_i$ changes
by $O(R^i\epsilon/H)$. In the model without constant
the change is $O(\eta\epsilon)$. We can use the
last assertion of Lemma~\ref{lem:match}. Indeed on
the retained data $|Z|=p_c+o(1)$ and the $m$ indices
have distances from the start at most $c+o(1)$.
By compactness every limiting polynomial therefore
attains the minimum after scaling and translating.
This applies to the polynomial tests with vanishing
margins as well. Thus the error in the radii is bounded by a fixed multiple
of
\[
                 \epsilon'_N=N^{-2}
                         +(\eta\epsilon)^{1/l_*}=o(1/N).
\]
This allows for Taylor truncation and the use of the
short logarithm by choosing $J$ first for \eqref{eq:taylor},
then taking the precision in \eqref{eq:accuracy}
sufficiently high. The changes in the level are allowed
for by \eqref{eq:levelcost}. The compact data and the
bounds in \eqref{eq:frozen} can be enlarged by successive
fixed factors throughout.

\subsection*{An absolute error small enough for the count}

Consider the polynomial test in the proof of
Proposition~\ref{prop:shift} at $(c,u)$. Enlarge the
two radii by fixed multiples of $\epsilon'_N$, the
depth range by $O(\eta/N)$ and the level range by
$O(1/N+\epsilon)$, in addition to fixed enlargements
of the compact and concentration bounds. Use constants
large enough for the finitely many passages below,
including all smoothing neighbourhoods. Let $W_0$
be the infimum of $Nj(a,U)$ on this outer set with at
least one start, including variation in $a$ and imposing
no realizability condition on the data. At every point
in this set $P(a,U)$ gives \eqref{eq:witness} by
\eqref{eq:psi} and \eqref{eq:extsmooth}. The pointwise
bound on $Q$ follows from boundedness of $U$.

We need the sharper lower bound
\begin{equation}\label{eq:polymin}
                 \rho_r^\tor(c;u)\gg D^{-C_1}\exp(-W_0)
\end{equation}
for some fixed $C_1$. If the outer set is empty there
is no error term to handle. Otherwise choose data
within one unit of the infimum. Contract the polynomial
roots by $t=1-C_2/N$ with $C_2>0$ fixed. A chosen
start still has modulus $O(1/N)$ and its $m$ distances
are now at most $c-c_1/N$ for fixed $c_1>0$. Increase
$a$ and $e\Re g$ by sufficiently large fixed multiples
of their respective margins above, adding $N^{-2}$ to
each increment. Take these multiples large enough
for the passage from centre to root and a measuring
radius $C_3/N$ in $v$, with $C_3$ fixed sufficiently
large. The increase of $Nj$ is bounded by
\eqref{eq:dilcost} and \eqref{eq:levelcost}.

A ball of some radius $D^{-C_4}$ in $(a,U)$ still
keeps these conclusions with half the strict margins.
Indeed the changes of linear coordinates have polynomial
norms and Lemma~\ref{lem:match} costs at worst a fixed
power. Choose $C_4$ also to keep the change in $Nj$
bounded. All tests on this ball imply a true start
on good cells, by the Taylor estimate with matching
precision $N^{-2}$. Its volume and the normalization
of the area cost at most powers of $D$ in the lower
estimate. Integrate \eqref{eq:fulldens} on the ball
and use the upper bound by the true area with radius
$C_3/N$. The bad-cell errors are negligible since
$W_0=O(N)$, proving \eqref{eq:polymin}.

\subsection*{Comparison in both directions}

Write the bounded number of polynomial starts as
a sum of indicators of having at least $l$ starts,
$l\ge1$. An enlargement in the data moves all these
starts at once by the matching lemma. The sets are
measurable, for instance by continuity of the local
multisets on discs with root-free boundaries.
Apply \eqref{eq:relativecomp} to each indicator at
fixed $a$, with $b_0=\epsilon$. After integrating in
\eqref{eq:area} the absolute errors are negligible by
\eqref{eq:polymin} with $A_0$ chosen sufficiently large.
The use of the full and short logarithms on good cells
may be interchanged with the stated margins.

For the upper bound in height pass to these tests
on the short data and enlarge them upon comparison
to the torus. Use the density \eqref{eq:fulldens}
there. A contraction $t=1-O(\epsilon'_N)$ and increases
in $a,e\Re g$ by fixed multiples of the respective
margins recover the required thresholds for the
true torus area. The relative factor is $1+o(1)$
by \eqref{eq:dilcost}, \eqref{eq:levelcost} and the
ratio of measuring areas. In this direction the
initial exclusions from \eqref{eq:frozen} in height
can be estimated absolutely by
$\exp(-Nj_r^0(0,p_c)-c_2N\xi^2)$, negligible by
\eqref{eq:rough} and \eqref{eq:shift}.

In the opposite direction start from the true torus
area. After passing to the polynomial test on full
data make the contraction and threshold increases
\emph{before} comparison, with the same negligible
relative cost. The new tests admit the subsequent
enlargements from short approximation and smoothing.
The upper bound for their enlarged integral in height
is the true area there with measuring radius
$(1+o(1))\omega$ in $v$ units, up to the negligible
errors of Section~\ref{sec:primes}. This proves the
relative comparison.

Finally $Na=D(\Re w-s)$ and
$N(c-h_m(w)/\ell_r)=D(h-h_m(w))/\eta_r$.
Taking $x\le0$ in \eqref{eq:shift} gives the joint
survival probabilities, proving \eqref{eq:marksE}.
\end{proof}

\section{Prescribing all the compressed positions}\label{sec:compress}

Write $\eta=\eta_m$, $\ell=\ell_m$, $\delta=h/\ell$
and $n=m-1$ in Sections~\ref{sec:compress}--\ref{sec:limits}.
Here $\delta\to0$ at a power rate and $Dh=N\eta\delta$
tends to infinity at a power rate. We want an equivalent
for $\rho_m$. It will be a sum over $\cA(e)$ from
Section~\ref{sec:fibre}. For this purpose the value of
the cost on each branch must retain terms much smaller
than the first displacement of the centre.

\subsection{The inverse map}

Measure near a prospective start, with $z=g/B_m$ near
$e$. Use $U$ at the measuring point and put $W=U_{m+1:J}$.
The complex determinant from $(z,A_{1:m})$ to
$U_{0:m}$ in \eqref{eq:low} is
\begin{equation}\label{eq:tri}
              \ell^{M_m},\qquad M_m=m(m+1)/2.
\end{equation}
Indeed the diagonal entries are $R^{-m}$ and
$R^{i-m}\eta^{m+1-i}$, $1\le i\le m$.
Form $G_J$ by \eqref{eq:low}, \eqref{eq:next} and
binomial inversion, now in units $\ell$.

Fix a branch $b$ through a member of $\cA(e)$ and use
a sufficiently small fixed disc about zero for its
$m$ roots. The following prescriptions are equivalent
locally at fixed $z,W$.
\begin{itemize}
\item Prescribe the first $m$ derivatives $A_{1:m}$
near their values on the branch.
\item Prescribe the coefficients other than the leading
one of the monic factor with roots the $m$ positions
of $E_k(G_J)$ in the disc.
\end{itemize}
In fact the map to the second list converges with
all fixed derivatives to that of Proposition~\ref{prop:fibre}.
It is given by contour integrals in the proof there
and the convergence on enlarged compact sets follows
from \eqref{eq:next}. Inversion is uniform for $W$
in any fixed ball. Thus for bounded complex $t_i$
we can prescribe the list of positions
\begin{equation}\label{eq:positions}
           \delta t_i\qquad(0\le i\le n).
\end{equation}
Denote the resulting $U_{0:m}$ by
$B_b(z,W,t)$, or simply $B$. This notation also allows
the use of the monic coefficients as arguments instead
of $t$.

The inverse gives holomorphic functions of $z$,
the monic coefficients and the rescaled variables
$\eta^{i-m-1}W_i/R^{i-m}$, $i>m$, with bounded derivatives
of every fixed order in a fixed neighbourhood.
Indeed these are the only occurrences of $W_i$ in
the coefficients of $G_J$, by \eqref{eq:low} and
binomial inversion. In particular, putting
$e_m=(0,\ldots,0,1)$ in the low coordinates,
\begin{align}
 \del_{W_i}B&=O((\eta/R)^{i-m}),\quad
              D_W^2 B=O(\eta/R^2),\label{eq:Wsmall}\\
 (\eta\delta)^{-1}\del_{t_i}B&=(z/m)e_m+o(1),\qquad
                 D_t^2 B=O(\eta\delta^2).\label{eq:tsmall}
\end{align}
Use the factor at least $\eta$ in every occurrence of
$A_{1:m}$ in $B$ and \eqref{eq:position}. The estimates
and convergence persist under fixed derivatives in $z$.
The same argument with a single root variable in units
$\ell$, before multiplication by $\delta$, gives the
last line with the corresponding factors of $\delta$
removed.

\subsection{Exhausting the compressed class}

At starts in this class outside an exponentially
smaller set we may assume $a$ close to zero and
$z$ close to $e$, by the proof of Theorem~\ref{thm:rates}.
The neighbourhoods can be any sufficiently small
fixed ones. Lemma~\ref{lem:two} puts the local data
near some branch. By the exact multiplicity at the
limit, there are exactly $m$ roots in a sufficiently
small fixed disc in units $\ell$, uniformly after
these choices. This holds also at measuring points
within $o(h)$ of the start, by translation in the
bounded local logarithm. All the required neighbours
belong to this list. Conversely each polynomial in
one of the charts defines exactly this list in the
chosen disc. The passage back to true roots with
small margins will be made in Section~\ref{sec:limits}.
In particular there is no choice of a subset of a
larger list implicit in the integration in this class.

\section{A density on a graph}\label{sec:tangent}

For an equivalent, simply replacing the free coordinates
by their limiting means could change the cost by an
unbounded amount. We instead adjust the test so that
the linear variation on the graph vanishes at its
mean. Here is the argument in a form also used below
for Hermite roots. It extends the calculation of
\cite[Section~16]{PoulyBranch}.

Split $U=(U_\low,W)$ after coordinate $j$, so there
are $j+1$ low complex coordinates. Write
$U_\low=B(W)$ on the graph, suppressing parameters
such as $z,t$. With the transpose in real coordinates
solve
\begin{equation}\label{eq:graph}
       P_\high=-(D_W B(W_*))^\ts P_\low,\qquad
                \nabla\Phi_a(P)=(B(W_*),W_*).
\end{equation}
Put
\begin{equation}\label{eq:graphcost}
   I=N\{P\cdot (B(W_*),W_*)-\Phi_a(P)\},
            \qquad K_\low=(\nabla^2\Phi_a(P))_{\low,\low}.
\end{equation}
In particular, for a parameter $v$ on which only
the graph depends explicitly,
\begin{equation}\label{eq:envelope}
      N^{-1}\del_v I=P_\low\cdot\del_v B(W_*),
                     \qquad N^{-1}\del_a I=-\del_a\Phi_a(P)
\end{equation}
where the second formula assumes $B$ independent of
$a$ and the derivatives on the right are explicit.
Both statements follow by cancellation of the
derivatives of $P$ and $W_*$.

\subsection{Existence for the compressed charts}

Take $j=m$ and \eqref{eq:Wsmall}. Eliminate $P_\high$
in \eqref{eq:graph}. In a fixed neighbourhood of the
limiting solution the resulting tests are in family I
with $\epsilon_D=O(\eta)$ up to constant factors.
The limiting equations prescribe the mean
$(0,\ldots,0,z)$ at degree $m$ in \eqref{eq:dual},
then give $W_*$ by the extended limiting means.
The limiting derivative in $(P_\low,W_*)$ is block
triangular with the positive definite low Hessian and
$-I_{\rm id}$ on its diagonal, where $I_{\rm id}$
is the identity. Uniform inversion therefore gives a
unique nearby solution by Proposition~\ref{prop:local}.
Use a fixed compact ball of $W$ containing both the
mean neighbourhood and the good-cell data with margins.
The local graphs above are defined on this ball for
all large $D$. Convergence holds also in every fixed
derivative of parameters. In particular,
\begin{equation}\label{eq:costcompress}
     I/N=C_{m+1}\e^{\gamma a}|z|^\gamma+o(1)
\end{equation}
with such derivatives in $a,z,t$ at bounded $t$.
One can use instead the coefficients of the monic
factor in units $\ell$ near zero. The limiting low
data are independent of these coefficients. Thus
the same bounds on derivatives hold in those variables
too. The choice of $W_*$ is always at the actual $D$.

\begin{lem}\label{lem:graph}
Suppose \eqref{eq:graph} holds for a test of family I
or II. Assume $\|D_W B\|+\|D_W^2 B\|=o(1)$ on a
fixed ball of the free coordinates containing $W_*$
with margin. Denote by $p_a$ the untilted torus density
of $U$. Then
\begin{align}
 p_a(B(W),W)&\ll N^{J+1}\exp(-I-c_0N|W-W_*|^2),\label{eq:graphup}\\
 \int p_a(B(W),W)\area W
    &=(1+o(1))\frac{(N/(2\pi))^{j+1}}{\sqrt{\det K_\low}}
                                       \exp(-I) .\label{eq:graphint}
\end{align}
Here the integral is over the ball, $\area W$ denotes
product area, and all hypotheses and conclusions can
be taken uniformly. In \eqref{eq:graphint} one may
include bounded weights converging uniformly to a
constant near $W_*$, with that constant multiplying
the right side and an additive $o(1)$ in the multiplier.
\end{lem}

\begin{proof}
Undo the exponential tilt in \eqref{eq:density}.
The exponent at $(B(W),W)$ is
\[
      -I-NP_\low\cdot
          \big(B(W)-B(W_*)-D_W B(W_*)(W-W_*)\big).
\]
The second term is $o(N|W-W_*|^2)$ in absolute value,
absorbed by the density bound at fixed $P$. This gives
\eqref{eq:graphup}. For bounded $\sqrt N(W-W_*)$ the
scaled low displacement is $o(1)$ and the exponent
error is $o(1)$. In the Gaussian integral over the
scaled free coordinates one recovers exactly the
low marginal density at zero. Its covariance is the
low block, as used in \eqref{eq:graphint}. Integrable
domination follows from \eqref{eq:graphup}.
\end{proof}

\subsection{A test for comparison in height}

For either application let $\|D_W^2 B\|=o(\lambda_0)$
with $0<\lambda_0\le1$. At $(B(W),W)$ add
$\Delta=(0,c_1\lambda_0(W-W_*))$ to $P$. By
\eqref{eq:quadratic} the value
$(P+\Delta)\cdot U-\Phi_a(P+\Delta)$ is at least
\[
          I/N+(c_1\lambda_0-C_2 c_1^2\lambda_0^2
                               -o(\lambda_0))|W-W_*|^2.
\]
Take $c_1$ a small fixed positive constant. Thus we
have a pointwise lower bound by $I/N$, as needed
for \eqref{eq:witness}. In the compressed charts take
$\lambda_0=R^{m-J}$, allowed by \eqref{eq:Wsmall} since
$\eta$ decreases at a power rate. The operator norm
in the coordinates $\cU$ of the corresponding $Q$ is
then $O(R^m/q)$ by \eqref{eq:linear} and the coefficient
bounds of family I. This correction is only for the
comparison. The density calculation uses \eqref{eq:graph}
itself.

\section{The compressed frequency and the disc integral}\label{sec:integral}

Let $I_b(a,z,t)$ be \eqref{eq:graphcost} on branch $b$
in Section~\ref{sec:compress}. For $|y|$ sufficiently
small define
\begin{equation}\label{eq:Eb}
  E_b(y)=\min_{u\in\disk^n} I_b(0,e+\ii y,(0,u)),\qquad
                             E_b=\min_y E_b(y).
\end{equation}
Here $\disk$ is the closed unit disc and the last
minimum is taken on a sufficiently small fixed closed
interval about zero. Write $y_b$ for its location.
Introduce the integral of \cite[Sections~14--15]{PoulyExtreme}
\begin{equation}\label{eq:V}
 V_n(A)=\int_{\disk^n}|\Delta(0,u)|^2
   \exp\left(-A\sum_{i=1}^n(1+\Re u_i)\right)\area^n u,\qquad
                        A=\beta Dh/m,\quad\beta=\beta_{m+1}.
\end{equation}

\begin{thm}\label{thm:compress}
In \eqref{eq:critical}, on the torus and in height
for $L^s\cE\to\infty$,
\begin{equation}\label{eq:compressed}
  \rho_m\sim
 \frac{J_{k,m}^2 h^{m(m+1)-2}N^{m-1/2}\, V_n(A)}
      {n!(2\pi)^{m+1/2}\beta^{5/2} D\sqrt{\det K_{m+1}}}
                       \sum_{b\in\cA(e)}\exp(-E_b).
\end{equation}
The formula holds branch by branch in the disjoint
charts at the starting point. The minimum $y_b$ is
unique and $y_b=o(1)$. At each $y$ near zero the
minimizing $u_i$ in \eqref{eq:Eb} are all equal
to a single point $u_b(y)$ of modulus one, with
$u_b(y)\to-1$ when $y=o(1)$.

In each chart take a uniform ordering of the $n$
neighbours. Put $z=g(w)/B_m$, $y=\Im z$ and write
$v_i=(w_i-w)/h$ at the other indices. The following
lists have independent limits, also independent of the
depth $\beta D(\Re w-s)$, which tends in law to $\Exp(1)$.
\begin{itemize}
\item $\beta N(e\Re z-1)$ tends in law to $\Exp(1)$,
and $\sqrt{\beta N}(y-y_b)$ to $\Gau(0,1)$, independently.
\item The $A(1-|v_i|)$ tend jointly to $n$ independent
$\Exp(1)$ variables.
\item The $\sqrt A\Arg(v_i/u_b(y))$ tend jointly to
the law on $\R^n$ with density
\begin{equation}\label{eq:anglesC}
       \frac{\Delta(v)^2\exp(-\sum_i v_i^2/2)}
                    {(2\pi)^{n/2}\prod_{i=1}^n i!}.
\end{equation}
\end{itemize}
Use principal arguments, defining marks arbitrarily
where the local prescriptions are unavailable.
\end{thm}

\subsection{The minimizing configuration}

The derivative in one $u_i$ is a real gradient identified
with a complex number. By \eqref{eq:envelope},
\eqref{eq:tsmall} and \eqref{eq:refcoef} we have
\begin{equation}\label{eq:discgrad}
   \frac1A\nabla_{u_i} I_b=
             \e^{\gamma a}|z|^\gamma+o(1),\qquad
                   D_u^2 I_b=o(A).
\end{equation}
Indeed $P_m$ tends to
$\beta\e^{\gamma a}|z|^{\gamma-1}z/|z|$ and the
differential of the last low coordinate is
$(\eta\delta z/m+o(\eta\delta))\,du_i$. The leading
gradient in \eqref{eq:discgrad} is real and positive.
The estimates persist under fixed derivatives in $a,z$.

Every minimum at fixed $a,z$ is on all the circles
and each position is near $-1$, by the direction of
the gradient. The Hessian on their angles in this
neighbourhood is uniformly positive in units of $A$,
by the second assertion of \eqref{eq:discgrad} and
the curvature of the circle. Hence there is a unique
minimum, common in all positions by permutation
symmetry. Its derivatives in $a,z$ are bounded by
implicit differentiation. In particular taking the
minimum changes the second derivative in $y$ at the
minimizer by $O(A)=o(N)$ compared with the partial
derivative. By \eqref{eq:costcompress} the function
$E_b(y)/N$ converges with two derivatives to
$C_{m+1}(1+y^2)^{\gamma/2}$, giving the assertions
about $y_b$. At $a=0,z\to e$ the derivatives of $I_b$
in $a$, in $e\Re z$, and twice in $y$, divided by $N$,
all tend to $\beta$.

For $a=0,z=e+\ii y$ rotate the positions by the common
rotation sending $u_b(y)$ to $-1$, writing $u_i'$ for
the new positions. The gradient after rotation at
the minimum is real and equal in all coordinates.
Since $|1+u_i'|^2\le2(1+\Re u_i')$ on $\disk$,
Taylor's formula gives
\begin{equation}\label{eq:discpen}
     I_b(0,e+\ii y,(0,u))-E_b(y)
       =\big(|e+\ii y|^\gamma+o(1)\big)
                              A\sum_i(1+\Re u_i').
\end{equation}
The assertion is an inequality in both directions
including at coincidence. The derivatives in $a,e\Re z$
give a further loss at least $c_0N(a+e\Re z-1)$
for the nonnegative displacements near the boundary.

\subsection{Area and normalization}

First compute the integral on the torus for the
polynomial test on a chart. Distribute each start as
in Section~\ref{sec:shift}, now in a disc of physical
radius $\mu_0 h$, where
\begin{equation}\label{eq:musmall}
            \mu_0=\frac{\tau}{1+Dh},\qquad \tau\to0
\end{equation}
sufficiently slowly and $\tau\ge (Dh)^{-1}$.
At the measuring point take $|t_0|\le\mu_0$ and
$t_i=t_0+u_i$, $|u_i|\le1$, for $1\le i\le n$.
Changing the common origin from zero to $t_0$ changes
$I_b$ by $O(Dh\mu_0)=o(1)$ by \eqref{eq:discgrad}
applied to all $m$ positions. Also $a$ and $z$ at a
root in this disc differ from their measuring values
by $O(Rh\mu_0)=o(1/N)$ and $O(\mu_0\delta/B_m)=o(1/N)$.
The latter follows from bounded derivatives in units
$\ell$ and $\eta B_m\to\infty$. These changes have
negligible effect on the level and depth integrals.

By \eqref{eq:tri}, \eqref{eq:det} and the root
Jacobian, the volume factor from $(z,t)$ to $U_{0:m}$
at fixed $W$ is
\begin{equation}\label{eq:volume}
   (1+o(1))J_{k,m}^2 |z|^{2m}
                    h^{2M_m}|\Delta(0,u)|^2
\end{equation}
with a uniform relative estimate after extracting
the exact Vandermonde. Indeed the scaling of the
monic coefficients of orders $1,\ldots,m$ contributes
$\delta^{2M_m}$ in area. The location $t_0$ has
volume $\pi\mu_0^2$, cancelling that part of the
area denominator $\pi\mu_0^2 h^2$. Divide by $n!$
for orderings of the remaining roots. Multiple choices
of a start in the small disc are meant to be counted.
Coincidence has zero volume in this integral.

Use Lemma~\ref{lem:graph} to integrate out $W$.
The determinant of $K_\low$ tends to that of $K_{m+1}$
at $a\to0,z\to e$, since multiplication by the sign
acts orthogonally in the limiting problem. Integrating
in $\dd a/R$, $\dd(e\Re z)$ and $\dd y$ gives, besides
$\exp(-E_b)$ and the position integral, the factors
\begin{equation}\label{eq:compressfactors}
          \frac1{\beta D},\qquad \frac1{\beta N},
                                  \qquad\sqrt{\frac{2\pi}{\beta N}} .
\end{equation}
Indeed the lower bounds just proved give domination
on these scales, using $E_b(y)-E_b\gg N(y-y_b)^2$.
After scaling, the first two terms in the cost are
linear, the third quadratic. For the position integral
\eqref{eq:discpen} yields $V_n(A)$ to relative error
$o(1)$ since
\begin{equation}\label{eq:Vinf}
       V_n(A)\sim (2\pi)^{n/2}\Big(\prod_{i=1}^n i!\Big)
                                       A^{-n(n+2)/2}.
\end{equation}
For clarity, in each coordinate take
$u_i'=-(1-d_i/A)\exp(\ii v_i/\sqrt A)$, $0\le d_i\le A$,
$|v_i|\le\pi\sqrt A$. The area contributes $A^{-3/2}$
per point to leading order. Each pair contributes
$A^{-1}(v_i-v_j)^2$ to leading order in the scaled
squared Vandermonde. The exponent tends to
$\sum_i(d_i+v_i^2/2)$ with negative sign in the weight.
For $d_i\le A/2$ the rescaled integrands have a bound
by a polynomial times $\exp(-c_1\sum_i(d_i+v_i^2))$.
The rest is exponentially small in $A$ up to powers
of $A$. The Gaussian Vandermonde integral in
\eqref{eq:anglesC} follows by expanding the determinant
in monic Hermite polynomials, of squared norms
$\sqrt{2\pi}\,j!$ by integration by parts. This proves
\eqref{eq:Vinf} and the joint laws for the polynomial
test, as in \cite[Section~14]{PoulyExtreme}.
Multiplying the factors gives \eqref{eq:compressed}
for this integral. The issue remaining is whether the
same normalization survives passage to actual roots.

\section{Stability at the angular and radial scales}\label{sec:limits}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:compress}]
When neighbours approach one another the smallest
distance between them can be much smaller than $h$.
Estimating the movement of each root separately by
a general continuity bound loses precision in the
radial direction. We use the volume calculation in
monic coefficients of \cite[Section~41]{PoulyExtreme},
with separate control here of the starting disc and
of the free Taylor coefficients.

\subsection*{Errors in the monic factor}

In height take $L^s\cE\to\infty$. Since $Dh\to\infty$,
\begin{equation}\label{eq:Es}
    \cE R^m/q\asymp N R^m(h/D)^{m/2}=o(1).
\end{equation}
For $m=2$ the last expression is $Rh$, and each further
factor $R\sqrt{h/D}$ tends to zero. Thus $D=o(L)$
and we can choose $\epsilon=o(\cE)$ with $M\epsilon\to\infty$
by taking the cap $D^{B_0}$ sufficiently large, again
with $\epsilon$ between fixed powers of $D$. On the
torus alone use an arbitrarily small fixed power
$D^{-C_1}$ for $\epsilon$ satisfying the same upper
bound.

At distance $O(\epsilon)$ in $\cU$ the changes in
$A_i,z,U_i$ are respectively $O(\eta^i\epsilon)$
for $i\ge1$, $O(\epsilon/B_m)=o(1/N)$ and
$O(R^i\epsilon/H)=o(1/\sqrt N)$. By the contour
formula the coefficients of the monic factor in
units $\ell$ change by $O(\eta\epsilon)$, since the
constant term of the logarithm was removed.
In units $h$ the change is bounded by a constant times
\begin{equation}\label{eq:coefferr}
      \epsilon_0=\eta\epsilon/\delta^m
                           =\epsilon/(Hh^m)=o(A^{-m/2}).
\end{equation}
We include polynomial truncation and short approximation
here and below. Indeed choose $J$ sufficiently large
for a Taylor error smaller than $\eta\epsilon$ on the
fixed discs of the contour formula, then choose the
precision in Lemma~\ref{lem:cells} still finer.
A list of true positions used for a test determines
polynomial data on the chart with the same $z,W$ by
the inverse map. The correction in $A_{1:m}$ is at
most a constant times the Taylor error. One can make
the correction in $\cU$ smaller than $\epsilon$ as
well. For fixed $W$, \eqref{eq:low} and the change
of shift cost at most $H$ times powers of $R$ for
this conversion. Thus the choices of precision are
consistent. Choose $\tau$ in \eqref{eq:musmall} slowly
enough that $\epsilon_0=o(\mu_0)$, possible even for
$m=2$.

\subsection*{Which price to use in a neighbourhood}

Compare the events with at least $l$ admissible starts
in the measuring disc, $1\le l\le m$, and sum their
probabilities. These are events on a single chart.
Apply \eqref{eq:relativecomp} at fixed $a$ with
$b_0=\epsilon$ and $W_0=E_b$. Indeed at any original
test point the graph cost is at least $E_b-o(1)$
by \eqref{eq:discpen} and the depth, level and
origin estimates. The corrected test following
Lemma~\ref{lem:graph} establishes \eqref{eq:witness}
also on the smoothing neighbourhood by
\eqref{eq:Es} and \eqref{eq:psi}. The possible inputs
and tests are bounded by fixed powers of $D$. The
additive error after the area normalization is negligible
relative to the summand in \eqref{eq:compressed}
including its prefactor, by \eqref{eq:Vinf} and the
arbitrary $A_0$ in \eqref{eq:relativecomp}. The same
is true of the fixed rate and bad-cell exclusions.
To isolate a chart one can first take a fixed larger
neighbourhood of its solution and a smaller one with
margin. The rate bound and Lemma~\ref{lem:two} exclude
starts outside the smaller neighbourhood, by taking
the $z$ neighbourhood sufficiently small.

For the upper bound consider any torus data in the
enlargement, indicating such data by tildes. Use in
their density the \emph{original} test $P$ of
\eqref{eq:graph}, before perturbation and without the
comparison correction. The change in $NP\cdot U$
is $o(1)$ by \eqref{eq:Es}. The proof of
\eqref{eq:graphup} then gives the upper bound
\begin{equation}\label{eq:movebound}
 C_2 N^{J+1}\exp\{-I_b(a,z,t)-c_2N|\widetilde W
                                      -\widetilde W_*|^2\}.
\end{equation}
Here we can use the mean parameter $\widetilde W_*$
calculated at $\widetilde z$ and the \emph{observed}
monic factor in units $\ell$. Indeed its change is
$O(\epsilon/B_m+\eta\epsilon)=o(1/\sqrt N)$ by the
derivative bounds after \eqref{eq:costcompress} and
$\epsilon\ll q$, $s>1/2$. This proves \eqref{eq:movebound}
with a possibly smaller $c_2$, using
$|\widetilde W-W|=o(1/\sqrt N)$ as well. Thus the
Gaussian integration over $\widetilde W$ with the
observed coefficients fixed has the original power
of $N$. The bounds using $a,z$ in \eqref{eq:movebound}
can use $\widetilde z$ with error $o(1)$ in the
level cost. In the position cost we keep the original
positions for now.

\subsection*{The thin direction in coefficient space}

Let $E=A\sum_i(1+\Re u_i')$ for the witness before
perturbation, in the rotation of \eqref{eq:discpen}.
If $E\ge c_3A$ with $c_3>0$ small and fixed, the loss
$\gg A$ absorbs the entire bounded volume of monic
coefficients in units $h$, including the factors
$\mu_0^{-2}$ and $V_n(A)^{-1}$. Indeed \eqref{eq:volume}
in monic coordinates has the same scaling $h^{2M_m}$
with no Vandermonde. The depth and level integrals
are bounded by constants times \eqref{eq:compressfactors}
with $\exp(-E_b)$ by \eqref{eq:movebound}.

For $E<c_3A$ the neighbours are within $1/4$ of $-1$
in the rotated coordinates by taking $c_3$ small.
The separated start moves by $O(\epsilon_0)=o(\mu_0)$
in units $h$. Divide out its linear factor and recenter
on it. Both operations have bounded derivatives in
these coefficients since the start is simple with a
uniform gap. Thus the coefficients for the neighbours
change by $O(\epsilon_0)$. The rotation can be chosen
for both lists using $\Im\widetilde z$. Its difference
from the original rotation is $O(|z-\widetilde z|)
=o(1/A)$, by the derivative bound for $u_b$.
First compare coefficients in this common rotation.

For $l\le E<l+1$, $l$ a nonnegative integer, put
$V_i=-\ii\sqrt A(1+u_i')$ using the common rotation.
Then
\[
         |V_i|\ll\sqrt{1+l},\qquad
                    |\Im V_i|\ll(1+l)/\sqrt A .
\]
The affine change in monic coefficients costs at most
$O(A^{n/2})$ in norm. The observed coefficients for
these variables differ from the originals by
$O(A^{n/2}\epsilon_0)=o(A^{-1/2})$.
Consequently each real coefficient part is bounded
by $C_4(1+l)^{C_4}$ and each imaginary part by
$C_4(1+l)^{C_4}/\sqrt A$. The area in the $n$ complex
coefficients is at most $O((1+l)^{C_5}A^{-n/2})$.
Returning to units $h$ costs $A^{-n(n+1)/2}$
in volume. Including the disc for the start and
undoing the bounded coordinate changes gives at most
\[
             C_6\mu_0^2(1+l)^{C_6}A^{-n(n+2)/2}.
\]
This recovers the full power in \eqref{eq:Vinf}.
The loss $\exp(-c_4 l)$ from \eqref{eq:discpen}
and \eqref{eq:movebound} makes the sum uniformly
convergent. The argument bounds the image by observable
boxes for each $l$ and uses only existence of a witness
in that range.

\subsection*{Returning to the integral}

For bounded $l$ remove a small neighbourhood of the
discriminant in the real parts of the scaled coefficients.
Its normalized volume is arbitrarily small by the box
bound since the discriminant is a nonzero polynomial.
For $n=1$ there is nothing to remove. On the remaining
compact set the local inverse to ordered roots has
bounded derivatives up to permutations. Hence we have
matching with displacement $o(A^{-1/2})$ in the $V_i$,
or $o(1/A)$ in units $h$. The start has displacement
$o(\mu_0)$. This proves that after the exclusions the
upper bound uses the same integral as in
Section~\ref{sec:integral}, allowing $o(1)$ margins
in the scaled depth, level, radial and angular
coordinates and in the starting disc scaled by $\mu_0$.
The change of the centring at $y_b$ and of the
rotation is negligible on the indicated scales.
The bounds above and \eqref{eq:movebound} justify first
restricting all scaled variables to compact sets, with
arbitrarily small relative loss outside.

For the lower bound use the integral on the torus
with fixed compact restrictions, separation in the
scaled tangential variables and fixed positive margins
inside the limiting depth, level, radial and starting
disc tests. After the same approximations and comparison
in the other direction every resulting configuration
has a true start. On these sets there is just one start
in the measuring disc. Increase the compact sets and
send the margins and separation to zero. The omitted
part tends to zero by the limiting densities, including
the uniform area in the scaled starting disc. The
same proof with continuity sets in the limiting variables
transfers the joint laws. On the torus alone the two
bounds use the Taylor comparison directly. This
completes the proof.
\end{proof}

\section{The change of weights}\label{sec:movement}

We give first an integral option for defining the
centre. In the extended case it uses a root count
of a polynomial of fixed degree.

\subsection{An integral for the extended weight}

Take $\omega=1/N$ and any sufficiently large fixed
$J$ as in Section~\ref{sec:shift}. In the variables
$(a,U)$ restrict to
\[
 0\le a\le\xi,\quad \big||Z|-p_c\big|\le\xi,\quad
 |U-M^0(a,Z)|\le\xi,\quad |A_{1:r}|\le C_1,
\]
where $C_1$ is sufficiently large, $\xi$ as in
Proposition~\ref{prop:spread}. Form $G_J$ at scale
$\ell_r$ and set $K(c,U)$ equal to the number of
indices of roots of $E_k(G_J)$ of modulus at most
$\omega$ with at least $m$ indices in the disc of
radius $c$ about them, counting each start itself.
Use $K=0$ if $e\Re(HU_0)<B_m$. Then
\begin{equation}\label{eq:Jext}
 \rho_r^\tor(c)\sim
    \int \frac{K(c,U)}{R\pi\omega^2\ell_r^2}
       \left(\frac N{2\pi}\right)^{J+1}
       \frac{\exp(-Nj(a,U))}{\sqrt{\det\Sigma(a,U)}}
                                                  \dd a\area U .
\end{equation}
The low-coordinate bound can be chosen from the compact
limits of Lemma~\ref{lem:exist} by allowing a fixed
margin. Indeed in \eqref{eq:frozen} all limiting
starting polynomials attain the minimum after rescaling.
The coordinate bound is also harmless as a restriction
on the integral.

For the upper bound on this integral contract the
polynomial roots by $1-C_2N^{-2}$ and increase the
two thresholds as in Section~\ref{sec:shift}, meaning
that $a$ and $e\Re g$ in the data are increased.
The transformed integral is bounded by the true area
with measuring radius $(1+o(1))\omega$ in $v$ units,
up to negligible errors. For the reverse bound start
from the true area with measuring radius
$\omega-2N^{-2}$. Impose the concentration bounds
with margins $\xi/2$, and pass to the polynomial test
by matching. The same contraction and threshold shifts
now give a subset of the integral in \eqref{eq:Jext},
including the bound $\omega$ on the starting radius.
Both changes of density have relative cost $1+o(1)$.
This proves the equivalent. The moments in the integral
are those of \eqref{eq:tilt}. They can also be computed
to arbitrary fixed power accuracy in $D^{-1}$ from
finite prime sums by \eqref{eq:psi} and the inverse
Hessian bound, choosing accuracy before the cutoff.

\subsection{The two variations}

On a compressed branch, differentiating $E_b$ in $h$
at fixed $D$ gives
\begin{equation}\label{eq:hder}
              \frac{dE_b}{dh}
                  =-\big(\beta(m-1)/m+o(1)\big)D .
\end{equation}
Indeed the minimizers at fixed $y$ are on the circles
with zero angular derivatives and $y_b$ has zero
derivative of the minimized cost in $y$. The explicit
derivative of $I_b$ comes from the $n$ positions
$hu_i/\ell_m$. By \eqref{eq:tsmall} before scaling
by $\delta$, \eqref{eq:envelope} and
$P_m\to e\beta$, each contributes
$(-\beta/m+o(1))N\eta_m/\ell_m$ since $u_i\to-1$.
The local inverses and the angular minima are smooth
on the range used, so this argument applies throughout
compact $c$ intervals. The prefactors in
\eqref{eq:compressed} vary by a factor $1+o(1)$
under bounded changes of $Dh$, by \eqref{eq:Vinf}.
As $D\ell_r=N\eta_r$, we have for bounded real $x$
\begin{align}
 \frac{\rho_m(c+x/(N\eta_r))}{\rho_m(c)}
                      &=\exp(\beta n x/m)+o(1),\label{eq:firstvar}\\
 \frac{\rho_r(c+x/N)}{\rho_r(c)}
                      &=\exp(\lambda(c)x)+o(1) \label{eq:secondvar}
\end{align}
on the torus and under \eqref{eq:relative} in height.
The first formula follows by summing the positive
branch contributions. The second is \eqref{eq:shift}
and Proposition~\ref{prop:transport}.

\begin{proof}[Proof of Theorem~\ref{thm:window}]
The relative comparisons have been proved in
Proposition~\ref{prop:transport} and
Theorem~\ref{thm:compress}. For \eqref{eq:marksC} the
unused radius is the minimum of the $n$ radial deficits
of the neighbours on the retained configurations.
Multiply the minimum of their limiting independent
standard exponentials by $n$. This and the depth law
give \eqref{eq:marksC}, including independence after
mixing the branches since the pair has the same limit
on each. The law \eqref{eq:marksE} was obtained in
Section~\ref{sec:transport}. The error probabilities
for the stated rule tend to zero by these laws since
$\eta_r\to0$ and $\lambda(c)$ stays bounded away from
zero and infinity.

On a compact interval with $c_*$ in its interior set
\begin{equation}\label{eq:cd}
   f_D(c)=\rho_r^\tor(c)/\rho_m^\tor(c),\qquad
              c_{D,e}=\inf\{c:f_D(c)\ge1\}.
\end{equation}
By Theorem~\ref{thm:rates} the set is nonempty for
large $D$ and its infimum tends to $c_*$. By
\eqref{eq:firstvar}--\eqref{eq:secondvar},
\begin{equation}\label{eq:jump}
   \log f_D(c+x/N)-\log f_D(c)=\lambda(c)x+o(1)
\end{equation}
uniformly for bounded $x$. A point just below the
infimum and a point of the set within $o(1/N)$ of it
therefore give $\log f_D(c_{D,e})=o(1)$ without
assuming continuity. Since $\lambda(c_*)=(r+1)\beta/c_*$,
\eqref{eq:window} follows. To go farther, take steps
of $1/N$ on a compact positive interval containing
the radii in question. Each step increases $\log f_D$
by at least a fixed positive amount for large $D$.
The final part of a step changes it by $O(1)$. This
gives the limits at both infinities and uniqueness to
$o(1/N)$. The relative comparisons transfer the result
to height. Finally one can use the right sides of
\eqref{eq:Jext} and \eqref{eq:compressed} to form the
ratio in \eqref{eq:cd}. The uniform change of its
logarithm is $o(1)$, so this locates the same centre
to $o(1/N)$.
\end{proof}

\section{A smooth equation for the displacement}\label{sec:variation}

We turn to the location of \eqref{eq:cd}. Here and
in the next sections write
\[
 \delta=1-s,\quad \xi=2s-1,\quad
 \epsilon=1/R,\quad p_*=(d/c_*)^{r+1},\quad
                       u=(r+1)\log(c/c_*).
\]
Thus $\delta$ and $\xi$ in this part of the paper
are functions of $s$, and $p_c=p_*\e^{-u}$.
We work with the torus counts. The relative comparisons
already give the interpretations in height at each
of the radii considered.

\subsection{The first term depending on a compressed branch}

Identify $b\in\cA(e)$ with its derivative list and write
$b_m$ for the last entry. We claim
\begin{align}
       E_b/N&=j_m^0(0,1)+\eta_m\beta e\Re b_m
                                   +o(\eta_m),\label{eq:bcost}\\
   -N^{-1}\log\rho_m^\tor
          &=j_m^0(0,1)-\eta_m\beta M_e+o(\eta_m),
                                                   \label{eq:mcost}
\end{align}
where $M_e>0$ was defined in \eqref{eq:Me} and
$\beta=\beta_{m+1}$. To prove this, vary $\eta_m$
in the graph in Section~\ref{sec:compress} from zero
to its actual value, holding $D$ in the moments and
$h/\ell_m$ in the positions fixed. The graph and
its derivatives are bounded smoothly in this parameter
by the analytic inversion there. The solution in
\eqref{eq:graph} has bounded derivatives too, since
the same family I estimates hold throughout.

At zero the low constraint is $U_i=R^{i-m}z$,
independent of $W$. Replacing the full logarithmic
moment by the first harmonics then costs
$O(R^{C_1}D^{s-1})=o(\eta_m)$ per $N$, also in fixed
derivatives by \eqref{eq:harm} and inversion. The
starting cost per $N$ is thus $j_m^0(a,|z|)$ to this
error. The only explicit first variation of $B$
at zero is in its last coordinate, where the derivative
is $A_m$. At $a=0,z\to e$ the latter tends uniformly
to $b_m$ since $h/\ell_m\to0$. By \eqref{eq:envelope}
the cost per $N$ has derivative $\beta e\Re b_m+o(1)$.
The minimizing $y$ in \eqref{eq:Eb} is $O(\eta_m)$
because the unperturbed first-harmonic cost is radial
with strictly positive transverse curvature at $e$.
This follows also by setting the partial derivative
in $y$ to zero at the minimizing positions. Hence
\eqref{eq:bcost} holds. The prefactor in
\eqref{eq:compressed} has logarithm $O(R)=o(N\eta_m)$.
Taking the least cost and using \eqref{eq:Me} gives
\eqref{eq:mcost}. At a tie between branches the terms
displayed in \eqref{eq:bcost} need not resolve their
weights.

\subsection{Two continuous optimizations}

For real $P$ let $f_0$ be extended evenly, and take
a smooth $0\le\chi\le1$, equal to one on $[-1/3,1/3]$
and supported in $(-1/2,1/2)$. For $\epsilon$ near
zero, now allowed either sign, set
\begin{align}
  \cF_\epsilon^{\,*}(P)&=\int_{\R}\chi(\epsilon x)
    \frac{\e^{-x}}{1-\epsilon x} f_0(\e^{sx}P(x))\dd x ,
                                               \label{eq:Feps}\\
  F_0(\epsilon)&=\max_{\deg P\le m}
     \left(\sum_{i=0}^m\epsilon^{m-i}P_i-\cF_\epsilon^{\,*}(P)\right),
                                               \label{eq:Fopt}\\
  B_0(\epsilon,u)&=\max_{\deg Q\le r}
     \left(p_*\e^{-u}Q_r-
            \cF_\epsilon^{\,*}((1-\epsilon x)Q)\right).
                                               \label{eq:Bopt}
\end{align}
In \eqref{eq:Feps} set the integrand to zero outside
the cutoff. The star distinguishes the variation in
prime density from the dependence on depth in $\cF_a$.
The second optimization uses the factorization
\eqref{eq:tests}. Writing $\cL_r P=(1-x/R)Q$, we have
$Q_r=\sum_{i=0}^r R^{i-r}P_i$ and the change from
$P$ to $Q$ is triangular with unit diagonal.
The optimizers at $\epsilon=0$ have positive leading
coefficients, and for the real targets we can use
real polynomials throughout by conjugation and
uniqueness.

For $u$ near zero and every fixed $A>0$,
\begin{align}
      -N^{-1}\log\rho_m^\tor&=F_0(1/R)+O_A(R^{-A}),
                                                     \label{eq:r1}\\
      -N^{-1}\log\rho_r^\tor&=B_0(1/R,u)+O_A(R^{-A}).
                                                     \label{eq:r2}
\end{align}
Indeed \eqref{eq:mcost} and \eqref{eq:rough} reduce
this to replacing the first-harmonic sums in
\eqref{eq:reference} by integrals. We give the
details of the adaptation of \cite[Section~22]{PoulyExtreme}.
Near the respective limiting optima, the tails
$|x|>C_A\log R$ in the sums and integrals cost
$O_A(R^{-A})$ by the negative and positive tail
estimates of Section~\ref{sec:local}. In the integrals
the factor $1-\epsilon x$ on the support is between
$1/2$ and $3/2$. In the central range the classical
prime number theorem with remainder
$O(t\exp(-c_1\sqrt{\log t}))$ at $t=D\e^{-x}$,
by partial summation, gives errors smaller than all
fixed inverse powers of $R$. The integrands and their
first spatial derivatives there are polynomially
bounded in $R$. Division by $N$ gives precisely the
density $\e^{-x}/(1-x/R)$ in $x$. Optimizing inside
fixed neighbourhoods suffices by convergence of the
mean equations and strict concavity.

The maxima in \eqref{eq:Fopt}--\eqref{eq:Bopt}
are smooth in $\epsilon,u$ near zero. For fixed
derivatives, differentiating the cutoff or rational
factor costs only polynomial weights. At negative
infinity use the even power series near zero. At
positive infinity $f_0(v)=O(v)$ and
$f_0^{(l)}(v)=O_l(v^{1-l})$ for $v\ge1$, $l\ge1$,
by the angular maximum calculation of
Section~\ref{sec:local} or the sector estimate below.
The degree and positive leading coefficient bounds
give integrable majorants throughout. Apply the implicit
function theorem to the two mean equations.
Since $B_0(0,0)=F_0(0)$ and $\del_u B_0(0,0)=-\beta$
by \eqref{eq:dual}, define $U_*(\epsilon)$ near zero
by
\begin{equation}\label{eq:implicitU}
           B_0(\epsilon,U_*(\epsilon))=F_0(\epsilon),
                             \qquad U_*(0)=0 .
\end{equation}
Equations \eqref{eq:cd}, \eqref{eq:jump} and
\eqref{eq:r1}--\eqref{eq:r2} imply
\begin{equation}\label{eq:allorders}
     (r+1)\log(c_{D,e}/c_*)=U_*(1/R)+O_A(R^{-A})
\end{equation}
for every $A$. This proves existence of the expansion
common to both signs. After removing $c_*$ the
dependence on $k$ here is only through $r$.

\section{Moments of the optimizing polynomials}\label{sec:analytic}

Write $P,Q$ for the optimizers in
\eqref{eq:Fopt}--\eqref{eq:Bopt} at zero, of degrees
$m,r$ respectively. Then $P_m=p_*Q_r=\beta$.
We will compare optimizing polynomials at the same
mass. The following conventions apply also to other
degrees and other positive masses.

\subsection{Common mass}

In degree $j$ let $P^{[j]}$ maximize
$bP_j-\cF(P)$ with positive target $b$ chosen so that
$bP^{[j]}_j=\beta$. Equivalently by \eqref{eq:dual},
$b=(\beta/\beta_{j+1})^{1/\gamma}$. The degree zero
case is included. Put
\begin{align}
 v&=\e^{sx}|P^{[j]}(x)|,\qquad
          \dd W_j=\beta^{-1}\e^{-x}v\mu(v)\dd x,\label{eq:W}\\
 q_0(v)&=\frac{f_0(v)}{v\mu(v)},\qquad
                   K(v)=\frac{v\mu'(v)}{\mu(v)}.       \label{eq:qK}
\end{align}
At zero use $1/2$ and $1$ for the last two quotients.
Denote by $S_j$ the sum of the roots of $P^{[j]}$
and by $M_j,V_j$ the mean and variance of $x$ under
$W_j$. These means with degree subscripts in the
present comparison are distinct from the two algebraic
numbers $M_+,M_-$ in \eqref{eq:Me}. In particular a
subscript $1$ here means degree one.

Each $W_j$ is a probability by testing the mean
equations against $P^{[j]}$ and $\EE_j q_0=s$ by the
translation identity in Section~\ref{sec:moments}.
Changing the common mass by a factor $\e^t$ replaces
each polynomial by $\e^{st}P^{[j]}(x+t)$ and shifts
the distributions by $-t$. Unless a translation is
specified, use the mass $\beta=\beta_{m+1}$.
The following identities are
\cite[(24.2)--(24.3)]{PoulyExtreme} with degree $j$.
For $X=x-M_j$, $R_j=S_j-jM_j$,
\begin{align}
      \EE_j Xq_0&=j+s,\label{eq:one}\\
      \EE_j X^2q_0&=sV_j+2(j+s)+R_j.                  \label{eq:two}
\end{align}
Indeed for each root $\lambda_i$, $\EE_j l_i=0$
where $l_i=(x-\lambda_i)^{-1}$, by testing against
$P^{[j]}l_i$. If $w$ is the density,
$(q_0 w)'=(s+\sum l_i-q_0)w$. Integrate against
$X,X^2$ using $\EE_j Xl_i=1$ and
$\EE_j X^2 l_i=\lambda_i-M_j$.

We will use $1/2\le q_0\le1$ and concavity of $\mu$
on $(0,\infty)$. Here are the Bessel arguments of
\cite[Sections~24--25]{PoulyExtreme}. The quotient
$\mu(v)/v$ decreases, since the ratios of coefficients
in the series in $v^2/4$ for $I_0'(v)/v$ and $I_0(v)$
are $1/(2j+2)$ in order $j$. Pairing terms of the
derivative of the quotient proves the assertion.
Integrate $\mu$ using this and its increase to get
the bounds on $q_0$. The equation
$\mu'=1-\mu^2-\mu/v$ follows by the series.
Initially $\mu''<0$ and at any zero of $\mu''$,
\[
      \mu'''=2\mu'/v^2-2\mu/v^3-2(\mu')^2<0
\]
by the same decrease. This excludes a first zero.

\subsection{Analyticity in the real part}

The functional at $\epsilon=0$, its optimizing
coefficients for positive target and the moments just
used are real analytic in $1/2<s<1$. In checking this
assertion it helps first to put $y=sx$ for real $s$.
Use the signed argument $v=\e^y P(y/s)$, since $f_0$
and $v\mu(v)$ are even on the real axis. For $s$
and the coefficients in small complex neighbourhoods
of the given real parameters with positive leading
coefficient, $I_0(v)$ stays nonzero for all real $y$.
At negative infinity use the series, and at positive
infinity use the sector $|\arg v|\le\pi/4$, where
\[
             I_0(v)=\frac{\e^v}{\sqrt{2\pi v}}
                                           (1+O(1/|v|)).
\]
For the last formula set $t=\sin(u/2)$ in
\eqref{eq:bessel}. In the integral on $[0,1/2]$
replace $(1-t^2)^{-1/2}$ by $1+O(t^2)$ against
$\exp(-2vt^2)$ and extend the Gaussian integral.
The rest on $[1/2,1]$ is exponentially small after
factoring out $\e^v$. The expansion also supplies the
needed derivative bounds by Cauchy estimates on a
smaller sector. On a compact middle interval use
strict positivity at the real parameters.

Continue the logarithm for each $y$ from its real
value. The bounds after multiplying by $\e^{-y/s}$
and fixed polynomial weights are integrable on a
small neighbourhood since $1<\Re(1/s)<2$ with
margins. This proves analyticity by integration,
also for the moments with $v\mu(v)$ by differentiation
in a scalar multiplier. The Hessian is invertible
and roots are simple, so the same holds for the
optima and the root sums. The choice of common mass
is analytic by first taking target one.

\section{The first displacement and its signs}\label{sec:first}

The envelope rule in \eqref{eq:Fopt} gives
$P_{m-1}/\beta=-S_m$ from the target and
$-\EE_m xq_0$ from the integral. In \eqref{eq:Bopt}
there is also a variation of the polynomial inside
the integral. Thus
\begin{align*}
   F_0'(0)/\beta&=-S_m-m-s-sM_m,\\
   \del_\epsilon B_0(0,0)/\beta
                    &=\EE_r x(1-q_0)=\delta M_r-r-s.
\end{align*}
Differentiating \eqref{eq:implicitU} proves
\begin{equation}\label{eq:gamma}
    \boxed{\displaystyle
      \Gamma_{m,r}(s)=U_*'(0)=S_m+m-r+sM_m+\delta M_r.}
\end{equation}
The function is real analytic by Section~\ref{sec:analytic}.
At $c=c_*$ and $\Gamma_{m,r}\ne0$,
\eqref{eq:r1}--\eqref{eq:r2} give
\begin{equation}\label{eq:choice}
        \log(\rho_r^\tor/\rho_m^\tor)
                       \sim-\beta\Gamma_{m,r} N/R .
\end{equation}

\subsection{The end near the critical line}

For fixed degrees, as $\xi=2s-1\downarrow0$,
\begin{equation}\label{eq:nearhalf}
       \xi\Gamma_{m,r}\longrightarrow-(m^2+m+r+1).
\end{equation}
Indeed, first normalize the optimal polynomial in
degree $j$ to be monic by translation and scaling.
It then minimizes $\cF$ among monic polynomials.
Write $p(y)=(-\xi)^j P(-y/\xi)$ for this monic
minimizer in scaled variables. Uniformly on compact
coefficient sets the functional $\xi^{2j+1}\cF(P)$
tends to $\int_0^\infty\e^{-y}p(y)^2\dd y/4$.
Use the quadratic majorant on $x<0$ and the linear
one on $x>0$ as in \cite[Section~23]{PoulyExtreme}.
Convexity and coercivity of the limit confine the
minimizers to a fixed ball, by comparing the value
on a large sphere with that at its centre. Thus $p$
tends to the monic Laguerre polynomial of degree $j$.
The same convergence of integrals holds with $v\mu(v)$
in place of $f_0(v)$, giving twice the integral, and
with a factor $y$.

The root sum of the monic Laguerre polynomial is
$j^2$ and the mean against its square times $\e^{-y}$
is $2j+1$, by the recurrence or Rodrigues' formula.
Restoring the target in degree $m$ requires a translation
of size $O(\log(1/\xi))$ since the monic mass has order
$\xi^{-2m-1}$, and on translation by $t$ the mass
is multiplied by $\e^t$ and the last coefficient by
$\e^{st}$. Equating these two quantities gives the
asserted bound. Restoring the common mass in degree $r$
has the same bound. Consequently $\xi S_m\to-m^2$,
$\xi M_j\to-(2j+1)$ for $j=m,r$, proving
\eqref{eq:nearhalf}.

\subsection{A comparison with the constant polynomial}

Set
\begin{equation}\label{eq:G}
   G_m=S_m+m+sM_m+\delta M_0,\qquad
     \Gamma_{m,r}=G_m-r+\delta(M_r-M_0).
\end{equation}
This $G_m$ is $\gamma_{m+1}$ of
\cite[(24.4)]{PoulyExtreme}, since the degree there
is $m$ and the other optimum is the constant of mass
$\beta$. We use two bounds from that calculation.
First $\delta G_m$ is strictly increasing by
\cite[Section~26]{PoulyExtreme}. Second, applying
\cite[(24.7) and (25.6)]{PoulyExtreme} in degree $r$
gives
\begin{equation}\label{eq:MD}
 M_0-M_r\le\frac{2r}{\xi}+2+\frac1\delta
              +\frac4{3s}+\frac{3(r-1)}4+\frac{\xi}{\delta}.
\end{equation}
The mass used for these last two formulas can be
changed to $\beta$ because differences of the means
are translation invariant.

We prove the following statement in
Sections~\ref{sec:speed}--\ref{sec:certificate}.
The proof involves only the limiting optimizations.

\begin{thm}[Crossing of the costs]\label{thm:crossing}
For integers $m\ge2$, $1\le r\le(m+1)/2$, the function
$\Gamma_{m,r}$ of \eqref{eq:gamma} has exactly one zero
$s_{m,r}$ in $(1/2,1)$. It lies below $5/8$, and below
$11/20$ for $m\ge64$. At every zero we have
$(\delta\Gamma_{m,r})'>0$.
\end{thm}

The two endpoints in this result will have different
uses. At the left, the Laguerre calculation gives the
sign. At the right we can use a bound at one point
because $\delta G_m$ increases. Between them it is
enough to compare derivatives at a possible zero.
We make no assertion of monotonicity on the full
interval for $\Gamma_{m,r}$ itself.

\section{One trial at the second order}\label{sec:second}

Suppose $\Gamma_{m,r}=0$, so $s<5/8$ by
Theorem~\ref{thm:crossing}. Denote the coefficients of
$\epsilon^2$ in $F_0(\epsilon)$ and $B_0(\epsilon,0)$
by $D_m$ and $D_r$, respectively. The optimization
in degree $r$ would normally introduce an inverse
Hessian of size $r+1$. For the sign we need only one
trial direction.

\begin{lem}\label{lem:trial}
For the optimizer $Q$ of degree $r$,
\begin{equation}\label{eq:trial}
      D_r/\beta\ge \frac{(\delta M_r-r-1)^2}{2s\delta}.
\end{equation}
\end{lem}

\begin{proof}
Use $v,q_0,K$ for degree $r$ in
\eqref{eq:W}--\eqref{eq:qK}. Holding $Q$ fixed
in \eqref{eq:Bopt}, the second coefficient of the
objective divided by $\beta$ is
\[
        \EE_r x^2(1-q_0(v)-K(v)/2)\ge0.
\]
Indeed $v\mu(v)-f_0(v)=\int_0^v t\mu'(t)\dd t
\ge v^2\mu'(v)/2$ by concavity of $\mu$.
Try $Q+\epsilon t(sQ+Q')$ for any fixed real $t$,
and write $h_0=Q'/Q$, $B=s+h_0$. The first
coefficient at fixed polynomial before division by
$\beta$ is the integral of $x(v\mu(v)-f_0(v))$
against $\e^{-x}\dd x$. Its derivative in this
direction and the second variation of the zeroth
coefficient add, after division,
\[
                 t\EE_r x K B-\tfrac12 t^2\EE_r K B^2
\]
to the second coefficient. The first variation of
the zeroth coefficient vanishes by optimality.
All these expressions are integrable at the roots
where the density has double zeros.

The spatial derivative of the log density is
$-\delta+h_0+K B$. We have $\EE_r h_0=0$,
$\EE_r xh_0=r$ and $\EE_r(h_0^2+h_0')=0$,
the last by orthogonality with $Q''$.
Integrate by parts against $x$ and $B$ respectively
to obtain
\[
          \EE_r x K B=\delta M_r-r-1,\qquad
                          \EE_r K B^2=s\delta .
\]
There are no boundary terms at the roots.
Maximizing the trial lower bound in $t$ gives
\eqref{eq:trial}.
\end{proof}

\subsection{Eliminating the lower degree}

Put $S=S_m$, $M=M_m$, $V=V_m$ and $P_2=\sum_i\lambda_i^2$
for the roots of the upper optimizer, using $P_2$ here
for this sum only. For \eqref{eq:Fopt} the calculation
\cite[(27.2)]{PoulyExtreme} with degree $m$ reads
\begin{align}
 D_m/\beta={}&\frac{S^2-P_2}{2}-s(V+M^2)-2(m+s)
                     -(m+2s)M-S+\frac{s}{2\delta}(M+S)^2.
                                                     \label{eq:Dm}
\end{align}
To recall the last term, the gradient in the polynomial
of the first correction is $-(M+S)$ times the last
coordinate vector. All earlier coordinates cancel by
\eqref{eq:orthog} after multiplication of the monomials
by $x$. For the last one use $xP=\beta(x^{m+1}-Sx^m+\cdots)$.
The last diagonal entry of the inverse real Hessian is
$s\beta/\delta$ by differentiating the leading coefficient
in \eqref{eq:dual} at unit real target. Half the quadratic
form gives the term shown. The remaining terms are the
target coefficient and $-\EE_m x^2q_0$, by
\eqref{eq:one}--\eqref{eq:two}.

By \eqref{eq:gamma} at a zero,
$\delta M_r-r-1=-(S+sM+m+1)$. Define
\[
  V_*=\frac{2(m+s)^2}{\delta(2s-1)},\qquad
  H_* =sV_*+m+s-\frac{m^2}{2s}-\frac{m+1}{\delta}
                                   -\frac{(m+1)^2}{2\delta^2}.
\]
The bounds on $q_0$ and its mean $s$ give
$\Var_m(q_0)\le\delta(s-1/2)$ by integrating
$(q_0-1/2)(1-q_0)\ge0$. Thus $V\ge V_*$ by
\eqref{eq:one} and Cauchy--Schwarz. Completing two
squares in \eqref{eq:trial} minus \eqref{eq:Dm} gives
\begin{align*}
  (D_r-D_m)/\beta\ge{}&
       H_*+P_2/2+s(V-V_*)+\frac{(sM+m+s)^2}{2s}\\
       &+\frac{(S+sM+s+(m+1)/\delta)^2}{2s}.
\end{align*}
For $1/2<s\le3/4$ put $X=m-2$, $w=3-4s$, $v_0=4s-2$.
By expansion using $w+v_0=1$,
\begin{align*}
 256s\delta^2(2s-1)H_*={}&
 \begin{pmatrix}1& X& X^2\end{pmatrix}
 \begin{pmatrix}
 400&1472&1864&840&41\\
 320&1200&1576&772&74\\
 64&240&320&164&20
 \end{pmatrix}
 \begin{pmatrix}w^4\\w^3 v_0\\w^2v_0^2\\wv_0^3\\v_0^4\end{pmatrix}.
\end{align*}
All entries are nonnegative, and $41v_0^4>0$.
We have proved at every zero that
\begin{equation}\label{eq:second}
       G_{m,r}(s)=U_*''(0)/2=(D_r-D_m)/\beta>0.
\end{equation}
Indeed \eqref{eq:implicitU} has $\del_u B_0(0,0)=-\beta$
and $U_*'(0)=0$ there. At $c=c_*$ the logarithm of
the extended to compressed ratio is then asymptotic
to $-(D_r-D_m)N/R^2$ by \eqref{eq:r1}--\eqref{eq:r2}.
Together with \eqref{eq:choice} this proves the
assertions on dominance in Theorem~\ref{thm:location}
using the sign change in Theorem~\ref{thm:crossing}.

\section{Moving the left edge}\label{sec:abscissa}

The variation in $c$ used a change of scale in the
variable of the Taylor polynomial. If we also vary
$s$, even the units of the logarithm change. In the
extended class there is a way of keeping the full
polynomial test unchanged.

Use the notation of Section~\ref{sec:variation}, with
$\epsilon=1/R$ and $u=(r+1)\log(c/c_*(s))$. Indicate
dependence on $s$ by an extra argument when needed.
Put
\[
 \mathcal P(s,\epsilon,u)=B_0(\epsilon,u;s)-F_0(\epsilon;s),
        \qquad f(s,u)=\rho_r^\tor/\rho_m^\tor.
\]
All the following estimates are local in $s$ about
$s_0=s_{m,r}$ with $u$ in a small fixed interval
about zero. During a change in $(s,u)$ keep $D$ fixed.

\subsection{The precision needed in a difference}

Uniformly for $\lvert\Delta s\rvert+\lvert\Delta u\rvert
\le R^K/N$ for any fixed $K>0$, we claim
\begin{equation}\label{eq:costdifference}
               \Delta\log f=-N\Delta\mathcal P+o(1).
\end{equation}
The estimates on values in \eqref{eq:r1}--\eqref{eq:r2}
cannot give this by subtraction. As in
\cite[Section~28]{PoulyExtreme}, we compare costs
with positions or labels fixed before summing. The
extended class here has no such explicit list. We
compare integrals in the full coefficient space.

We give the relevant uniformities. The claims on
the torus used so far hold on compact subintervals
of $(1/2,1)$. Compactness, lower bounds for Hessians
and the power savings in $D$ all have margins there.
In height the rectangle in the proof of
Lemma~\ref{lem:cells} can be taken down to one fixed
$s_1$ to the left of the neighbourhood, by the fixed
margins in the interval hypotheses. In the option
with exceptional origins use the estimate for this
common rectangle, hence a common excluded set. The
other estimates of prime sums, frequency and relative
comparison then apply with the current $s$, subject to
the stated conditions at the parameters in question.

For a derivative in $s$ in Proposition~\ref{prop:local}
one inserts $x_l$ into the $l$th harmonic of
\eqref{eq:prime}, with $a$ held fixed. All fixed mixed
derivatives in this proposition concerning the logarithmic
moments still satisfy the same convergence and
\eqref{eq:harm}, allowing changes of the powers in
the bounds. Indeed on the positive tail the extra
factors are bounded by powers of $1+x$ for the first
harmonic. For $l\ge2$ one has in addition powers of
$l\log p$, absorbed by the decay in $p^{-(l-1)\sigma}$
in the angular estimates, or by powers of $R$ in the
error estimate on that tail. On the negative tail one
can use a slightly smaller lower bound for $\sigma$
still above $1/2$. The comparison of the first harmonic
sums and integrals in Section~\ref{sec:variation} also
persists with these derivatives by the same central
range and tail estimates. Thus for $j=m,r$ the finite
costs $j_j^0(0,p)$ can be replaced, at $p=1,p_c$
respectively, by $F_0,B_0$ with errors $O_A(R^{-A})$
including first derivatives in $(s,u)$ for every fixed
$A>0$. This last step uses the mean equations and
inversion, only near the optima.

\subsection{The two integrals}

For the compressed class compare \eqref{eq:Eb}
first at fixed $y$ and fixed unit-disc positions.
The graph in Section~\ref{sec:compress} differs
from $B_i=R^{i-m}(e+\ii y)$ by $O(R^{C_1}\eta_m)$
including derivatives in $(s,u)$ and the free
coefficients. Indeed the positive powers of $\eta_m$
in \eqref{eq:low} persist, since the derivatives of
$\eta_m$ and of $h/\ell_m$ are $O(R)$ times the
respective scales and the inverse on the chart has
bounded derivatives. The proof of \eqref{eq:bcost}
then shows that $I_b/N$ differs from
$j_m^0(0,|e+\ii y|)$ by $O_A(R^{-A})$ with first
derivatives. The change in the minima is bounded
above and below by comparing at their two optimizing
points, whose $y$ are both $O(\eta_m)$. This gives
$\Delta E_b=N\Delta F_0+o(1)$ on each branch.
The prefactors have ratio $1+o(1)$ by \eqref{eq:Vinf}
and continuity. Sum the positive contributions to
get $\Delta\log\rho_m^\tor=-N\Delta F_0+o(1)$.

For the extended class use \eqref{eq:Jext}. It holds
also for $\omega\asymp1/N$, by the same small
contractions and the ratio of measuring areas.
Follow the line between the two parameter values,
using primes for the new values. Keep $a,z=g/B_r$
fixed. At each step from the initial parameter put
\begin{equation}\label{eq:unknownlist}
      t=c'/c,\qquad A'_i=t^{-i}A_i \quad(1\le i\le J),
                   \qquad \omega'=t\omega.
\end{equation}
The level test is exactly $e\Re z\ge R^{r-m}$ and
all the roots move by the factor $t$. Thus the integer
in the integral is preserved. The map in $U$ is
triangular by \eqref{eq:low} continued to all orders
by the same binomial formula. The diagonal is one
in the first coordinate, then
$(\eta_r'/\eta_r)^{r+1-i}t^{-i}$.
Here $\eta_r'/\eta_r=\exp(R\Delta s/(r+1))$,
so the Jacobian and the ratio of the measuring
normalizations tend to one.

Let a dot mean the derivative in the unit direction
along the line. Write $\eta=\eta_r$, and start
with the bounds in \eqref{eq:Jext} using
$\xi=R^{-B_1}$ with $B_1>2J+K+10$.
Every $\eta^{r+1-i}A_i$ is bounded, also for
$i>r+1$ by binomial inversion. Thus $\dot U=O(R^{J+1})$.
From \eqref{eq:extendedY}--\eqref{eq:extendedA} we
have the better estimates
\begin{align*}
       \dot Z&=-(r+1)(\dot c/c)Z+O(R\eta),\\
       \dot Y_i&=R^{i-r}(\dot Z+O(R\eta)).
\end{align*}
In particular the derivative of $|Z|-p_c$ is
$O(\xi+R\eta)$. The path stays within the same bounds
with doubled margins by its length and the derivative
bounds for $M^0$. The fixed bound on the low
coefficients can also be enlarged. The ratio of
determinants tends to one.

The derivative of $j$ in \eqref{eq:full} is
$P\cdot\dot U-\dot s\,\del_s\Phi_a(P)$ with the latter
derivative explicit. Replacing $P$ by $T^0$ and $\Phi_a$
by $\Phi_a^0$ here costs
$O(R^{J+1}\xi+R^{C_2}D^{s-1})$. Now
$T^0\cdot\dot U=P^0_{[r]}\cdot\dot Y$.
The envelope rule in \eqref{eq:reference} gives
\[
      \dot j=\frac{d}{d\tau}j_r^0(0,p_c)
               +O(R^{J+1}\xi+R\eta+R^{C_2}D^{s-1}),
\]
where $\tau$ denotes distance along the line. Indeed
we first get this derivative at $(a,|Z|)$ by the
formula for $\dot Y$, then replace the two arguments
and the derivative of $|Z|$ by their references using
bounded second derivatives. The total cost has changed
by $N\Delta B_0+o(1)$. The integral with enlarged
margins still gives \eqref{eq:Jext}. Mapping in
both directions therefore gives
$\Delta\log\rho_r^\tor=-N\Delta B_0+o(1)$,
completing \eqref{eq:costdifference}.

\begin{proof}[Proof of Theorem~\ref{thm:abscissa}]
The quotient $\mathcal P(s,\epsilon,0)/\epsilon$
extends smoothly through $\epsilon=0$, with value
$\beta(s)\Gamma_{m,r}(s)$ there. Its $s$ derivative
at $(s_0,0)$ is $\beta_0\Gamma_{m,r}'(s_0)>0$ by
Theorem~\ref{thm:crossing}. Thus its zero in a small
closed interval around $s_0$ is a smooth function of
$\epsilon$, with derivative
$-G_{m,r}(s_0)/\Gamma_{m,r}'(s_0)$ at zero by
\eqref{eq:second}.

Take $s_{D,e}$ to be the infimum in this interval
where $f(s,0)\le1$. Equations \eqref{eq:r1}--\eqref{eq:r2}
and the positive derivative just used place it within
$O_A(R^{-A})$ of the smooth zero for every $A$.
In particular it is an interior point for large $D$
and \eqref{eq:s0} holds. On the interval, a step of
$R/N$ decreases $\log f$ by an amount bounded above
and below by positive constants, by
\eqref{eq:costdifference}. A step of $o(R/N)$ changes
it by $o(1)$. Comparing just below and just inside the
defining set therefore gives $\log f(s_{D,e},0)=o(1)$.
At the infimum use \eqref{eq:costdifference} again,
now with the steps in \eqref{eq:swindow} and
$\del_u\mathcal P(s_0,0,0)=-\beta_0$. This proves
the displayed limit. Repeated steps and a final
fractional step give the two limits at infinity
and uniqueness to the stated precision, just as in
Section~\ref{sec:movement}. Finally apply the uniform
relative comparisons in height.
\end{proof}

\section{Why the series cannot locate the window}\label{sec:divergence}

Keep $m,r$ fixed and let $n$ tend to infinity in the
coefficients $u_n=[\epsilon^n]U_*(\epsilon)$ of the
Taylor series in \eqref{eq:allorders}. The two tails
of the prime integral have different effects. Put
\[
   \mathfrak a_n=\frac{(n+2m)!}{\xi^{n+2m+1}},\qquad
   \mathfrak b_n=\frac{(n+m)!}{\delta^{n+m+1}},\qquad
   W(n)=\mathfrak a_n+\mathfrak b_n .
\]

\begin{prop}\label{prop:divergence}
Uniformly on compact subintervals of $(1/2,1)$ we have
\begin{equation}\label{eq:factorial}
      u_n=(-1)^n\frac{\beta}{4}\mathfrak a_n+
                   \mathfrak b_n+O(W(n)/n).
\end{equation}
The $s$-derivative of the error is $O(W(n))$.
\end{prop}

\subsection{A bound for implicit equations}

The linearization below is related to rules for composition
of factorially divergent series with analytic functions.
See \cite[Theorem~32 and the discussion of Bender's
estimates following it]{Bor}. Here the coefficients in
the equation depend on the unknowns, and we need a bound
uniform as the two exponential rates pass through equality.

Suppose that a finite system
\[
   \cH_0(z)+\sum_{i\ge1}\epsilon^i\cH_i(z)=0
\]
has $\cH_0(z_0)=0$, with $J=\cH_0'(z_0)$ invertible.
On a fixed complex ball about $z_0$ suppose the functions
are holomorphic, $\cH_0$ is bounded, and
$\|\cH_i\|_\infty\le C W(i)$ for $i\ge1$.
The formal solution has
\begin{equation}\label{eq:lincoeff}
             z_n=-J^{-1}\cH_n(z_0)+O(W(n)/n)
\end{equation}
in order $n$. The bound is uniform given the indicated
bounds, a lower bound for the radius, an upper bound for
$\|J^{-1}\|$ and a compact interval for $s$.

In fact, using only positive indices in convolutions,
\[
 (W*W)(n)\le C_1 W(n)/n,\qquad
 W^{*j}(n)\le\frac{C_1^{j-1}W(n)}{n(j-1)!}\quad(2\le j\le n).
\]
For the first inequality each of the four products,
for example $\mathfrak a_i\mathfrak b_{n-i}$, is
logarithmically convex in $i$. At $1,n-1$ it is
$O(W(n)/n)$ and at $2,n-2$ it is $O(W(n)/n^2)$.
The latter bound thus holds throughout the interior.
Induct for the second inequality, using $1/i\le1/(j-1)$
on the support of $W^{*(j-1)}$.

Through order $n$ one can introduce $n$ parameters
$y_i$ and solve
\[
   \cH_0(z)+\sum_{i=1}^n y_i\,\cH_i(z)/W(i)=0 .
\]
The solution is holomorphic and bounded for
$\sum|y_i|<c_0$ independently of $n$. For example,
subtract $J^{-1}$ times the left side from $z$ to
obtain a contraction on a smaller closed ball, using
Cauchy's estimate there. Each mixed derivative in an
ordered list of $j$ directions at zero, divided by $j!$,
is bounded by $C_2^j$. Use distinct auxiliary variables
in the $j$ coordinate directions even for repeats, and
apply Cauchy's estimate with radii $c_0/(2j)$. Now set
$y_i=W(i)\epsilon^i$. Degree one in the parameters
gives the main term of \eqref{eq:lincoeff}, and all
higher degrees together cost $O(W(n)/n)$ by convolution.

\subsection{Extracting the two tails}

\begin{proof}[Proof of Proposition~\ref{prop:divergence}]
Take $z$ to consist of the real coefficients of $P,Q$
and the variable $u$. Use the two stationarity systems
in \eqref{eq:Fopt}--\eqref{eq:Bopt} and, in the last
row, the difference of the objectives, extended minus
compressed. At the base point the last row of $J$ is
zero except for its final entry $-\beta$, so $J$ is
invertible by the Hessian bounds.

Every coefficient at $\epsilon=0$ can be calculated
under the integral as in Section~\ref{sec:variation}.
The cutoff contributes no derivatives there. Make the
change to $y=sx$ of Section~\ref{sec:analytic} before
continuing the coefficients holomorphically. With
$w=\epsilon y/s$, the two integrands in the last
row, apart from their common density $\e^{-y/s}/s$,
occur as the first minus the second of
\[
   \frac{f_0(\e^yP(y/s))}{1-w},\qquad
   \frac{f_0((1-w)\e^yQ(y/s))}{1-w}.
\]
On bounded $y$-intervals a uniform positive radius in
$w$ is available and the growth of the integrated
coefficients is at most exponential.

On the negative tail the quadratic terms are
\[
 \frac{\e^{2y}P(y/s)^2}{4(1-w)},\qquad
          (1-w)\frac{\e^{2y}Q(y/s)^2}{4}.
\]
The errors on $|w|\le1/2$ are
$O(\e^{4y}(1+|y|)^{4m})$. On the positive tail the
leading terms are $\e^yP(y/s)/(1-w)$ and $\e^yQ(y/s)$,
with errors $O(1+y)$ on the same disk. Indeed the
argument of $1-w$ is at most $\pi/6$ in absolute
value, and we can keep the polynomial arguments within
$\pi/12$ of zero by reducing the neighbourhood and
starting sufficiently far out. This permits the
sector estimate for the continued logarithm.

For real $s$, Cauchy's bound on these errors costs
$2^n|x|^n$. The rates in $|x|$ after including the
density are $4s-1$ and $1$. Since $\min(\xi,\delta)\le1/3$,
even with the fixed polynomial factors their contribution
is $O(W(n)/n)$. The second integrand has no leading term
of order $n\ge2$ on either tail. For the first we may
complete both half-lines, at exponential cost, and
integrate the polynomials exactly. Each loss of one
degree costs a factor $O(1/n)$. Thus the last component
of $\cH_n(z)$ is
\[
        (-1)^n P_m^2\mathfrak a_n/4+
                        P_m\mathfrak b_n+O(W(n)/n)
\]
on a complex neighbourhood in $z$. The finite target
polynomial has disappeared for $n>m$. Applying Cauchy's
bound in the coefficients gives $O(W(n))$ for the other
rows. Now \eqref{eq:lincoeff} and $P_m=\beta$ at the
base point give \eqref{eq:factorial}.

For the derivative bound take a complex disk of radius
$c_1/n$ in $s$ about each real point, with $c_1$ small.
In $y$ the positive decay rates of the two main terms,
$2-\Re(1/s)$ and $\Re(1/s)-1$, and the factor $1/|s|$
in coefficient extraction, change by relative
$O(1/n)$. Hence the real weights $W(i)$ at the centre
work simultaneously for $i\le n$. The same error bounds
hold there with the main terms continued analytically
and the base point continued by Section~\ref{sec:analytic}.
Cauchy's estimate on the remainder gives the assertion.
\end{proof}

\subsection{A second change of sign}

At each fixed $s\le2/3$ the first term in
\eqref{eq:factorial} dominates, including at equality
because of the extra $m$ powers of $n$. At fixed
$s>2/3$ the second dominates. The series therefore
has radius zero. At every fixed truncation there
is a first nonzero omitted coefficient, so the
resulting error in the centre exceeds $1/N$ by
a factor tending to infinity. This argument gives
no optimal choice of truncation with $n$ varying
with $D$.

On a compact interval with $2/3$ in its interior
the large even coefficients are positive. For
all sufficiently large odd $n$ the coefficient $u_n$
has exactly one zero on this interval, at
\begin{equation}\label{eq:oddzero}
  \frac23+
  \frac{m\log n+\log(\beta(2/3)3^m/4)}{9n}
                    +O\big((\log n)^2/n^2\big).
\end{equation}
Indeed put $\Psi=\beta\mathfrak a_n/(4\mathfrak b_n)$.
Off $1/2\le\Psi\le2$ the sign is settled. Inside,
$u_n/\mathfrak b_n=1-\Psi+O(1/n)$ with derivative
of the error $O(1)$, while
\[
  (\log\Psi)'=-2(n+2m+1)/\xi-(n+m+1)/\delta+O(1).
\]
This proves uniqueness. At $2/3$ the logarithm is
$m\log n+\log(\beta(2/3)3^m/4)+O(1/n)$ and its
derivative is $-9n+O(1)$. Its second derivative is
$O(n)$ on the interval. Taylor's formula gives
\eqref{eq:oddzero}. This zero concerns high orders of
the expansion. The change in the observed preference
at $c_*$ is controlled by its first two orders.

\section{Removing a term before matching roots}\label{sec:projective}

All orders of \eqref{eq:allorders} are insensitive
to $e$. To compare the actual centres for the two
signs, the error in \eqref{eq:rough} can be too large.
An improvement comes from the covariance of the $k$th
derivative under fractional linear transformations,
a form of Bol's identity \cite{Bol}.

\begin{prop}\label{prop:proj}
For the extended frequency on the torus and in height
under $D\le\kappa L$ with $\kappa$ sufficiently small,
\begin{equation}\label{eq:proj}
      -N^{-1}\log\rho_r=j_r^0(0,p_c)
                                  +O(\eta_r+\eta_r^{2/l_*}).
\end{equation}
\end{prop}

\begin{proof}
Put $\eta=\eta_r$ and consider the Taylor model $G_J$
on data retained by Proposition~\ref{prop:spread}.
The exclusions there are negligible for the new bound.
As in Section~\ref{sec:transport}, all limits of the
local polynomials attain the minimum after scaling.
Uniformly on fixed discs, with fixed derivatives,
\[
      G_J(v)=\sum_{j=1}^{r+2} A_j v^j/j!+O(\eta^2),
        \qquad A_{r+1}=-Z+O(\eta),\quad A_{r+2}=O(\eta)
\]
by the formulas after \eqref{eq:next}. For small
complex $t$ put $\phi_t(v)=v/(1+tv)$ and
\[
   G_t(v)=G_J(\phi_t(v))+(k-1)\log(1+tv).
\]
Then
\begin{equation}\label{eq:Bol}
      (\exp G_t)^{(k)}(v)
         =(1+tv)^{-k-1}(\exp G_J)^{(k)}(\phi_t(v)).
\end{equation}
Indeed to evaluate at $a$ replace $\exp G_J(u)$ by
$(u-\phi_t(a))^j$ in the linear transformation. Before
taking the derivative the left side is
$(v-a)^j(1+tv)^{k-1-j}(1+ta)^{-j}$. For $j<k$
this is a polynomial of degree below $k$, for $j>k$
it vanishes to order above $k$ at $a$, and for $j=k$
it gives the required factor. This proves the local
identity by Taylor expansion.

Choose
\begin{equation}\label{eq:tproj}
          t=\frac{A_{r+2}}{(r+1)(r+2)A_{r+1}}=O(\eta).
\end{equation}
The term $-tv^2G_J'(v)$ of the first variation
cancels the coefficient at order $r+2$ up to
$O(\eta^2)$. The logarithmic correction in $G_t$ is
linear to the same accuracy. Thus the Taylor polynomial
$P_t$ of $G_t$ of degree $r+1$ differs from $G_t$
by $O(\eta^2)$ on every fixed disc and its list of
derivatives is $(A_{1:r},-Z)+O(\eta)$. By
\eqref{eq:Bol} the homography moves the roots by
$O(\eta)$, preserving multiplicities. Lemma~\ref{lem:match}
in its version for the minimizing family
then costs $O(\eta^{2/l_*})$ for passage to $P_t$.
Taylor remainder for the original function can be
included at precision $o(\eta^2)$. As in the proof
of Proposition~\ref{prop:spread} we obtain
$|Z|\ge p_c-O(\eta+\eta^{2/l_*})$, giving the upper
bound on frequency by \eqref{eq:w0}.

For a lower bound it is necessary to prescribe $P_t$
itself to this accuracy. At $a=\eta$ prescribe the
means of $Y_{0:r}$ as in \eqref{eq:extendedY} in
terms of independent parameters $(A_{1:r},Z)$,
using the full moment. The mean vector is a smooth
function of these parameters with bounded derivatives
by the mean equations in the proof of
Proposition~\ref{prop:spread}. At this mean, the map
from the parameters to the derivatives of $P_t$
with the last sign reversed is the identity up to
$O(\eta)$ in $C^1$. Indeed these are finite polynomial
operations except for the division by $A_{r+1}$
bounded away from zero in \eqref{eq:tproj}. The
estimates for orders $r+1,r+2$ hold with parameter
derivatives by binomial inversion. On compact sets
with fixed margins we can therefore prescribe exactly
a minimizing polynomial scaled to
$e(p_c+C_1(\eta+\eta^{2/l_*}))$, at a cost $O(\eta)$
in the initial parameters. Use contraction in a ball
of small fixed radius centred at the desired list.

In the ball of Lemma~\ref{lem:one}, all nonconstant
coefficients vary by $O(\eta L_0^{-s})=o(\eta^2)$.
Use the same $t$ as at the mean. The new error in
$G_t-P_t$ is still $O(\eta^2)$, so the matching and
the inverse homography keep $m$ indices within radius
$c$ of the chosen start for $C_1$ large enough. The
start remains in the strip and satisfies the level
as before. The cost per $N$ is
$j_r^0(0,p_c)+O(\eta+\eta^{2/l_*})$, proving the claim.
\end{proof}

\section{Moving all the multiple roots for the second derivative}
\label{sec:newton}

For $k=2$ we can improve \eqref{eq:proj} in every
degree. Suppose, for example, that near a root of
multiplicity four the function is perturbed by a
small amount $\epsilon$. A change of the roots by
order $\epsilon^{1/4}$ could be too large for the
comparison of the signs. We will allow the polynomial
we are matching to change by $O(\epsilon)$. We ask
that the four roots in the two models agree up to
a common translation. This amounts to three complex
conditions on the perturbation. All the groups at
different roots must be treated at once.

\subsection{An infinitesimal assertion}

Write $H_0=P'$ and $E=E_2(P)=H_0'+H_0^2$. We first
work with any polynomial $H_0$ of degree $r\ge1$.
The linearization of $E$ in $H_0$ is
$b\mapsto b'+2H_0b$. Let $D_0=\gcd(E,E')$.

\begin{lem}\label{lem:submersion}
The linear map
\[
      b\longmapsto b'+2H_0 b\bmod D_0,\qquad
                        \deg b\le r,
\]
is onto $\C[v]/(D_0)$. One can even impose
$\deg b\le r-2$, allowing just zero for $r=1$.
In particular $\sum_{a:E(a)=0}(\operatorname{ord}_a E-1)
\le r-1$, summing over distinct roots.
\end{lem}

The connection with complex dynamics comes from
the Newton map of $\exp P$,
\[
          f(v)=v-1/H_0(v),\qquad f'=E/H_0^2 .
\]
For the setting of such maps see
\cite[Section~1]{Mam}. Local coordinates at multiple
critical points of general rational maps are studied
in \cite[Proposition~2.2]{LSV}. Here the parameters
are restricted to $H_0$, and a zero of $E$ could
even be a pole of $f$. We use the contraction
argument for quadratic differentials of possibly
infinite mass, as in Epstein \cite[Proposition~2
and Section~4, in particular Lemma~3]{Eps}. We give
the details for these maps, including how a failure
of surjectivity would produce an invariant differential.

\begin{proof}
The directions $H_0'$ and $H_0+vH_0'$ give $E'$
and $2E+vE'$ respectively. Their degrees as directions
are $r-1,r$. Thus it suffices to prove the first
assertion, and the dimension bound follows as well.

\subsection*{The differential from the missing direction}

If the image is proper there is a nonzero rational
function $T$ tending to zero at infinity, with
denominator dividing $D_0$, such that
\[
       \sum_{a\in\C}\operatorname{Res}_a
                    T(b'+2H_0 b)\dd v=0\qquad(\deg b\le r).
\]
Indeed a linear functional on the quotient is a
sum of evaluations of derivatives at each root of
$D_0$ up to order one less than its multiplicity
there. Each evaluation is obtained by a single
term of a partial fraction expansion.

Let $A$ be the polynomial part of $2H_0T-T'$ and set
\[
              U=2H_0T-T'-A,\qquad Q=EU .
\]
The sum of residues of $bU$ at finite points
vanishes for $\deg b\le r$, by subtracting the
derivative of $bT$. Thus the coefficients at
$v^{-1},\ldots,v^{-r-1}$ of $U$ vanish and
$U=O(v^{-r-2})$. At a pole of $T$ the derivative
term has strictly higher pole order than $2H_0T$,
and this order is at most the multiplicity in $E$.
It follows that $Q$ is a nonzero polynomial of
degree at most $r-2$. The key identity is
\begin{equation}\label{eq:resnewton}
        Q/f'=H_0^2 U=2H_0 ET-(H_0^2 T)'-H_0^2 A .
\end{equation}
This is a polynomial plus a rational derivative.
In particular \emph{every} finite residue is zero.

\subsection*{The image under the Newton map}

For finite regular values consider the coefficient
of the pushforward of $Q(v)\dd v^2$,
\[
                 Q_1(z)=\sum_{f(v)=z}\frac{Q(v)}{f'(v)^2}.
\]
It extends holomorphically across finite critical
values. Indeed it is locally integrable by change
of variables, since the inverse image of a compact
subset of the plane is compact in the plane. Thus
there can be at most simple poles. The contour
integral on a small circle about each candidate
pole is the integral of $Q/f'$ on the inverse image
of the circle, taking all lifts together. It vanishes
by \eqref{eq:resnewton}.

Near infinity the principal inverse is $v=z+O(z^{-r})$
with derivative $1+O(z^{-r-1})$. It contributes
$Q(z)+o(1)$. The remaining inverses tend to finite
poles with derivatives tending to zero, as is seen
in the local power coordinate at each pole.
Consequently $Q_1=Q$ by Liouville's theorem.

Although the mass over the whole plane is infinite,
on discs of radius $M$ we have
\begin{align*}
 0&\le\int_{|z|\le M}\left(
    \sum_{f(v)=z}\frac{|Q(v)|}{|f'(v)|^2}-|Q(z)|\right)\area z\\
  &=\int_{|f(v)|\le M}|Q(v)|\area v-
                       \int_{|v|\le M}|Q(v)|\area v
                       \ll M^{\deg Q+1-r}=o(1).
\end{align*}
For the upper bound use $|v|\le M+O(M^{-r})$
when $|f(v)|\le M$ by the formula for $f$.
The integrand is nonnegative and continuous at the
regular values, so vanishes there. On an open sector
near infinity divide a secondary summand of $Q_1$
by the principal one. There is such a branch since
$f$ has degree $r+1$. This holomorphic ratio is real
by equality in the triangle inequality, hence constant.
It tends to zero at infinity. This would make $Q$
vanish identically on the image of the secondary
branch, a contradiction.
\end{proof}

\subsection{Matching after a change of coefficients}

Fix a polynomial $P^0$ of degree $r+1$, and take
disjoint small discs around all distinct roots $a$
of $E^0=E_2(P^0)$ with multiplicities $m_a$.
For $G$ holomorphic and close to $P^0$ on a larger
disc, the monic factors for $E_2(G)$ on the small
discs vary holomorphically, by the contour formulas
for power sums used in Section~\ref{sec:compress}.
In each factor translate the mean of the roots to
zero and keep its coefficients of orders zero to
$m_a-2$. This gives a list $\cB(G)$, empty at the
simple roots. Both this map and the means of the
roots have bounded derivatives on a smaller
neighbourhood in the supremum norm, by the same
contour formulas and Cauchy estimates.

The differential of $\cB$ at $P^0$ on polynomials
of degree at most $r+1$ is onto, even fixing the
top two coefficients. In fact the first variation
of the factor at $a$ before centring, in the
coordinate $v-a$, is
\[
       \frac{\text{variation of }E_2(G)}
                    {E^0(v)/(v-a)^{m_a}}
                     \pmod{(v-a)^{m_a}},
\]
by differentiating the factorization. Centring only
changes the coefficient of degree $m_a-1$ to first
order. The denominators are units locally and the
variations of $E_2(G)$ in polynomial directions are
those of Lemma~\ref{lem:submersion} with $b$ the
derivative of the direction. The assertion follows
by the Chinese remainder theorem.

Choose a subspace on which the differential is
invertible. For $P$ near $P^0$, any sufficiently
small change of $\cB(P)$ is achieved by varying $P$
in this subspace by at most a constant times that
change. This also applies to a small $C^1$ perturbation
of the map, by local inversion on this subspace.
When two nearby models have the same list $\cB$,
the roots within each disc match by a single
translation, bounded by a constant times the difference
of the models in supremum norm. Indeed the two centred
factors agree and the shift is the difference of
their means. The bounds hold uniformly on compact
families of base polynomials by a finite cover.

\begin{prop}\label{prop:newton}
For $k=2$ and every fixed $m\ge2$, on the torus
and in height under $D\le\kappa L$ with $\kappa$
sufficiently small,
\begin{equation}\label{eq:newtonrate}
         -N^{-1}\log\rho_r=j_r^0(0,p_c)+O(\eta_r).
\end{equation}
\end{prop}

\begin{proof}
Put $\eta=\eta_r$. For the upper bound on frequency
the local logarithm without constant on good cells
is within $O(\eta)$ of the polynomial with derivatives
$(A_{1:r},-Z)$ on the required fixed discs, by
\eqref{eq:extapprox} and \eqref{eq:taylor}. Use the
compact sets in the proof of Proposition~\ref{prop:spread}.
Vary this polynomial by $O(\eta)$ keeping the top
derivative unchanged, to match the list $\cB$ of
the local logarithm. All the root errors are now
$O(\eta)$, including the one at the start. Hence
$|Z|\ge p_c-O(\eta)$, which suffices in \eqref{eq:w0}.

For the lower bound take a minimizing polynomial
scaled to $Z=e(p_c+C_1\eta)$ with $C_1$ large.
Use $a=\eta$ and prescribe the means in terms of
$(A_{1:r},Z)$ as in the proof of
Proposition~\ref{prop:proj}. At those means $G_J$
is a perturbation of size $O(\eta)$ of the polynomial
of these parameters, also in first derivatives in
the parameters. Thus the map to $\cB(G_J)$ is a
small $C^1$ perturbation of the map for polynomials.
By the inversion above we may adjust the parameters
by $O(\eta)$ to obtain exactly the list $\cB$ of
the scaled minimizer. This costs $O(\eta)$ in
the positions at the mean, uniformly for fixed
$C_1$ and $D$ sufficiently large.

There is still the variation across the ball of
Lemma~\ref{lem:one}. In the logarithm without constant
it costs $O(\eta L_0^{-s})=o(\eta^r)$, since
$L_0\ge D$ and $(1-s)(r-1)/(r+1)<s$. Include the
Taylor remainder with the same precision. Even
the exponent $1/r$ in Lemma~\ref{lem:match} suffices
for a further $o(\eta)$ error in positions.
Thus $C_1$ can absorb all the distance errors.
The start moves by $O(\eta\ell_r)$, stays in the
strip and meets the level. Applying the estimate
for the ball as in Proposition~\ref{prop:spread}
proves \eqref{eq:newtonrate}.
\end{proof}

\subsection{A reference centre common to the signs}

Define $\bar c_D$ near $c_*$ by
\begin{equation}\label{eq:bar}
                 j_r^0(0,p_{\bar c_D})=j_m^0(0,1).
\end{equation}
Existence and local uniqueness follow from
\eqref{eq:refcost} with derivatives. For $k=2$ in
all degrees, and for any $k$ under the condition
$2(m+1)\ge l_*(r+1)$, we have
\begin{equation}\label{eq:splitcentre}
   \boxed{\displaystyle
    c_{D,e}=\bar c_D+\frac{c_*}{r+1}\,M_e\,\eta_m+o(\eta_m).}
\end{equation}
Indeed the extended rate per $N$ is $j_r^0(0,p_c)+o(\eta_m)$.
For $k=2$ this follows from \eqref{eq:newtonrate}
since $\eta_r=o(\eta_m)$. Under the displayed inequality,
$\eta_r+\eta_r^{2/l_*}=o(\eta_m)$ by \eqref{eq:units},
so \eqref{eq:proj} suffices. At equality $l_*>2$
and the ratio of logarithmic factors in the second
term is $R^{2/l_*-1}\to0$. At \eqref{eq:cd} the costs
per $N$ differ by $o(1/N)$. Insert these bounds
and \eqref{eq:mcost}, then use the derivative of
$j_r^0(0,p_c)$ at $c\to c_*$, tending to
$-(r+1)\beta/c_*$. This gives \eqref{eq:splitcentre}.
It uses the actual first harmonics at finite $D$,
without approximating them by a fixed truncation in
$1/R$.

\section{Opposite preferences for the third derivative}\label{sec:third}

The sign of the difference in \eqref{eq:splitcentre}
comes from the last derivative in the algebraic system
\eqref{eq:fibre}. We evaluate the two maxima in
\eqref{eq:Me} for the two smallest derivative orders
covered by the theorem.

For $k=2$ the only coordinate in \eqref{eq:power}
satisfies $x^{m+1}=e/m!$. Hence
\begin{equation}\label{eq:secondk}
     M_+=\frac{(m!)^{1/(m+1)}}m,\qquad
                        M_-=M_+\cos\frac{\pi}{m+1}.
\end{equation}
Thus for $k=2$ and every fixed $m\ge2$,
\begin{equation}\label{eq:binary}
 c_{D,+}-c_{D,-}\sim
  \frac{c_*(m!)^{1/(m+1)}}{m(r+1)}
       \left(1-\cos\frac{\pi}{m+1}\right)\eta_m>0.
\end{equation}
For instance $m=2$ gives a correction to $\bar c_D$
twice as large for large values as for small ones.

For $k=3$ put $q_1=m+2$ and $x_2=t x_1$.
The equation $p_{q_1}=0$ forces $t^{q_1}=-1$.
Interchanging the two indices we may take
\[
      t=\exp(2\ii h_j),\qquad
      h_j=\frac{(j+1/2)\pi}{q_1},\qquad 0\le 2j+1<q_1,
              \quad j\in\Z .
\]
When $q_1$ is odd there is also $t=-1$ with
$2x_1^{q_1-1}=e/m!$. This gives zero for the sum
$Y=x_1^{-1}+x_2^{-1}$ and cannot attain the strictly
positive maximum. In the other cases
\begin{align*}
       Y^{q_1-1}
          &=e\,m!\,(1+1/t)^{q_1-1}(1-1/t)\\
          &=e(-1)^j m!\,(2\cos h_j)^{q_1-1}\,2\sin h_j .
\end{align*}
All roots of the last equation are achieved by common
rotation. Put
\[
     A_j^*=\frac{2\cos h_j}{m}(2m!\sin h_j)^{1/(q_1-1)} .
\]
Then the two signs give
\begin{equation}\label{eq:thirdorder}
     M_e=\max_j\left(A_j^*
       \begin{cases}
           1&\text{if }(-1)^j=e,\\
           \cos(\pi/(q_1-1))&\text{if }(-1)^j=-e .
       \end{cases}\right)
\end{equation}

For $m=2$ we have
$A_0^*/A_1^*=(\cot(\pi/8))^{2/3}>1$, hence
$M_+>M_-$. For $m=7$, $q_1=9$, compare
$x(1-x^2)^4$ at the four successive points
$x=\sin h_j$. The function increases to $x=1/3$
then decreases. At $j=1$, $x=1/2$ and the value is
$81/512$. The last two points give less. At $j=0$
use $x<\pi/18<7/40$ and
\[
                    \frac7{40}\left(1-\frac{49}{1600}\right)^4
                                                    <\frac{81}{512}.
\]
Consequently $M_-=\sqrt3\,(7!)^{1/8}/7>M_+$.
In these two cases $r=1$ and $3$ respectively and
\eqref{eq:splitcentre} applies. This and
\eqref{eq:secondk} prove the comparisons of the two signs in
Theorem~\ref{thm:location}.

\subsection{A distribution of algebraic corrections}

For the third derivative one can follow the changes of
preference indefinitely in the \emph{compressed}
correction. The following result concerns $M_e$ only.
The restriction for $k=3$ in \eqref{eq:splitcentre} prevents
inferring the same conclusion for all the centres
from that formula.

\begin{prop}\label{prop:parity}
Take $m$ uniformly in $\{2,\ldots,M\}$ and let
$M\to\infty$. At $k=3$ we have
\begin{equation}\label{eq:mix}
  \frac{(m+2)^2}{\pi^2}\log\frac{M_+}{M_-}
     \law \tfrac14\delta_{-1/2}
            +\tfrac12\operatorname{Unif}[-1/2,1/2]
            +\tfrac14\delta_{1/2}.
\end{equation}
In particular each strict preference has natural
density one half.
\end{prop}

\begin{proof}
The function $l(h)=\log\cos h+\log\sin h/(q_1-1)$
on $(0,\pi/2)$ has its unique maximum at
$h_*=\arcsin(q_1^{-1/2})$. Put
\[
        X_{q_1}=q_1 h_*/\pi-1/2
                 =\sqrt{q_1}/\pi-1/2+O(q_1^{-1/2}).
\]
Within each parity only the two integers around
$X_{q_1}$ of that parity need be tested by monotonicity,
for large $q_1$. We have $l''(h_*)=-2q_1/(q_1-1)$
and $l'''=O(\sqrt{q_1})$ on $|h-h_*|\le3\pi/q_1$.
For all the candidates this gives
\[
    \frac{q_1^2}{\pi^2}(l(h_*)-l(h_j))
                           =(j-X_{q_1})^2+O(q_1^{-1/2}).
\]
The opposite parity in \eqref{eq:thirdorder} adds
$1/2+O(q_1^{-1})$ to this loss. Let $j_*$ be a nearest
integer to $X_{q_1}$. Comparing the two minima gives
\[
    \frac{q_1^2}{\pi^2}\log\frac{M_+}{M_-}
       =(-1)^{j_*}\min\{1/2,1-2|j_*-X_{q_1}|\}
                                         +O(q_1^{-1/2}).
\]
At a tie of nearest integers the main term is zero.

The numbers $X_{q_1}$ are uniformly distributed modulo
two. Indeed for $0\le a<b\le2$, the number of integers
$q_1$ with $\sqrt{q_1}/\pi\in[2n+a,2n+b)$ is
$4\pi^2 n(b-a)+O(1)$ by subtraction of squares.
The last partial block contributes $O(\sqrt M)$ terms.
Translation and an $o(1)$ perturbation preserve the
conclusion. Thus the limiting parity of $j_*$ is
balanced and independent of its distance from
$X_{q_1}$, uniform on $[0,1/2]$. This gives
\eqref{eq:mix}, whose law has no atom at zero.
\end{proof}

\section{Which Hermite gaps must fit?}\label{sec:hermite}

We now refine \eqref{eq:Jext} when $2\le m\le k$,
so $r=1$. Write
\[
       B=B_1,\qquad\eta=\eta_1=B^{-1/2},\qquad
       \ell=\ell_1,\qquad z=g/B,\qquad W=U_{2:J}.
\]
The level test is $e\Re z\ge\chi_*=R^{1-m}$.
On the extended scale $|z|$ is bounded above and
away from zero. The angular position of $z$ will
depend on how many distances are just at the
threshold in the limiting configuration.

Let $\cR_k$ be the roots of the monic probabilists'
Hermite polynomial
\[
        \He_k(u)=k!\,[v^k]\exp(uv-v^2/2).
\]
They are real, simple and symmetric. Indeed the
recurrence $\He_{j+1}=u\He_j-j\He_{j-1}$ from the
generating function gives interlacing by the signs at
successive roots and monicity, starting at $1,u$.
For a quadratic logarithm $A_1 v-zv^2/2$ the roots
of $E_k$ occur at $A_1-zv=w\sqrt z$, $w\in\cR_k$.
Fix the square root locally. A root at zero sets
$A_1=u\sqrt z$ for some $u\in\cR_k$. In particular,
\begin{equation}\label{eq:herm}
  d=d_{k,m}=\min_{u\in\cR_k}
      \big(\text{$m$th smallest of } |u-v|,\ v\in\cR_k\big).
\end{equation}
For a minimizing $u$, count the distances strictly
less than $d$, including zero. We need either one or
two further distances, among those equal to $d$.

\begin{lem}\label{lem:both}
Two simultaneous distances are required exactly when
$k$ and $m$ are both odd. In this case the only
minimizing $u$ is zero and the two neighbours in
question are $v=\pm d$.

Otherwise form the list of ordered pairs $(u,v)$ with
$u$ minimizing and $|u-v|=d$. Each pair suffices,
and the maximum
\begin{equation}\label{eq:buv}
                b_*=\max b_{uv},\qquad b_{uv}=(2v-u)/3
\end{equation}
is positive and achieved by a unique pair.
\end{lem}

\begin{proof}
We use \cite[Theorem~19.1]{PoulyBranch}, which gives
rational linear independence of the positive Hermite
roots, here needed at just one order. If two neighbours
are at equal distance they form with $u$ an arithmetic
progression. Writing the entries as signed positive
roots or zero, independence forces $u=0$ and opposite
endpoints. Thus $k$ is odd. The number strictly closer
is odd in this case, so if two are needed $m$ is also
odd.

Conversely let $k=2j+1$ and $m=2l+1$, and write the
nonnegative roots $0=x_0<x_1<\cdots<x_j$, with
$x_{-i}=-x_i$. The positive-side spacings strictly
increase outwards. Indeed $f(x)=\e^{-x^2/4}\He_k(x)$
satisfies
\[
                    f''+(k+1/2-x^2/4)f=0.
\]
Compare translates starting at successive nonnegative
zeros, normalizing initial derivatives to one. For
the first and second solutions $a,b$, the derivative
of $a'b-ab'$ is strictly negative while both are
positive, by the strictly decreasing coefficient.
The expression starts at zero. The second solution
cannot reach zero before or at the first one's
next zero.

Consequently among blocks of $2l+1$ consecutive roots
the block from $-x_l$ to $x_l$ is uniquely shortest.
Moving a block centred at index $i\ge0$ one place
to the right replaces the left gap by a larger gap
on the right since $|i-l+1/2|<i+l+1/2$. Use symmetry
on the other side. Any set of $m$ roots therefore has
diameter at least $2x_l$, with equality only on the
central block. It follows that $d=x_l$, with centre
zero forced and both endpoints required.

In the one-distance case the nonzero numbers $2v-u$
are distinct for distinct ordered pairs. If both
absolute values are nonzero and different, the
coefficients of magnitudes two and one recover both
signed roots by independence. A single coefficient
of magnitude one, two or three distinguishes respectively
$v=0$, $u=0$ and $u=-v$ and recovers the pair.
These cases exhaust the list, and zero cannot occur.
Symmetry gives the assertion about $b_*$.
\end{proof}

In the one-distance case write $b=b_*$ and retain
the maximizing pair for use below. In the two-distance
case write $b=2d/3$ so that $b_{0,\pm d}=\pm b$.
Here $b$ is local to this calculation and the upper
width of the strip plays no role.

\section{Using a gap as a complex coordinate}\label{sec:coordinates}

We need an accurate condition on the actual distance
near a limiting equality in \eqref{eq:herm}. Its
first correction depends on \emph{both} Hermite
indices, including which of the two points is the start.

\subsection{The slope and the second root}

Use $G_J$ in units of $\ell$ at the proposed start.
In its coefficient relations replace $\eta$ by an
auxiliary variable $t$ from zero to $\eta$, keeping
$R$ and the laws of the prime sums fixed. In particular,
with $V=A_1$ we have
\begin{align}
 U_0&=z/R,\qquad U_1=z+tV,\qquad Z_0=z-U_2/R,\notag\\
 -A_2&=Z_0+2tV=:B_2',\qquad
 A_3=t(2z+3tV-3U_2/R+U_3/R^2)=:tC_3'.                 \label{eq:germ1}
\end{align}
The names $B_2',C_3'$ are used only for these
coefficients. Solve $E_k(G_J)(0)=0$ for $V$ near
$u\sqrt{Z_0}$, giving $V_u(z,W;t)$, and write
$p_{uv}$ for the root near $(u-v)/\sqrt{Z_0}$ for
$v\ne u$. These functions are holomorphic on local
charts with fixed margins, for $z$ away from zero and
$W$ bounded, by simplicity at $t=0$. They include
all the relevant solutions by compactness and
Lemma~\ref{lem:two}. In a large fixed disc containing
the required window and all limiting roots there are
exactly $k$ roots for small $t$. The derivative equation
at the start is exact for the true function at $t=\eta$
as soon as $J\ge k$. At a true start, the normalized
positions of all other roots in the window differ
from their polynomial values by $O(D^{-C_1})$ for
any desired fixed $C_1$ by choosing $J$ sufficiently
large, since the limiting roots are separated.

For $u\ne v$ put
\begin{equation}\label{eq:gapcoord}
                    Z_{uv}=\left(\frac{u-v}{p_{uv}}\right)^2.
\end{equation}
This has the advantage that, for $|u-v|=d$, the
polynomial distance test is just
$|Z_{uv}|\ge p_c=(d/c)^2$. We have
\begin{align}
 V_u&=u\sqrt{Z_0}+O(t),\notag\\
 p_{uv}&=\frac{u-v}{\sqrt{Z_0}}-
             t\,\frac{u^2-v^2}{3z}+O(t/R+t^2),\label{eq:gap1}\\
 Z_{uv}&=Z_0+\tfrac23 t(u+v)\sqrt z+O(t/R+t^2).
                                                      \label{eq:gap2}
\end{align}
The bounds include all fixed derivatives in the
bounded data, on smaller charts. The first variations
in $t$ are given by Taylor expansion at zero.

For clarity \cite[(33.2)--(33.3)]{PoulyBranch} give
the intermediate expansions, with equal derivative
orders at the two roots. With $B'=B_2'$, $C'=C_3'$,
they read
\begin{align*}
  V_u&=u\sqrt{B'}-\frac{tC'}{6B'}(u^2-k+1)+O(t^2),\\
  p_{uv}&=\frac{u-v}{\sqrt{B'}}+
       \frac{tC'}{6(B')^2}(2u-v)(u-v)+O(t^2).
\end{align*}
Indeed the cubic term in the logarithm changes the
order-$k$ coefficient by $tC'/6$ times the coefficient
three places earlier at the quadratic logarithm.
The ratio to the slope derivative is
$(u^2-k+1)/B'$ by the Hermite recurrence. At the
translated point the slope becomes
$V_u-B'p_{uv}+tC'p_{uv}^2/2+O(t^2)$ and the quadratic
parameter becomes $B'-tC'p_{uv}+O(t^2)$. Applying
the first formula with $v$ there gives the second.
These calculations are uniform on the compact sets
here by analytic inversion. Inserting \eqref{eq:germ1}
in the first term of the position gives a correction
$-tu(u-v)/z+O(t/R+t^2)$. Adding the second term
proves \eqref{eq:gap1} and hence \eqref{eq:gap2}.

\subsection{Three real charts}

At fixed $W$ use one of the following local coordinate
pairs $(p,\omega)$ in place of $z$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Take $Z=Z_{uv}=p\e^{\ii\theta}$ with
$\omega=\theta$ in a local determination. With the
principal square root away from the cut, use
$-\pi<\theta<\pi$. Crossing the cut changes the two
indices simultaneously when returning to that
determination.
\item Near the imaginary axis take $p=|Z_{uv}|$ and
$\omega=\chi=e\Re z$, on a specified half-plane
$\Im z>0$ or $\Im z<0$.
\item In the two-distance case near the negative
real axis continue the square root through argument
$\pi$ and set
\begin{equation}\label{eq:twogap}
  p=\frac{|Z_{0,d}|+|Z_{0,-d}|}{2},\qquad
  \omega=y=\frac{|Z_{0,d}|-|Z_{0,-d}|}{2t}.
\end{equation}
Then the two inequalities are equivalent to
$p\ge p_c+t|y|$ for $t>0$.
\end{enumerate}
The quotient in \eqref{eq:twogap} extends smoothly
at $t=0$, since the two moduli coincide there.
By \eqref{eq:gap2},
\[
       y=b\sqrt{|z|}\cos(\arg z/2)+O(1/R+t)
\]
with derivatives in $z$. Thus the angular derivative
is bounded away from zero near argument $\pi$.
This proves regularity of the third chart. For the
first use $\del_z Z_{uv}=1+O(t)$, and for the second
use also the nonzero angular derivative of $\Re z$.
All inverses have bounded fixed derivatives including
at $t=0$.

Write $z=z(p,\omega,W;t)$ for an inverse, and
\begin{equation}\label{eq:lowgap}
               L(W)=(z/R,z+tV_u(z,W;t)).
\end{equation}
Dependence on $W_l$ enters through $W_l/R^{l-1}$
by binomial inversion. This remains so after
continuation of the quotient at $t=0$, by integrating
its numerator derivative in $t$. Thus each $W_l$
derivative costs a factor $O(R^{1-l})$ for all the
charts, inverses and $L$, so $D_W^2 L=O(R^{-2})$.
In either chart using a single gap, inversion gives
\begin{align}
 L_0&=(Z+U_2/R)/R+O(t/R),\notag\\
 L_1&=Z+U_2/R-t b_{uv}\sqrt Z+O(t/R+t^2).          \label{eq:gapL}
\end{align}
In the second chart $Z$ has fixed modulus but its
argument can depend on $W$ and $t$. The coefficient
$b_{uv}$ comes from adding the slope $tu\sqrt z$
to the inverse correction $-2t(u+v)\sqrt z/3$.

\section{The finite cost of the Hermite charts}\label{sec:inclined}

For each chart in Section~\ref{sec:coordinates}, solve
\eqref{eq:graph} with $j=1$, low graph $L(W)$ in
\eqref{eq:lowgap} and the full $\Phi_a$. Write
\begin{equation}\label{eq:jgap}
       j(a,p,\omega;t)=I/N,\qquad
             z_*(a,p,\omega;t)=z(p,\omega,W_*;t).
\end{equation}
The definition includes the indices of the gap and
the square root on the chart. In evaluating counts
and marks use $t=\eta$. The following computation
explains why dropping the powers of the primes gives
a useful \emph{reference} cost while their retention
in \eqref{eq:jgap} matters for relative asymptotics.

\begin{lem}\label{lem:gapcost}
The system has a unique solution near the reference
specified below. On a single-gap chart the cost is
\begin{equation}\label{eq:choicegap}
 j(a,p,\omega;\eta)=j_1^0(a,p)
   -\eta\,\beta_2\e^{\gamma a}p^{\gamma-1/2}
                  b_{uv}\cos(\theta_0/2)+o(\eta),
\end{equation}
where $\theta_0=\theta$ in chart \textup{(a)} and
$ep\cos\theta_0=\chi$ in chart \textup{(b)}, with
the specified half-plane. In chart \textup{(c)}
\[
               j(a,p,y;\eta)=j_1^0(a,p)+o(\eta).
\]
The expansions include every fixed derivative in
$a,p,\omega$ on compact subsets of the charts.
The solution test belongs to family II of
Section~\ref{sec:local}.
\end{lem}

\begin{proof}
At $t=0$ first keep only the first harmonics.
Choose $Z=p\e^{\ii\vartheta}$ and use $T^0$,
$M^0$ for \eqref{eq:reference} in degree one.
Here $Z=z-U_2/R$ in the graph. In chart (a) take
$\vartheta=\theta$. In charts (b),(c) choose
$\vartheta$ such that with $W_*=M^0_{2:J}(a,Z)$
the second coordinate has its prescribed value.
This is possible locally by exact rotational
equivariance and the nonzero limiting angular
derivatives just checked. Convergence with derivatives
of the resulting angles follows by inversion.

These choices satisfy the tangency equation, too.
At fixed $Z$, $L=(Z/R+U_2/R^2,Z+U_2/R)$ and
\eqref{eq:tests} supplies the high coefficients
exactly. If varying $W$ also changes the angle, the
additional variation is $(dZ/R,dZ)$ with $dZ$ tangent
to $|Z|=p$. Its scalar product with the low test
is zero because $T_1^0+T_0^0/R$ in coefficient
notation is radial by conjugation and rotation.
Here $T_i^0=[x^i]T^0$ locally. Thus the reference
cost is precisely $j_1^0(a,p)$ in all three charts,
independent of $\omega$ at finite $D$.

Eliminate the high coefficients in \eqref{eq:graph}.
The limiting derivative in the low coefficients and
$W_*$ is again block triangular with the positive
low Hessian and minus the identity on the diagonal.
Indeed $D_W L=O(1/R)$ with the higher derivative
bounds of Section~\ref{sec:coordinates}. Use a ball
of radius $R^{-J-4}$ about the reference solution
in these reduced variables. Throughout this ball,
for $0\le t\le\eta$, the reconstructed polynomials
are within $R^{-J-2}$ of the reference family, by
bounded derivatives and $\eta=o(R^{-J-4})$. For the
full moments the residual at the reference is
$O(t+R^{C_1}D^{s-1})$ by \eqref{eq:harm}, and the
second derivatives are bounded by
Proposition~\ref{prop:local}. Contraction after applying
the inverse derivative at the reference gives a unique
solution there, within $O(t+R^{C_1}D^{s-1})$ of the
reference. Implicit differentiation gives this bound
with every fixed order of derivatives in the chart
parameters and depth, allowing different $C_1$. The
derivatives in $t$ itself are bounded. In particular
replacing the first harmonics by the full system at
$t=0$ costs $O(R^{C_1}D^{s-1})=o(\eta)$ with the
needed derivatives.

For the first variation in $t$, use the envelope
identity \eqref{eq:envelope}. In \eqref{eq:gapL} the
angular variation of $Z$ at fixed $p$ pairs to zero
with the radial reference, and $L_0$ has derivative
$O(1/R)$. Since the linear coefficient of the test
tends to $\beta_2\e^{\gamma a}p^{\gamma-1}\e^{\ii\theta_0}$,
the variation gives \eqref{eq:choicegap}. In chart (c)
the average in \eqref{eq:twogap} has zero explicit
first variation to within $O(1/R)$ at fixed $z,W$,
by the opposite signs in \eqref{eq:gap2}. Thus the
variation of $z$ at fixed $p,y,W$ is tangential to
the reference circle up to $O(1/R)$ and $u=0$ gives
no first-order slope term. This proves the other
expansion.
\end{proof}

\subsection{The three selections}

Put
\begin{equation}\label{eq:gapconstants}
        \beta_c=\beta_2 p_c^{\gamma-1},\qquad
           A_c=\beta_c p_c,\qquad G_c=\beta_c\sqrt{p_c}\, b.
\end{equation}
The notation $A_c$ agrees with Theorem~\ref{thm:window}.
The limiting feasible angles satisfy $e\cos\theta_0\ge0$.
We describe the selected charts, writing $j_*$
for the value of \eqref{eq:jgap} at
$a=0,p=p_c,t=\eta$ and at the indicated second
coordinate.
\begin{description}[style=nextline,leftmargin=1.4em]
\item[G. One distance, $e=1$.]
Use the maximizing pair of \eqref{eq:buv}, chart (a)
at $\theta=0$ and the positive square root there.
\item[E. One distance with $e=-1$, or two with $e=1$.]
Work in the upper half-plane with the principal square
root in chart (b) at $\chi=\chi_*$. For one distance
use the maximizing pair. For two use $u=0,v=-d$,
so $b_{uv}=-b$. Include the conjugate chart in the
count.
\item[L. Two distances, $e=-1$.]
Use chart (c) at $y=0$, with the argument continued
near $\pi$.
\end{description}

For one distance we must maximize $b_{uv}\cos(\theta_0/2)$
over the limiting angles with $-\pi\le\theta_0\le\pi$.
This gives G and the two endpoints $\pm\pi/2$ in E.
When two distances are needed, using either one as
a necessary condition gives the worse cost, with
correction $+\eta G_c|\cos(\theta_0/2)|$ at the
boundary in limiting angle coordinates. Thus the
candidates are the two imaginary directions for E
and the negative real direction for L. In this
two-distance case, near either endpoint for E
we have at fixed $z,W$
\[
 |Z_{0,d}|-|Z_{0,-d}|=
   2\eta b\sqrt{|z|}\cos(\arg z/2)+O(\eta/R+\eta^2)
\]
for the principal argument. Indeed \eqref{eq:gap2}
expands both quantities from the \emph{same} $Z_0$.
The $O(1/R)$ difference of $Z_0$ from $z$ only enters
the coefficient of $\eta$ in the subtraction. Thus
the other distance is strictly inside by a margin
of order $\eta$ when the required one fits. In L
it is essential to use both inequalities.

Here is a justification of the localization preceding
integration. First use the proof of Theorem~\ref{thm:rates}
to restrict to $a$ small, $|z|$ close to $p_c$ and
centres in \eqref{eq:herm}, with arbitrarily small
fixed margins. Distances strictly less or greater
at the limit have uniform gaps there, since the list
is finite. The remaining conditions are single-gap
tests or their intersection as just described, up
to arbitrarily small fixed power errors from Taylor
approximation. Cover the angles by chart (a), changing
signs of both labels across the cut. Since $W$ is
bounded the angle of $Z_{uv}$ differs from that of
$z$ by $o(1)$. At any chart point the corrected test
after Lemma~\ref{lem:graph} with $\lambda_0=1/R$
gives a cost per $N$ at least $j$ up to the negligible
approximation errors. The reference $j_1^0$ increases
in $a,p$ with derivatives bounded below. By
\eqref{eq:choicegap}, outside fixed neighbourhoods of
the selected angles and indices the loss in total
cost from $Nj_*$ is at least a positive multiple
of $N\eta$. This follows also by taking a subsequential
limit of candidates with cost within $o(N\eta)$
of the least value. It forces $a\to0,p\to p_c$ and
equality in the angular comparison. Apply \eqref{eq:grid}
since $R=o(N\eta)$. In particular a second realization
of a sufficient single distance at the same start is
negligible by uniqueness of the maximizing pair.
The next section will give mass at least
$\exp(-Nj_*-O(R))$ in the selected charts.

\section{Gaussian, exponential and Laplace laws}\label{sec:angles}

Write $K_c$ for the real Hessian of $\cF$ on affine
polynomials at the optimum with target $(0,p_c)$,
and set
\begin{equation}\label{eq:gapbase}
       C_{\rm base}=
          \frac{N^2p_c^2\exp(-Nj_*)}
          {(2\pi)^2\sqrt{\det K_c}\, A_c D\,\beta_c N}.
\end{equation}

\begin{thm}\label{thm:gap}
For $2\le m\le k$ in \eqref{eq:critical}, on the
torus and in height for
\begin{equation}\label{eq:height1}
                           L^s q/R\to\infty ,
\end{equation}
the extended frequency satisfies
\begin{equation}\label{eq:three}
 \rho_1\sim C_{\rm base}
   \begin{cases}
      p_c\sqrt{8\pi/(N\eta G_c)} &\text{in G},\\[2pt]
      4\sqrt2\,p_c/(N\eta G_c)  &\text{in E},\\[2pt]
      4\sqrt{p_c}/(b\beta_c N\eta) &\text{in L}.
   \end{cases}
\end{equation}
Use the chart coordinates at the start with $t=\eta$,
assigning marks arbitrarily on the negligible complement.
The variables
\[
       A_c D(\Re w-s),\qquad
              \beta_c N(p-p_c-\Delta),\qquad
 \Delta=\begin{cases}0&\text{in G and E},\\
                       \eta|y|&\text{in L}
         \end{cases}
\]
have independent standard exponential limits.
Independently of these we have
\begin{align}
 {\rm G}\qquad &\sqrt{N\eta G_c/4}\,\theta
                                      \law\Gau(0,1),\label{eq:g}\\
 {\rm E}\qquad &N\eta G_c(\chi-\chi_*)/(2\sqrt2\,p_c)
                                      \law\Exp(1),\label{eq:e}\\
 {\rm L}\qquad &\beta_c N\eta y
                               \law\tfrac12\e^{-|v|}\dd v.\label{eq:l}
\end{align}
In E the signs of the imaginary parts of $z$ are
asymptotically equidistributed independently of these
marks. The height condition here suffices for the
extended count alone.
\end{thm}

\begin{proof}
We compute the area with the equation at the starting
point imposed on the slope. This simplifies the
measurement at the finer height precision of
\eqref{eq:height1}.

\subsection*{A small residual at the start}

In the compact charts at $t=\eta$ put
\[
              A_u(w)=g'(w)-R\sqrt B\,V_u(z,W;\eta).
\]
Its zeros are precisely the zeros on this branch.
At $|A_u|\ll q$ on good cells,
\begin{equation}\label{eq:start}
    A_u'=-Dqz+O(Dq(\eta+R^{-1})),\qquad
                            A_u''=O(R^3 H).
\end{equation}
These are the estimates of
\cite[(12.5)]{PoulyBranch}, now on charts with $|z|$
bounded below. Indeed $g'=O(R\sqrt B)$, $z'=O(R\eta)$,
$U_i'=O(R)$, and $g''=H U_2-2Rg'-R^2 Bz$ with
$R^2 B=Dq$. Differentiating the slope term costs
$O(R\sqrt B(R\eta+1))$ by the derivative bounds
on $V_u$, and the next derivative follows by
$U_i''=O(R^2)$ and $z''=O(R^2)$. The bounds persist
within any fixed multiple of $1/D$ by first using
$|g''|\ll R^2 H$ there to keep $g'$ bounded on its
scale. The exact equation in $V$ has a simple root
in the chart, so the multiplicity at a zero is that
of $A_u$, here one.

Take $\tau\to0$ sufficiently slowly. Each start has
a local inverse image of $|A_u|\le\tau q$ of area
\[
                   (1+o(1))\pi\tau^2/(D^2|z|^2).
\]
Indeed the derivative varies by $o(Dq)$ on discs of
radius a fixed multiple of $\tau/D$, giving injectivity
by integration on segments and coverage by Rouch\'e.
Every point with this small residual lies within
$O(\tau/D)$ of a unique zero, by the same argument
on enlarged discs. Use the integral of
$D^2|z|^2\one_{\{|A_u|\le\tau q\}}/(\pi\tau^2)$
over measuring points with thresholds adjusted in
both directions, as in \cite[Section~20]{PoulyBranch}.
The changes of $a,U_i,z$ between measuring point and
start are $O(\tau/N)$, the last even $O(\tau\eta/N)$.
The test on the other root positions is computed
using the adjusted slope $V_u$ at the measuring data.
Thus the chart coordinates also change by $O(\tau/N)$,
including the quotient in \eqref{eq:twogap}.
The actual positions at the starting zero have
arbitrarily small power errors by
Section~\ref{sec:coordinates}. These estimates justify
shifts of $O(\tau/N)$ in the scaled data before
integration. In using the area, discs on overlapping
good cells agree by the normalization of $g$, and
an index without a good neighbourhood costs the
error of Section~\ref{sec:primes}.

\subsection*{Integrating in the charts}

At fixed $z,W$ the residual disc in $U_1$ has radius
$\tau/N$ since $A_u=H(U_1-z-\eta V_u)$. The area
of this disc, the factor $R^{-2}$ from $U_0=z/R$
and the inverse area weight above leave $|z|^2$.
The low displacement in the disc changes the total
exponent by $O(\tau)$ and the central Gaussian
argument by $O(\tau/\sqrt N)$ in the proof of
Lemma~\ref{lem:graph}. Applying that lemma with
\eqref{eq:lowgap}, the local density for the remaining
integration near the selected point is
\begin{equation}\label{eq:mainarea}
  (1+o(1))\frac{N^2 p_c^2}{(2\pi)^2\sqrt{\det K_c}}
    \exp(-Nj(a,p,\omega;\eta)) J_{\rm chart}
                         \dd\sigma\dd p\dd\omega .
\end{equation}
Here $\sigma=s+a/R$, and the displayed expression
also gives a bound up to a constant in a fixed
neighbourhood. For the Hessian use rotation of the
limiting affine optimum, which preserves its real
determinant. The limiting absolute real Jacobians
$J_{\rm chart}$ for returning to $z$ near the minima
in G, E and L are respectively
\[
                       p_c,\qquad 1,\qquad 2\sqrt{p_c}/b .
\]
These follow from polar area, the slope of
$ep\cos\theta$ at an imaginary direction and the
slope of $b\sqrt p\cos(\theta/2)$ at $\theta=\pi$.
The Jacobians tend to these limits uniformly on
bounded $W$ as the coordinates approach their minima.

The derivatives of $j$ in $a,p$ tend there to
$A_c,\beta_c$ respectively, by Lemma~\ref{lem:gapcost}.
For G, conjugation preserves the selected pair and
negates the angle. By uniqueness the first angular
derivative at zero is exactly zero even at finite $D$,
and the second derivative there is
$\eta(G_c/4+o(1))$ as $a\to0,p-p_c\to0$.
For E, in the upper half-plane
$\partial_\chi\theta_0=-e/(p\sin\theta_0)$.
In \eqref{eq:choicegap} the two choices
$(e,b_{uv})=(-1,b),(1,-b)$ give the same derivative
$\eta(G_c/(2\sqrt2\,p_c)+o(1))$ of $j$ in $\chi$
at the edge. The other half-plane is its conjugate.
For L, $\partial_y j=o(\eta)$ uniformly and the domain
starts at $p=p_c+\eta|y|$. Thus the first variation
in $p$ gives the cost $\beta_c\eta|y|$ to leading
order on that boundary.

Taylor expansion on the scales of the theorem and
these derivative bounds give integrable domination.
More precisely, on small fixed neighbourhoods the
loss in $Nj$ is bounded below by a fixed positive
multiple of the sum of the first two scaled variables
and the square of the angular one in G, the angular
variable in E, or its absolute value in L, with an
additive $-o(1)$ for displaced boundaries. To see this
in L integrate first the positive $p$ derivative, then
use the uniform bound on $\del_y j$ at $p_c$. These
bounds also apply in the other variables uniformly
on either side of the $O(\tau/N)$ margins. Integrating
depth and radial displacement contributes
$1/(A_c D\,\beta_c N)$, and integrating the remaining
variable with its Jacobian gives exactly the three
factors in \eqref{eq:three}, including the two
half-planes in E. This proves the torus equivalents
and laws, with $L^1$ convergence of the normalized
densities in the area calculation after the indicated
changes of variable. The density bounds show also
that $W-W_*=O_{\PP}(N^{-1/2})$ in these coordinates.

\subsection*{Precision of transfer}

Under \eqref{eq:height1}, $L/D\to\infty$. With $L_0$
and $\Delta_0$ as in Section~\ref{sec:compare}, choose
$\epsilon$ between fixed powers of $D$ with
\[
      M\epsilon\to\infty,\qquad
                (R+\Delta_0^J)\epsilon/q\to0 .
\]
This is possible by the height hypothesis, since
$L_0^s q=\alpha(L_0/D)^s$ dominates
$(1+\log(L_0/D))^J$, and the cap can be a sufficiently
large fixed power of $D$. Take $\tau$ to decrease so
slowly that the last small quantity is $o(\tau)$.
At distance $O(\epsilon)$ in $\cU$, $z$ changes by
$O(\epsilon/B)$ and $U_i$ by $O(\Delta_0^i\epsilon/H)$.
In particular $N$ times the changes in $z$ and all
chart coordinates are $o(\tau)$ by the bounded
derivatives, and the residual changes by $o(\tau q)$.
For the latter use $H(U_1-z-\eta V_u)$ and
$H/B=R$. Errors from the short approximation can
be taken smaller. For the comparison use the
corrected test after Lemma~\ref{lem:graph} with
$\lambda_0=1/R$ at the adjusted slope. The disc
in $U_1$ costs $O(\tau)$ in the test exponent,
so \eqref{eq:witness} holds with $W_0=Nj_*$, including
the smoothing neighbourhood. The operator norm is
$O(\Delta_0^J/q)$ by \eqref{eq:linear}.

Use \eqref{eq:relativecomp} on the two tests with
margins, enlarging or shrinking the residual disc by
a relative $o(1)$ and the chart boundaries by
$O(\tau/N)$. The continuous factor $|z|^2$ can be
replaced near the minima by $p_c^2+o(1)$, using
\eqref{eq:gap2}, with bounded upper estimates on
the rest. The absolute errors are negligible by
the polynomial prefactors in \eqref{eq:three}.
The preceding dominations give the same integrals
in both directions, also on continuity sets of the
limiting marks. This transfers the assertions to
height.
\end{proof}

\section{The phase at the starting zero}\label{sec:circle}

In G the angle of the gap is approximately normal
on a shrinking scale. The phase of the value itself
depends on a growing multiple of this angle, so weak
convergence in \eqref{eq:g} alone does not determine it.

\begin{thm}\label{thm:circle}
For an extended start under Theorem~\ref{thm:gap}
let $\Omega=F(w)/|F(w)|$.
\begin{itemize}
\item In G, for fixed $1/2<s<3/5$ the phase converges
to the uniform law on the unit circle, independently
in the limit of the marks of Theorem~\ref{thm:gap}.
For fixed $3/5\le s<1$ it tends to one in probability.
\item In E use $z_*^+=z_*(0,p_c,\chi_*;\eta)$
in the upper half-plane. For every continuous
function $f$ on the circle,
\[
    \EE f(\Omega)=
       \tfrac12\sum_{\pm}f(\exp(\pm\ii B\Im z_*^+))+o(1)
\]
under the law of the chosen start. The two points
can move with $D$.
\item In L the phase tends to one in probability for
every fixed $s$.
\end{itemize}
In G on the torus and for zeta with $U=Y$ under
\eqref{eq:height1}, let $c\to c_0>0$ and
\begin{equation}\label{eq:phasepath}
    s=s_D=\frac35-\frac{8\log R}{5R}
                       +\frac{t+o(1)}R
\end{equation}
with $t$ fixed. Put $p_0=(d/c_0)^2$ and
$G_0=G_{c_0}$ evaluated at $s=3/5$. Then jointly
\begin{equation}\label{eq:wrapped}
 \left(\sqrt{N\eta G_c/4}\,\theta,\Omega\right)
      \law\left(Z,\exp\!\left(\ii
          \frac{2\alpha^{5/4}p_0}{\sqrt{G_0}}\e^{-5t/4}Z\right)\right),
             \qquad Z\sim\Gau(0,1).
\end{equation}
Here the left edge of the strip and the threshold
are both set using $s_D$.
\end{thm}

\begin{proof}
At the parameter values of the chart replace $z$
by $z_*$ in \eqref{eq:jgap}. In the logarithm the
error is $O_{\PP}(B/(R\sqrt N))=o_{\PP}(1)$ by
the free-coordinate bound and Section~\ref{sec:coordinates}.
The variation from depth and radius at their limiting
scales is $O_{\PP}(B/N)$ since $\eta |y|=O_{\PP}(1/N)$
in L. In E and L the other variable gives
$O_{\PP}(B/(N\eta))=o_{\PP}(1)$ for $s>1/2$.
In L conjugation interchanges the two Hermite
contacts for the square root continued through $\pi$.
It negates $y$, so at $y=0$ uniqueness of the system
makes $z_*$ real. In E the two centres are conjugate
and have equal limiting weights. This proves the
claims in E and L on the torus.

In G, $z_*(0,p_c,0;\eta)$ is real by conjugation.
Since at the limit the chart inverse gives
$z=p_c\e^{\ii\theta}$, we have
$\del_\theta\Im z_*(0,p_c,0;\eta)=p_c+o(1)$.
Writing $X=\sqrt{N\eta G_c/4}\,\theta$ we obtain
\begin{align}
  \Im g(w)&=a_D X+o_{\PP}(1),\notag\\
  a_D&=\frac{2B\,\del_\theta\Im z_*(0,p_c,0;\eta)}
                        {\sqrt{N\eta G_c}}
       =(1+o(1))\frac{2\alpha^{5/4}p_c}{\sqrt{G_c}}
                           D^{(3-5s)/4}R^{-2}.           \label{eq:angleD}
\end{align}
The quadratic error is $O_{\PP}(B/(N\eta))$.
The exact coefficient in the middle expression
is used in the phase, even when it diverges. The
change in the scaled angular mark from the measurement
to the start is $O(\tau\sqrt{N\eta}/N)$, negligible
also after multiplication by $a_D$.

On the torus the normalized area integrals in the
proof of Theorem~\ref{thm:gap} converge in $L^1$
in the scaled chart variables. Thus we may test
the densities against bounded functions times
$\exp(\ii l a_D X)$ for each integer $l$. For the
Gaussian variable alone this integral is
$\exp(-l^2a_D^2/2)$. With bounded continuous functions
of all the limiting marks as additional factors it
still tends to zero for $l\ne0$ and $a_D\to\infty$,
by the Riemann--Lebesgue lemma. Approximation by
trigonometric polynomials proves joint convergence
and independence in that case. If $a_D\to0$ use
tightness. Under \eqref{eq:phasepath} the right side
of \eqref{eq:angleD} tends to the coefficient in
\eqref{eq:wrapped}, giving the stated joint law.

In height the restrictions on the free coordinates
used above transfer with the tests by
Section~\ref{sec:angles}, since the perturbations
there are $o(1/\sqrt N)$ also in $W,W_*$. For a
uniform limiting phase we compare on fixed arcs with
arbitrarily small boundary margins, jointly with
continuity sets of the marks. In the actual logarithm
the smoothing costs $O(\epsilon)$ and the change to
the zero costs $O(\tau\eta B/N)$. Both tend to zero.
The upper and lower comparisons give the desired
uniform phase in height. In the other cases the
concentration estimates or the bounded coefficient
in \eqref{eq:angleD} suffice directly. In particular
no density for a discrete count in height is needed.

For \eqref{eq:phasepath} all inputs on the torus
are uniform with $s$ in a compact neighbourhood
of $3/5$, by the power margins in the tails and the
compact parameter estimates above. For zeta on the
dyadic interval take the fixed left margin for the
mean square approximation of Lemma~\ref{lem:cells}
strictly to the left of this neighbourhood and still
to the right of $1/2$. The power savings and the
bounds for the short prime sums then have fixed
margins as well. The remaining smoothing choices
use only \eqref{eq:height1}. This gives the asserted
uniformity for the moving edge.
\end{proof}

\section{Several phases at one integer threshold}\label{sec:integers}

In E, the two phases in Theorem~\ref{thm:circle}
can move with the threshold. Consider two orders
of differentiation, say 2 and 4, and require a single
neighbour in each problem. Take $e=-1$ and use radii
giving the same leading cost for the extended class.
How long an interval of integer thresholds is needed
to make the two phases independent? Both turn at
nearly the same speed. Even the first correction to
their common motion vanishes. We shall find the
scale $\sqrt{V\log V}$ for thresholds near $V$.

\subsection{The experiment}

Fix $s,\alpha$ and initially also $m\ge2$. Take any
nonempty finite set of distinct orders $k\ge m$.
For each choose the sign of E, namely $e=1$ if $k,m$
are both odd and $e=-1$ otherwise. Fix $p>0$ and
use
\begin{equation}\label{eq:equalcost}
 c=d_{k,m}/\sqrt p,\qquad
 \alpha\e^{\delta R}=T R^{m+1},\qquad B=T R^{m-1},
                 \qquad\delta=1-s .
\end{equation}
Take the large solution for $R$. Thus the extended
rate per $N$ is $C_2 p^{1/\delta}$ in all the problems.
Let $(u_k,v_k)$ be the selected Hermite pair for the
upper half-plane in E. Write
\[
   \cI=\{k:v_k=-u_k\},\qquad
     y_k(T)=B\Im z_*^+,\qquad \theta_k(T)=y_k(T)\pmod{2\pi}.
\]
The functions $y_k$ are defined for large real $T$.

Take integers $1\le M\le V$ and choose $T$ uniformly
from $V,\ldots,V+M-1$, with $V\to\infty$.
Put $X=(T-V)/M$. Given $T$, choose an extended start
independently for each $k$, using the normalized
counting laws. In height require the hypotheses
of Theorem~\ref{thm:gap} uniformly on the interval of
thresholds. The choice of $T$ is made before sampling
indices, so thresholds are not weighted by the counts.
This is a question about a shared parameter, with
no assertion of decorrelation of counts along one
vertical line.

For each start put $\varsigma_k=\sgn\Im g(w)$, assigning
either sign at zero. The phase with the upper half-plane
chosen is $\Omega^{\varsigma_k}$. By the proof of
Theorem~\ref{thm:circle} it is
$\exp(\ii y_k(T))+o_{\PP}(1)$, uniformly for these
thresholds. The signs are asymptotically independent
fair signs, also independent in the limit of $X$ and
the central angles, by the two conjugate charts of
Theorem~\ref{thm:gap}. Thus laws below for the central
angles give the same laws for the oriented phases under
exponentiation. For the original phases reflect each
angle independently with probability $1/2$.

Put $L_V=\log V$ and define two lengths
\begin{equation}\label{eq:twolengths}
             M_0=\sqrt V\,L_V^{(2-m)/2},\qquad
             M_1=M_0\sqrt{L_V}.
\end{equation}

\begin{thm}\label{thm:integers}
Take $M_*=M_1$ if $|\cI|\ge2$ and $M_*=M_0$ otherwise.
When $M/M_*\to\infty$ the angles $\theta_k(T)$
become jointly independent and uniform, independently
also of $X$, which tends to the uniform law on $[0,1]$.
In particular the original phases are asymptotically
independent and uniform. The order of $M_*$ is sharp
for the central angles uniformly in the origin $V$.
For any choice $M=o(M_*)$ there are origins tending
to infinity along which at least one nonconstant
character has mean of modulus tending to one.
\end{thm}

We will give the laws also at $M\asymp M_*$. For
$m=2$ the set $\cI$ consists of the even orders.
Indeed the least gap is between the central two roots
for even $k$, and between zero and either closest root
for odd $k$. The Sturm comparison in
Lemma~\ref{lem:both} also compares the central gap
for even $k$ with the next one. The potential at
$-x+t$ is strictly larger than at $x+t$ for $t>0$,
where $x$ is the smallest positive root. In the
even case $u_k=-x$. Thus for orders 2 and 4 the
larger length in \eqref{eq:twolengths} is needed.

Compare \cite[Theorem~5.1 and Section~18]{PoulyBranch}
for averaging a moving phase at a single derivative
zero without a distance constraint. In our problem
we will need both the common part of the motion
and the splitting of that motion by the constraint.

\subsection{Extracting the different speeds}

Write $O_2(R^{-j})$ for an error whose derivatives
in $R$ of orders $a=0,1,2$ are $O(R^{-j-a})$.
In this calculation $T=\alpha\e^{\delta R}/R^{m+1}$.

\begin{lem}\label{lem:velocities}
There is a function $\cV_m(R)=p+O_2(R^{-1})$ common
to all the orders, such that with $u=u_k$, $v=v_k$,
\begin{align}
 y_k(T)=B\cV_m(R)+\sqrt B
  \begin{cases}
 -\dfrac23(u+v)\sqrt{p/2}+O_2(R^{-1}) & (v\ne-u),\\[4pt]
 -\dfrac{2u}{\delta R}\sqrt{p/2}+O_2(R^{-2}) & (v=-u).
  \end{cases}                                         \label{eq:velocity}
\end{align}
\end{lem}

\begin{proof}
Use chart (b) at $a=0$, $\chi=\chi_*=R^{1-m}$.
At $t=0$ keep only first harmonics. Put $Z=p$ for
the moment, and let $w_i$ be coordinate $i$ of
$M^0(0,p)$ in degree one, so $w_i$ is real.
In the notation of Section~\ref{sec:inclined}, rotating
$Z$ rotates all the means and $z=Z+W_2/R$. Hence
the upper imaginary part at the reference point is
exactly
\[
             \cV_m(R)=\sqrt{(p+w_2/R)^2-R^{2-2m}},
\]
independent of the sign. The imaginary part in the
full problem has the form
\begin{equation}\label{eq:edgevelocity}
 \Im z_*^+=\cV_m(R)+\eta L_{uv}(R)+O(R^{C_1}D^{s-1}),
\end{equation}
where $L_{uv}$ is the derivative in $t$ at zero
for first harmonics and $\eta=B^{-1/2}$.
We justify the differentiability estimates before
computing this derivative.

\subsection*{Changing the prime scale}

The error in \eqref{eq:edgevelocity} has the same
bound, with a possible increase in $C_1$, through
two $R$ derivatives. Both $\cV_m$ and $L_{uv}$ have
expansions to each fixed order in $1/R$ with the
corresponding $O_2$ remainder. Here are details
since a relative estimate of a rapidly growing phase
would not suffice.

At a fixed prime we have $\partial_R x_l=1$
in \eqref{eq:prime}. The derivative of the prefactor
$1/N$ in the moment is $(1/R-1)/N$.
We are at depth zero. In the large positive tail,
two extra differentiations of the local data divided
by the fixed normalizer still cost only powers of
$1+x$, using $1-x/R\ge1/2$ for $x\le R/2$ and
$R\le2x$ beyond. The higher harmonics still have the
additional decay $p'^{-(l-1)s}$ at prime $p'$.
In the negative tail the quadratic bound persists.
Consequently the convergence bounds and the harmonic
comparison \eqref{eq:harm} in Section~\ref{sec:local}
apply with the additional derivatives, including on
the small ball of inversion in Section~\ref{sec:inclined}.
Implicit differentiation of that system and Taylor's
formula in $t$ now give the error assertion, since
$\eta^2=R^2D^{s-1}/\alpha$ and its first two derivatives
have the same bound.

For the first-harmonic reference moment and its
coefficient derivatives, work on
$P=(1-x/R)Q$ with affine $Q$ near the limiting
optimizer. Insert the smooth cutoff of \eqref{eq:Feps}.
Removing the tails and applying the prime number
theorem as in Section~\ref{sec:variation} costs
$O_A(R^{-A})$ for every fixed $A$, also for the
twice differentiated sums. Indeed one can use
$|x|\le C_A\log R$ and partial summation there
with the differentiated integrands, taking these
derivatives at fixed prime before changing variables
in the prime integral. The integrals in $x$ are
smooth in $1/R$ through zero by the same domination
as in Section~\ref{sec:variation}, with $1-x/R$
bounded below on the support. This works also for
any fixed coefficient derivatives including high
directions evaluated at the given $P$. We only need
the reference on this affine family. Invert the two
low mean equations and evaluate the remaining derivatives
there. The solution at $t=0$ and its first variation
use just these means and derivatives, the chart maps
smooth in $1/R,t$ and the uniformly invertible reduced
Jacobian. This proves the expansion assertions.

\subsection*{The extra cancellation for an opposite pair}

A dot now means differentiation in $t$ at zero at
the first-harmonic solution. Put $Z_0=z-W_2/R$,
$C'=2z-3W_2/R+W_3/R^2$ at that point. The explicit
derivative at fixed $z,W$ is, by the intermediate
expansion of Section~\ref{sec:coordinates},
\[
       Z_{uv,t}=2u\sqrt{Z_0}-
                    \frac{(2u-v)C'}{3\sqrt{Z_0}} .
\]
The full derivative of $|Z_{uv}|=p$ therefore gives
\begin{equation}\label{eq:velradial}
  0=\Re\left(\frac{\overline{Z_0}}p
           \big(\ii L_{uv}-\dot W_2/R+Z_{uv,t}\big)\right)
\end{equation}
since the real part of $z$ is fixed. With $Z_0\to\ii p$
we get $L_{uv}\to-2(u+v)\sqrt{p/2}/3$.

For $v=-u$ we have the exact expression
\[
              Z_{uv,t}=\frac u{\sqrt{Z_0}}
                                   (W_2/R-W_3/R^2).
\]
In the limiting degree one problem the free mean
of order two at low target $(0,z)$ is
$z\,b_2(|z|)$ with $b_2(p)=b_2(1)-2\log p/\delta$.
Indeed translating the polynomial as at \eqref{eq:dual}
by $l=(\log p)/\delta$ changes the first three moments
from $0,1,b_2(1)$ to $0,p,p(b_2(1)-2l)$.
Then use rotation. Tangency in the limit sets all
high coefficients to zero even after differentiation
in $t$, because the free variables enter with factors
$R^{1-i}$ for $i\ge2$. As $L_{uv}\to0$, the limiting
variation of the low target in \eqref{eq:lowgap}
is $(0,u\sqrt{\ii p})$. Differentiating $z\,b_2(|z|)$
in this direction gives
\[
 \Im\dot W_2\ \longrightarrow\
        u\sqrt{p/2}\,(b_2(p)-2/\delta),\qquad
 R\Im Z_{uv,t}\ \longrightarrow\ u\sqrt{p/2}\,b_2(p).
\]
The unspecified moment cancels in \eqref{eq:velradial},
so $RL_{uv}\to-2u\sqrt{p/2}/\delta$. Since
$R^{C_1}D^{s-1}/\eta$ decays faster than all inverse
powers of $R$, \eqref{eq:edgevelocity} gives
\eqref{eq:velocity} with the stated errors.
\end{proof}

\section{Two obstructions to uniform phases}\label{sec:resonance}

Let $\T$ here denote $\R/(2\pi\Z)$. Write $[x]_{2\pi}$
for the representative in $[-\pi,\pi)$. The distinction
between the two scales in \eqref{eq:twolengths} can be
read off from a character $\exp(\ii f(T))$, where
$f(T)=\sum_k n_k y_k(T)$, $n_k\in\Z$ not all zero.

\subsection{The speed of a character}

Let $S=\sum_k n_k$ and set
\[
     A=\frac{(m-1)p}{\delta^{m-1}},\qquad
     \upsilon_k=-u_k\sqrt{p/2}\,\delta^{-(m-1)/2}
                               \quad(k\in\cI).
\]
We have the following estimates at $V$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $S\ne0$ then $f''(V)\sim AS/M_0^2$.
\item If $S=0$ and the support of $n$ meets the
complement of $\cI$, then $|f'(V)|\asymp\sqrt{L_V}/M_0$.
\item If $S=0$ and the support lies in $\cI$, then
$M_1 f'(V)\to\sum_k n_k \upsilon_k\ne0$.
\end{enumerate}
In the last two cases $f'$ is eventually monotone.
All estimates apply throughout $[V,2V]$ with lengths
at the current argument.

Indeed put $L'=\log T$ for this calculation. By
\eqref{eq:equalcost}, with derivatives in $L'$,
\[
 R=\frac{L'+(m+1)\log L'+O(1)}\delta,\qquad
 R_{L'}=\frac1\delta+O(1/L'),\qquad R_{L'L'}=O(1/(L')^2).
\]
The common term in \eqref{eq:velocity} is
$T R^{m-1}\cV_m(R)$. Use
$(T P(\log T))''=(P'+P'')/T$ for (i).
When $S=0$ this common term disappears exactly.
In either group of orders the coefficients of the
leading correction have a common nonzero factor
times rational linear combinations of positive Hermite
roots of distinct orders. Within each order the
combination is nontrivial by the group definition.
By \cite[Theorem~19.1]{PoulyBranch} a nonempty
group on the support gives a nonzero sum.
Thus $f=\sqrt T P(\log T)$ with
$P(L')\sim c_0 (L')^a$, $c_0\ne0$, $a=(m-1)/2$
in (ii) and $a=(m-3)/2$ in (iii). The derivative
estimates in Lemma~\ref{lem:velocities} give
$P',P''=o(P)$. Consequently
\begin{equation}\label{eq:derchar}
  f'(T)\sim P(\log T)/(2\sqrt T),\qquad
  f''(T)\sim-P(\log T)/(4T^{3/2}),
\end{equation}
giving the other claims.

\subsection{Averaging longer intervals}

We recall the elementary exponential sum bounds in
the needed normalization. On any interval where $f'$
is monotone and stays in
$[2j\pi+\rho,2(j+1)\pi-\rho]$ for fixed integer $j$,
$0<\rho\le1$, the sum of $\e^{\ii f(n)}$ is $O(1/\rho)$.
Indeed consecutive differences lie in this interval
and are monotone. Sum by parts using the differences
of the exponentials and the factor $1/(\e^{\ii x}-1)$,
whose supremum and total variation here are $O(1/\rho)$.

If $|f''|\asymp\Lambda=o(1)$, the usual second
derivative bound on an interval of length at most $M$
is $O(M\sqrt\Lambda+1/\sqrt\Lambda)$.
Remove the unit intervals meeting a point with $f'$
within $\sqrt\Lambda$ of $2\pi\Z$. There are
$O(1+M\Lambda)$ such runs, each of length
$O(1/\sqrt\Lambda)$. Sum on the remaining runs by
the first bound with $\rho=\sqrt\Lambda$.

Apply the second bound in (i) and the first in
(ii),(iii). In (iii) there must be at least two
orders in $\cI$. Thus $M/M_*\to\infty$ gives $o(M)$
for every nonconstant character, even when summed
only over a subinterval. Approximate continuous
functions of the angles by trigonometric polynomials
and test $X$ on intervals. This proves the convergence
in Theorem~\ref{thm:integers}.

\subsection{When the phases turn together}

Suppose $|\cI|\ge2$ and $M/M_1\to\lambda\in(0,\infty)$.
Along any subsequence with $\theta_k(V)\to\varphi_k$
in $\T$ for $k\in\cI$, the joint limit consists of
independent uniform angles outside $\cI$, and
\begin{equation}\label{eq:linked}
               \varphi_k+U+\lambda \upsilon_k X\pmod{2\pi}
                               \qquad (k\in\cI)
\end{equation}
inside, with $U$ uniform on $\T$ and $X$ uniform on
$[0,1]$, independently of each other and of the
angles outside. We use $X$ also for its limit.
Indeed (i) and (ii) still give $o(M)$, while in (iii)
\[
       f(T)-f(V)=\lambda X\sum_k n_k\upsilon_k+o(1)
\]
uniformly, giving exactly these characters by Riemann
summation. In particular for two distinct $i,j\in\cI$
the modulus of the mean of
$\exp(\ii(\theta_i-\theta_j))$ tends to
\[
       \left|\frac{\sin(\lambda(\upsilon_i-\upsilon_j)/2)}
                          {\lambda(\upsilon_i-\upsilon_j)/2}\right|.
\]
Individual coefficients can therefore vanish at
particular positive $\lambda$. The joint law with $X$
still has the constraint \eqref{eq:linked}.
For $M=o(M_1)$ the same modulus tends to one by (iii)
alone. The common speed is immaterial to this obstruction.

\subsection{When integer sampling preserves a character}

Suppose $|\cI|\le1$ and $M/M_0\to\lambda\in(0,\infty)$.
Pass to a subsequence on which, simultaneously for
all integer vectors $n$,
\begin{equation}\label{eq:resonant}
     n\cdot\theta(V),\qquad M[n\cdot y'(V)]_{2\pi}
\end{equation}
converge in the circle and extended real line
respectively. Here $\theta$ and $y$ denote the lists
of angles and their real lifts. The vectors with finite
second limit form a subgroup. By (ii) no nonzero vector
in it has sum zero. Thus the sum maps it injectively
to $\Z$ and it is either zero or cyclic.

If the subgroup is zero the limit is again independent
uniform angles independent of $X$. Otherwise take its
generator $n$ with $S>0$ and write $\varphi,\gamma_0$
for its two limits in \eqref{eq:resonant}. Given
$X=x$, the limit is uniform on
\begin{equation}\label{eq:resonance}
      n\cdot\theta=\varphi+\gamma_0x+
                         \lambda^2 AS x^2/2\pmod{2\pi}.
\end{equation}
This means translated Haar probability on the kernel,
giving equal weights to all components if $n$ is not
primitive.

To prove both assertions, (ii) again eliminates
nonconstant characters of sum zero. In (i) the
asymptotic for $f''$ holds uniformly with the same main
term for $V\le T\le V+M$ since $M=o(V)$. Thus for
$0\le j<M$ we have modulo $2\pi$
\[
  f(V+j)= f(V)+j[f'(V)]_{2\pi}
                           +(j/M)^2\lambda^2 AS/2+o(1).
\]
If $M|[f'(V)]_{2\pi}|\to\infty$ the geometric sum
and partial summation with the quadratic weight give
$o(M)$ on every subinterval. Otherwise Riemann sums
give the stated law for this character. The characters
trivial on the kernel are precisely the integer
multiples of its defining vector, as follows for example
by an integral change of basis. This proves
\eqref{eq:resonance}.

There are resonant origins. For a single coordinate
$y_k'(T)$ increases eventually to infinity by (i)
and \eqref{eq:velocity}. Choose a real point where
it equals $2j\pi$ and round the point to the nearest
integer $V$. The derivative changes by $O(M_0^{-2})$.
Along these origins and $M=o(M_0)$ the corresponding
phase stays within $o(1)$ of a single point by Taylor's
formula. This proves the remaining sharpness claim of
Theorem~\ref{thm:integers}.

\subsection{Different numbers of neighbours}

For completeness, the length sufficient in the opening
example works simultaneously for every fixed finite list
of distinct pairs $(k,m)$ with $2\le m\le k$. Allow
a different $p=p_m>0$ for each $m$, still common at
that $m$, and keep $T,s,\alpha$ common. Each $m$
has its own $R=R_m$ in \eqref{eq:equalcost}. Under
$M/\sqrt{V\log V}\to\infty$ all central angles again
become independent uniform angles, independently of $X$.

Indeed if the sum of the character indices is nonzero
at any one $m$, the largest such $m$ supplies (i),
and the second derivative bound suffices. Otherwise
the common terms cancel at each $m$. After division
by $\sqrt T$, each nonempty group on the support
contributes
\[
                 R_m^a(C+O_2(1/R_m)),\qquad C\ne0,
\]
by the independence used in (ii),(iii). Take the
largest remaining $a$. There are at most two terms at
this power, one at $m$ and the other at $m+2$.
Unless the leading terms cancel, $P(L')$, the sum
after division, is asymptotic to a nonzero constant
times $(L')^a$. In case of cancellation $a\ge1/2$.
If terms of power $a-1/2$ have nonzero leading sum,
they now dominate. Otherwise
\[
        R_{m+2}-R_m=(2\log L'+O(1))/\delta
\]
makes $P(L')$ asymptotic to a nonzero constant times
$(L')^{a-1}\log L'$. Indeed the cancelled terms of
power $a-1/2$ leave $O((L')^{a-3/2}\log L')$.
In all cases $P',P''=o(P)$, even by the separate
bounds $O((L')^{a-1})$ for the derivatives when
there is cancellation. Thus \eqref{eq:derchar} holds
and $|P(L')|\gg (L')^{-1/2}$. Apply the first derivative
bound. This proves the assertion for different $m$.

\section{From collision to inverse logarithmic distances}\label{sec:horizons}

The competing rates were compared with the prime
scale $D$ set by $T=B_m$. For a larger radius the
extended rate can become small on this scale. We
now allow $T$ and $h$ to vary separately and change
the prime scale to keep the least rate of order one.

For $j=r,m$ let $D_j$ be the large solution of
$T=\alpha D_j^{1-s}/(\log D_j)^{j+1}$, $T\to\infty$.
We have $D_r<D_m$ and $\log D_r\sim\log D_m$.
For $h>0$ set
\begin{equation}\label{eq:Dh}
    D_h=\left(\frac{(d/h)^{r+1}}{\alpha}\right)^\gamma,
              \qquad D=\max(D_r,\min(D_m,D_h)).
\end{equation}
Use \eqref{eq:units} at this $D$, $c=h/\ell_r$,
$b_0=Rh$ and
\begin{equation}\label{eq:Wr}
  W_r^*(b_0)=\frac1{r!}\int_0^\infty t(t+b_0)^{r-1}
                    \e^{-t}\dd t
            =\sum_{i=0}^{r-1}\frac{r-i}{r}\frac{b_0^i}{i!}.
\end{equation}

\begin{thm}\label{thm:allrates}
For any fixed $C>0$, uniformly on
$D^{-C}\le h\le C/R$, on the torus and in height
under \eqref{eq:wide} with $\kappa,K_0$ chosen also
for $C$, we have
\begin{equation}\label{eq:allrates}
 -\frac{\log\rho}N=\min\left\{
    C_{m+1}\left(\frac{T}{B_m}\right)^\gamma,\ %
    C_{r+1}\left(\max\left\{\frac{T}{B_r W_r^*(b_0)},
                    \left(\frac dc\right)^{r+1}\right\}\right)^\gamma
                       \right\}+o(1).
\end{equation}
If the second cost is at most the first up to $o(1)$,
the condition on $L^s H h^m$ is unnecessary.

If $b_0\to b_1>0$, a sampled start satisfies
$R(\Re w-s)\cp0$ and, locally uniformly in $v$,
\begin{equation}\label{eq:macrolimit}
  \frac{g(w+v/R)}T\cp
       \frac{e\,\e^{-v}}{r! W_r^*(b_1)}
            \int_0^\infty \e^{-t}(v+t)(v+t+b_1)^{r-1}\dd t .
\end{equation}
For every sufficiently small fixed $\epsilon>0$ the
disc of radius $\epsilon/R$ about $w$ contains exactly
$k$ indices with probability tending to one.
For $r>1$ the corresponding disc about $w-b_1/R$
contains exactly $k(r-1)$ indices with probability
tending to one.
\end{thm}

\begin{proof}
Pass to subsequences so that $T/B_m,T/B_r,c,b_0$
have limits $v_0\in[1,\infty]$, $u_0\in[0,1]$,
$c_0\in[0,\infty]$, $b_1\in[0,C]$, respectively.
If $v_0<\infty$ then $u_0=0$. For $D=D_m$ we have
$c\le d$ and $T/B_m=1$, for $D_r<D<D_m$ we have
$c=d$, and for $D=D_r$ we have $c\ge d$ and $T/B_r=1$.
Thus the lesser cost is uniformly bounded above and
away from zero. Only rates up to a fixed margin
above this bound need to be retained.

If $c_0<\infty$ then $b_1=0$. Lemma~\ref{lem:two}
applies since $T\ge B_m$. A compressed start must
have limiting modulus at least $v_0$ in units $B_m$,
excluding this class on the good cells if $v_0=\infty$.
An extended start needs modulus at least
$\max(u_0,(d/c_0)^{r+1})$ in units $B_r$, excluding it
if $c_0=0$. The grid proof of Theorem~\ref{thm:rates}
thus gives the upper bound on frequency. For the lower
bound choose the class giving the smaller finite
limiting cost. In the extended case take a real $z$
of sign $e$ with modulus slightly above the required
bound and use exactly the strict-radius construction
of Section~\ref{sec:rates}. In the compressed case
take similarly $z$ of sign $e$ with modulus slightly
above $v_0$. Use the branch at this $z$ in the
coincident-root construction there. The bound
$h\ge D^{-C}$ permits taking $J$ sufficiently large
for the comparison on the shrinking circle even
if $c_0=0$, and \eqref{eq:small} still applies.
Only this construction uses the condition on
$L^s H h^m$. At a limiting tie we can take the
extended class. Let the fixed excess in modulus
decrease to zero.

\subsection*{A different limiting polynomial}

If $c_0=\infty$, eventually $D=D_r$ and $T=B_r$.
Set $G(v)=g(w+v/R)$. On the good cells the first
rescaling in the proof of Lemma~\ref{lem:two} gives
$G=O(B_r)$ on fixed discs, now using a circle of
radius larger than $C$ and the bound
\eqref{eq:control} on a larger disc. This is available
by the arbitrary fixed left margin in
Lemma~\ref{lem:cells}. Expanding $\e^v G$ through
degree $r$ has error $O(B_r/R)$. Thus on a subsequence
\begin{equation}\label{eq:macro}
     G/B_r\longrightarrow\e^{-v}Q(v),\qquad
     E_k(G)/B_r^k\longrightarrow\e^{-kv}(Q'(v)-Q(v))^k
\end{equation}
locally uniformly on the discs used, with
$\deg Q\le r$, $e\Re Q(0)\ge1$. The same coefficients
give convergence on any additional fixed disc by
taking the cell margins accordingly.

The polynomial $Q-Q'$ is nonzero. Its $k$th power
has at least $m$ roots in the closed disc of radius
$b_1$, including one at the origin, by Rouch\'e on
arbitrarily small enlargements. Thus all $r$ possible
roots of $Q-Q'$ are required, with multiplicity.
Write
\begin{equation}\label{eq:Qmacro}
  Q-Q'=\frac{Z}{r!}\,v\prod_{i=1}^{r-1}(v-\lambda_i),
           \qquad |\lambda_i|\le b_1,\qquad Z=\lim U_r .
\end{equation}
Since $Q(v)=\int_0^\infty\e^{-t}(Q-Q')(v+t)\dd t$,
we have $1\le |Q(0)|\le |Z| W_r^*(b_1)$.
For $i<r$, $U_i\to0$ by the bounded derivatives of
$\e^vG/B_r$. In particular \eqref{eq:bounds} confines
$a=R(\Re w-s)$ to a compact interval by the lower
bound on $|Z|$. The degree $r$ grid argument gives
the claimed upper bound on frequency.

For $b_1>0$ choose all the $\lambda_i$ close to
$-b_1$ and strictly inside the disc, taking
$Z$ real of sign $e$ with modulus slightly greater
than $1/W_r^*(b_1)$. Choose the distances from $-b_1$
sufficiently small for $e\Re Q(0)>1$. At fixed small
$a>0$ impose the first $r+1$ derivatives, from order
zero, of $\e^v G(v)/B_r$ in mean equal to those of
$Q$ at zero. That is,
$U_i=R^{i-r}Q^{(i)}(0)$ in mean. These are the
degree $r$ mean equations tending to the target
$(0,\ldots,0,Z)$, soluble as in Section~\ref{sec:rates}.
In the ball of Lemma~\ref{lem:one} the convergence
\eqref{eq:macro} holds with this $Q$, using
\eqref{eq:control} for the remainder. There are
$k$ roots near the origin and all $kr$ roots near
the prescribed locations. By the strict margins
a start near the origin stays in the strip, meets
the level and reaches all the others. Let the depth
and excess margins tend to zero after taking the
limit. If $b_1=0$ but $c\to\infty$, instead use the
construction at scale $\ell_r$ with a fixed polynomial
in \eqref{eq:poly} scaled to $z=e(1+\epsilon)$.
Its $kr$ roots stay in a fixed disc in these units.
This gives the lower bounds and proves \eqref{eq:allrates}.

\subsection*{Recovering the geometry}

For $b_1>0$ equality in the estimate of $Q(0)$
requires $Z=e/W_r^*(b_1)$ and every
$\lambda_i=-b_1$. Indeed for $t>0$ the bound
$|t-\lambda_i|\le t+b_1$ is strict unless this
holds, and the level fixes the argument.
The limiting cost also forces $a=0$.
Compactness and the grid bound give a strictly
larger rate outside any neighbourhood of these
data. Inserting them in \eqref{eq:Qmacro} proves
\eqref{eq:macrolimit}, and the second convergence
in \eqref{eq:macro} gives the root counts.
\end{proof}

For $r>1$, the second group in
\eqref{eq:macrolimit} lies to the left of the strip
with probability tending to one. The limit does not
specify how many of its indices lie on the near side
of the circle of radius $h$. Already at the level
of the rate, imposing the strip condition also on
the neighbours would change the optimization.

\section{How the two means move}\label{sec:speed}

We now prove Theorem~\ref{thm:crossing}. All the
remaining comparisons concern the two continuous
optimizations at $\epsilon=0$. We must show that at
every possible zero one cost overtakes the other in
the same direction. We first eliminate the velocities
of all the roots in the smaller optimization, keeping
the squared distance in the resulting projection.
This distance will be especially useful in low degrees.

Recall $\xi=2s-1$, $\delta=1-s$. In any common
translation of the polynomials use $y$ for the
variable, $C$ for the common mass and $p_j$ for
the polynomial of degree $j$, with leading coefficient
$p_j^\natural$. Thus $\int\e^{-y}v\mu(v)\dd y=C$ for
$v=\e^{sy}|p_j(y)|$. Use $M_j,S_j$ in the coordinates
specified at each stage. Put
\begin{align*}
  T_j&=\EE_j (y-M_j)^2(1-q_0)
               =\delta V_j-2(j+s)-R_j,\qquad R_j=S_j-jM_j,\\
  \mathfrak L_j&=\xi^2(T_j+2\delta M_j),\qquad
  \mathfrak U_j=\mathfrak L_j-\xi^2(j+1)^2/\delta .
\end{align*}
The formula for $T_j$ is \eqref{eq:two}. The translation
changes $\mathfrak L_m$ and $\mathfrak U_r$ by the same
amount, so we may choose it to fit a comparison measure.

\begin{prop}\label{prop:speed}
For $1/2<s<1$ we have
\begin{equation}\label{eq:boundgamma}
  \xi^2\frac{d}{ds}(\delta\Gamma_{m,r})
         =\mathfrak L_m-(\mathfrak U_r-\cD_r),
\end{equation}
where
\begin{equation}\label{eq:monicres}
  \cD_r=\frac{\xi^2(p_r^\natural)^2}{C}
   \min_{\substack{Q\ {\rm monic}\\ \deg Q=r+1}}
       \int_\R \e^{\xi y}\mu'(\e^{sy}|p_r(y)|)Q(y)^2\dd y
\end{equation}
and $Q$ ranges over real polynomials.
\end{prop}

\begin{proof}
For this calculation we may choose a mass independent
of $s$, say one, in all degrees when differentiating
the \emph{difference} $M_r-M_0$ in \eqref{eq:G}.
This shifts all the means equally and leaves
$T_j,V_j,R_j$ unchanged. We continue to use $G_m$
as defined at its original mass.

Work first at fixed mass in degree $j$. Suppress
the subscript on expectations and put
$P=p_j$, $M=M_j$, $V=V_j$, $X=y-M$.
Write $l$ for the column of $l_i=1/(y-\lambda_i)$,
$h_0=\sum_i l_i$, $B=s+h_0$, $K=K(v)$. A dot denotes
a derivative in $s$, a prime a spatial derivative.
Use
\begin{equation}\label{eq:rels}
 \EE l_i=0,\quad \EE Xl_i=1,\quad
       \EE l_i l_b=\EE Xl_i l_b=0\qquad(i\ne b).
\end{equation}
The last two equalities follow by partial fractions.
The spatial logarithmic derivative of the density
is $-\delta+h_0+KB$, as in Lemma~\ref{lem:trial}.
Thus integration by parts against $l_i,X,Xl_i$ gives
\begin{equation}\label{eq:parts}
     \EE KBl=0,\qquad \EE KXB=-j-1,\qquad
                                  \EE KXB l=\delta\mathbf 1.
\end{equation}
For the first and third identities the $l_i^2$ terms
cancel with $-l_i'$ and the products with other indices
vanish by \eqref{eq:rels}.

\subsection*{Differentiation at fixed mass}

The integral of $\e^{-y}f_0(v)$ is $s$ times the mass.
Its derivative gives $1=M+\dot P_j/P_j$ for the
leading coefficient, by $\EE l_i=0$. Consequently
\[
      \del_s\log v=X+1+l^\ts b,\qquad b_i=-\dot\lambda_i .
\]
The parameter derivative of the log density is
$(1+K)\del_s\log v$. Set
\[
        \Sigma=\EE Kll^\ts,\qquad w=\mathbf1+\EE KXl .
\]
This Gram matrix is positive definite in degree
$j\ge1$ since the poles are distinct and $K>0$.
Differentiate $\EE l_i=0$. The diagonal term from
$\dot l_i=-b_i l_i^2$ cancels the term without $K$
involving $b_i$, and the other unweighted terms in
$b$ vanish. Hence
\[
              \Sigma b=-w-\EE Kl=-w+\Sigma\mathbf1/s
\]
by \eqref{eq:parts}. These differentiations can also
be made before dividing by $P$, since the density
vanishes quadratically at the roots, with a smooth
nonzero quotient. All tails with the fixed derivatives
are integrable by Section~\ref{sec:analytic}.
Taking the derivative of the mean gives
\begin{align}
  \dot M
     &=V+\EE K X^2+\EE KX+w^\ts b\notag\\
     &=V-1/s+\EE KX^2-w^\ts\Sigma^{-1}w,              \label{eq:Mdot}
\end{align}
using $\EE KXB=-j-1$. At degree zero omit the last
term. Then $B=s$ and $\EE KX^2=\delta V/s$ by spatial
integration, so $\dot M_0=(V_0-1)/s$.

\subsection*{The projection}

For $j\ge1$ take the scalar product in $L^2(K\dd W_j)$.
By \eqref{eq:parts} the vector of inner products of
$Z=X+XB/\delta$ with $l$ is exactly $w$. Thus
$w^\ts\Sigma^{-1}w$ is the squared norm of the projection
of $Z$ onto the span of the $l_i$. The function $B$ is
orthogonal to this span. Write $\Delta_j$ for the squared
distance to the larger span obtained by adjoining $B$.
By orthogonality we have
\[
 w^\ts\Sigma^{-1}w
     =\EE KZ^2-\frac{(\EE KZB)^2}{\EE KB^2}-\Delta_j.
\]
The larger span consists exactly of $Q/P$ with
$\deg Q\le j$, by partial fractions. We have
\[
  PZ=\frac{X(P+P')}{\delta},\qquad
  K\dd W_j=\frac{\e^{\xi y}\mu'(v)}{C}P(y)^2\dd y .
\]
Since $PZ$ has leading coefficient $p_j^\natural/\delta$
and degree $j+1$, it follows that
$\xi^2\delta^2\Delta_r=\cD_r$. The distance is invariant
under translations, either by the scalar product or
directly by changing variables in \eqref{eq:monicres}.

The remaining integrals are
\begin{align*}
 \EE K X^2 B&=\delta V-R_j,&
 \EE K X^2 B^2&=s\delta V-\xi R_j-j(j+1),\\
 \EE K B^2&=s\delta,&
 \EE K X B^2&=-\xi j-s .
\end{align*}
Integrate against $X^2,X^2B,B,XB$ respectively.
Here $\EE X^2 h_0=R_j$ and
$\EE X^2(h_0^2+h_0')=j(j-1)$ by the ordered products
of distinct poles. The corresponding expectations
with $h_0^2+h_0'$ times $1$ or $X$ vanish.
In particular $\EE KZB=-(sj+1)/\delta$.
Substituting in \eqref{eq:Mdot} yields
\[
     \delta^2\dot M_j= -\delta^2/s-T_j
             +j(j-1)-2s+\frac{(sj+1)^2}{s\delta}
                              +\delta^2\Delta_j.
\]

Finally, in our notation
\cite[(24.5)]{PoulyExtreme} reads
\[
      (\delta G_m)'=T_m+2s-1/s+2\delta(M_m-M_0)
                                      +\delta^2 V_0/s ,
\]
where the derivative on the left is in $s$.
Its right side is invariant under the common
translation. Add the derivative of
$-\delta r+\delta^2(M_r-M_0)$ using the fixed-mass
formulas just proved. The $V_0$ terms cancel. Since
\[
        r^2-1/s+(sr+1)^2/(s\delta)=(r+1)^2/\delta,
\]
multiplication by $\xi^2$ gives \eqref{eq:boundgamma}.
\end{proof}

\section{Choosing the same mass in both degrees}\label{sec:common}

We give bounds on the two sides of
\eqref{eq:boundgamma} which involve only elementary
functions. The choice of translation is important
for this purpose. Use the mass $C=\kappa/\xi$ with
$\kappa>0$, usually $\kappa=1/2$. Write $p=p_j$,
$v=\e^{sy}|p(y)|$ in degree $j$. For the rest of
the comparison put
\[
 a(v)=v\mu(v),\qquad h(v)=a(v)-f_0(v),\qquad
                 g(v)=a(v)-2h(v).
\]
The radius of a cluster no longer occurs. Alongside
the probability $\dd W_j=\e^{-y}a(v)\dd y/C$ use
\[
    \dd\nu_j=\e^{-y}h(v)\dd y/C,\qquad
      \dd W_{j,+}=\e^{-y}g(v)\dd y/\kappa.
\]
The first measure has mass $\delta$ and the second
is a probability since $\EE_j q_0=s$. They are
nonnegative by $1/2\le q_0\le1$.

\subsection{Two different ways to centre}

The first moment of $y-M_j$ under $\nu_j$ is $-j-s$
by \eqref{eq:one}, and the second is $T_j$. It follows
by completing the square that
\begin{equation}\label{eq:freesquare}
   \mathfrak U_j=\min_{\theta\in\R}
    \left\{\int(\xi y+\theta)^2\dd\nu_j-2\delta\xi\theta\right\},
\end{equation}
with minimizer $\xi((j+1)/\delta-M_j)$. An upper bound
only requires choosing a centre.

For a lower bound on $\mathfrak L_j$ use the mean
$M_{j,+}$ and variance $V_{j,+}$ under $W_{j,+}$.
From $(2q_0-1)\dd W_j=\xi\dd W_{j,+}$ and
\eqref{eq:one}--\eqref{eq:two} we get
\begin{align}
 M_{j,+}&=M_j+2(j+s)/\xi,\label{eq:plus1}\\
 \EE_{j,+}(y-M_j)^2
           &=V_j+2(2(j+s)+R_j)/\xi .                  \label{eq:plus2}
\end{align}
Substitute $V_j$ from the second identity and
$M_j$ from the first in the definition of $\mathfrak L_j$.
This gives
\begin{align}
  \mathfrak L_j&=-\xi S_j+\xi(j+2\delta\xi)M_{j,+}
                    +A_j+\delta\xi^2 V_{j,+},\label{eq:largeside}\\
  A_j&=2(j+s)\big(\delta-\xi(j+2-s)\big).\notag
\end{align}
The last term of \eqref{eq:largeside} can be dropped
in a lower bound. The cancellation of the quadratic
term in $g$ will give a useful lower bound for $M_{j,+}$.

\subsection{A half-line with a Laguerre comparison}

Put $w(v)=\mu(v)/v$ with $w(0)=1/2$. By
\cite[Section~25]{PoulyExtreme} we have
\begin{equation}\label{eq:Besscompare}
  w(v)\ge\frac1{2+v^2/4},\quad
  0\le w(z)-w(v)\le\frac{v^2-z^2}{16}\quad(0\le z\le v),
              \quad g(v)\le\frac{v^4}{32}.
\end{equation}
Indeed $1/w(v)=2+v^2I_2(v)/(vI_1(v))$ by the
series $I_i(v)=\sum_{l\ge0}(v/2)^{2l+i}/(l!(l+i)!)$.
The last quotient $I_2(v)/(vI_1(v))$ decreases from
$1/4$ by the coefficient ratios $1/(2l+4)$. Use also
the decrease of $w$ from Section~\ref{sec:analytic}.
Integrating $2z(w(z)-w(v))$ gives the bound on $g$.

Write $L_i(x)=\sum_{l=0}^i\binom il(-x)^l/l!$.
These polynomials are orthonormal on $[0,\infty)$
with measure $\e^{-x}\dd x$, and
\begin{equation}\label{eq:Lagmatrix}
        xL_i=-(i+1)L_{i+1}+(2i+1)L_i-i L_{i-1},
                     \qquad L_{-1}=0,
\end{equation}
by Rodrigues' formula. We use $\e^{-x/2}|L_i(x)|\le1$.
For example, for a standard real normal $Z$ compare
coefficients of $u^iz^i$ in
\[
 \EE \e^{\ii\sqrt x Z}\e^{uZ-u^2/2}\e^{zZ-z^2/2}
                =\exp(-x/2+\ii\sqrt x(u+z)+uz).
\]
On the right, multiplying the coefficient by $i!$
gives $\e^{-x/2}L_i(x)$. On the left its modulus is at
most the value at $x=0$ by the square of a real polynomial.

For $b\ge0$ expand
\[
        p(-x/\xi-b)=\sum_{i=0}^j c_i L_i(x),\qquad
        c_j=j!p_j^\natural/\xi^j .
\]
Let $U_b$ be the supremum of $\e^{\xi y/2}|p(y)|$
over $y\le-b$. By Cauchy's inequality and
\eqref{eq:Besscompare},
\begin{align}
 U_b^2/(j+1)&\le \e^{-\xi b}\sum_{i=0}^j c_i^2
       =\xi\int_{-\infty}^{-b}\e^{\xi y}p(y)^2\dd y
        \le\kappa(2+\e^{-b}U_b^2/4).                \label{eq:halfsup}
\end{align}
Indeed $v^2\le\e^{-b}U_b^2$ on this half-line and
$\int_\R\e^{\xi y}p(y)^2 w(v)\dd y=C$. Thus for
$u=(j+1)\kappa\e^{-b}/4<1$ we have there
\begin{equation}\label{eq:halfmass}
  U_b^2\le\frac{2(j+1)\kappa}{1-u},\qquad
  w(v)\ge\frac{1-u}{2},\qquad
   \sum_{i=0}^j c_i^2\le\frac{2\kappa\e^{\xi b}}{1-u}.
\end{equation}
Integrating $\e^{-y}g(v)/\kappa\le\e^yU_b^4/(32\kappa)$
on that half-line gives
\begin{equation}\label{eq:tailplus}
 \PP_{j,+}(y<-b)\le
      \frac{(j+1)^2\kappa\e^{-b}}{8(1-u)^2}.
\end{equation}
In particular for $\kappa=1/2$ put
\[
  D_j^\circ=1+\log^+\frac{(j+1)(j+3)}{16},
  \qquad a_j=1-D_j^\circ,\qquad \log^+ z=\max(0,\log z).
\]
Integrating \eqref{eq:tailplus} from $b=-a_j$ gives
\begin{equation}\label{eq:tailmean}
  \EE_{j,+}(a_j-y)_+
      \le\frac{(j+1)^2}{16(\e^{-a_j}-(j+1)/8)}
             \le1,\qquad M_{j,+}\ge-D_j^\circ .
\end{equation}

\subsection{A trial polynomial at a different origin}

At mass $C$, $p_j$ maximizes the leading coefficient
among real polynomials $p$ with $\cF(p)\le sC$ of
degree at most $j$. This follows from the positive
target and $\cF(p_j)=sC$. Thus for any $\kappa>0$,
\begin{equation}\label{eq:ctrial}
  j!p_j^\natural/\xi^j\ge
   C_j^-(\xi,\kappa)=(4\delta\kappa)^s4^{-\xi}
                            (\delta/s)^{j\xi}.
\end{equation}
To see this, try $cL_j(\xi(\lambda-y))$ with $c>0$.
On $y\le\lambda$ use $f_0(v)\le v^2/4$ and on the
rest $f_0(v)\le v$. The coefficients of $L_j(-x)$
are positive. The two bounds integrate to
\[
 \frac{c^2\e^{\xi\lambda}}{4\xi}
          +\frac{c\e^{-\delta\lambda}}{\delta}(s/\delta)^j .
\]
Choose $c\e^{s\lambda}=4(s/\delta)^j$ and
$c^2\e^{\xi\lambda}=4\delta\kappa$. The sum is $sC$
and $c=C_j^-(\xi,\kappa)$, as required.

\section{A right endpoint for the crossing}\label{sec:endpoint}

By \eqref{eq:G}--\eqref{eq:MD},
\begin{equation}\label{eq:righttest}
 \Gamma_{m,r}\ge G_m-\frac r\xi-
    \delta\left(2+\frac1\delta+\frac4{3s}
                          +\frac{3(r-1)}4+\frac{\xi}{\delta}\right).
\end{equation}
After multiplication by $\delta$ the first term is
strictly increasing. The total amount subtracted is
decreasing, grouping $\delta(1+\xi)=(1-\xi^2)/2$.
It therefore suffices to test one point. At $\xi=1/4$
we need
\begin{equation}\label{eq:testquarter}
       \xi G_m> r+\frac7{10}+\frac{9(r-1)}{128}.
\end{equation}

\subsection{Restoring the original mass}

In this section take $\kappa=1/2$, $0<\xi\le1/4$.
For degree $m$ put
\begin{align}
 b&=\log\frac{(m+1)(1+\xi)}{8\xi},\qquad
 U^2=(1+\xi)\e^{\xi b},\qquad C_-=C_m^-(\xi,1/2),\label{eq:cut}\\
 p_m(-x/\xi-b)&=\sum_{i=0}^m c_iL_i(x),\qquad c=c_m,\qquad
 b_0(c)=\frac1\delta\log\frac{m!}{2\xi^{m+1}c}.           \label{eq:restore}
\end{align}
Here $b>0$ and $u=\xi/(1+\xi)$ in \eqref{eq:halfmass}.
In particular
\begin{equation}\label{eq:twocoeffs}
   \sum c_i^2\le U^2,\qquad c\ge C_-,\qquad
   -\xi S_m=m(m+\xi b+c_{m-1}/c).
\end{equation}
The last identity follows by comparing the top two
coefficients, since the sum of the roots in $x$
is $m^2+mc_{m-1}/c$.

To restore the original degree $m$ polynomial of
target one use $x_{\rm old}=y+b_0(c)$ and multiply
$p_m(y)$ by $\e^{-sb_0(c)}$. Indeed the mass
$C\e^{-b_0(c)}$ must equal the new leading coefficient.
Returning all degrees by this translation,
\eqref{eq:gamma} and \eqref{eq:plus1} give
\begin{align}
 \xi\Gamma_{m,r}
   &=(m+1)\xi b_0(c)+\xi S_m-m-r-2s
            +\xi(sM_{m,+}+\delta M_{r,+}).              \label{eq:atroot}
\end{align}
For $r=0$ the same right side gives $\xi G_m$. By
\eqref{eq:tailmean} and $D_0^\circ=1$,
\begin{equation}\label{eq:Glower}
 \xi G_m\ge(m+1)\xi b_0(c)+\xi S_m-m-2s
                                   -\xi(sD_m^\circ+\delta).
\end{equation}

\subsection{A trace bound in degrees at least four}

The polynomial $p_m$ is orthogonal to all lower degrees
under $\dd\omega=\e^{\xi y}w(v)\dd y$, by its mean
equations. In particular the trace of multiplication by
$y$ compressed to degrees below $m$ equals $S_m$, by the
three-term recurrence. Equivalently, evaluation at
each root is an eigenvector of the transpose since the
discarded term is a multiple of $p_m$. We claim
\begin{equation}\label{eq:trace}
        \xi S_m\ge-(1+\xi)m^2-m\xi b .
\end{equation}
Indeed write $K_m(y)$ for the sum of squares of an
orthonormal basis of degrees below $m$. Then
$-S_m-mb\le\int(-y-b)_+K_m(y)\dd\omega$. The sum
of squares is the squared norm of point evaluation.
It increases when the measure is restricted to
$y\le-b$ and decreased further to
$\e^{\xi y}\dd y/(2(1+\xi))$, by \eqref{eq:halfmass}.
In the outer integral bound $\dd\omega$ above by
$\e^{\xi y}\dd y/2$. On setting $x=-\xi(y+b)$ this
gives the factor $1+\xi$ times the trace for $x$
with Laguerre weight, divided by $\xi$. The latter
trace is $\sum_{i<m}(2i+1)=m^2$. This is the argument
of \cite[Section~26]{PoulyExtreme} at the cutoff
\eqref{eq:cut}.

At $\xi=1/4$, $m=4+z$, $z\ge0$, we have
\begin{align*}
 b&\le 8/7+z/5,&
 D_m^\circ&\le9/5+7z/20,\\
 \log(2\cdot4^m m!)&\ge47/5+299z/100,&
 \tfrac12\log(5/4)&\le9/80 .
\end{align*}
Use the two tangent lines at $m=4$ for the first row
and $\log(4(m+1))\ge\log20$ for the factorial.
In \eqref{eq:Glower} replace $c$ by $U$, with
$\log U=b/8+\tfrac12\log(5/4)$, and apply
\eqref{eq:trace}. Subtract the right side of
\eqref{eq:testquarter} with $r=(m+1)/2$. The resulting
lower bound is
\[
             203z^2/300+20989z/5376+3663/8960>0.
\]

\subsection{The two smallest degrees}

For $v\ge0$ we have
\begin{equation}\label{eq:tangent5}
                   g(v)\ge3v/4-5/2 .
\end{equation}
In fact $g(v)\ge2f_0(v)-v$, and the tangent line
to $f_0$ at $5$ is $\mu(5)v-h(5)$ with
$\mu(5)>7/8$ and $h(5)<5/4$. For example the
series through index 16, bounding the remainder by
twice the next term, give
$27.23<I_0(5)<27.25$ and $24.33<I_1(5)<24.34$.
Use also $\exp(13/4)<26$.

At $\xi=1/4$ let
\[
           B_i=\int_4^\infty \e^{-\delta y}
                                  L_i(-\xi(y+b))\dd y>0.
\]
The mass of $W_{m,+}$ above 4 is at most one. Using
\eqref{eq:tangent5} and $|p_m|\ge p_m$ gives
$\sum B_i c_i\le 2/3+(10/3)\e^{-4}$. Hence
\[
 c_{m-1}\le H-cB_m/B_{m-1},\qquad
 H=\frac{2/3+(10/3)\e^{-4}
            +\sqrt{U^2-C_-^2}\sqrt{\sum_{i=0}^{m-2}B_i^2}}{B_{m-1}} .
\]
In \eqref{eq:Glower} substitute
$\xi S_m\ge-m(m+\xi b+H/c-B_m/B_{m-1})$.
The resulting lower bound is concave in $\log c$,
since the two variable terms are
$-(m+1)(\xi/\delta)\log c-mH/c$. It suffices to use
$c=C_-$ and $c=U$. The bounds on $\xi G_m$ at these
endpoints are respectively greater than $3.06,3.37$
for $m=2$ and $6.91,7.49$ for $m=3$. We give the
arithmetic for these integrals in
Section~\ref{sec:certificate}. This proves
\eqref{eq:testquarter} also in these cases.

\subsection{An earlier test for large degrees}

When $m\ge64$, take $\xi=1/10$. At $64$ and then
by the derivatives we have
$b\le0.08m$, $D_m^\circ\le0.11m$, $\log U\le0.005m$.
Then $\xi b_0(U)\ge1.21m$ by
$\log(m!)\ge m(\log m-1)$ and $\log640>6.46$.
Equations \eqref{eq:Glower} and \eqref{eq:trace}
give $\xi G_m>0.1m^2$. At this point the two terms
subtracted in \eqref{eq:righttest}, multiplied by
$\xi$, sum to less than $m$ for $r\le(m+1)/2$.
This proves positivity from $11/20$ onwards in these
degrees. In all degrees we have proved positivity
from $5/8$ onwards.

\section{Using the distance left by the projection}\label{sec:residual}

We bound $\mathfrak U_r-\cD_r$ at $\kappa=1/2$.
First work at the smaller value
$\kappa=\kappa_r=1/(4(r+1))$. This puts $u=1/16$
in \eqref{eq:halfmass} at $b=0$.

\subsection{The part with positive coordinate}

For $v\ge0$ we claim
\begin{equation}\label{eq:entropy}
                          g(v)\ge h(v)^2/2 .
\end{equation}
Set $a=a(v)$ and $b_1=v^2\mu'(v)=v^2-a^2-a$.
We have $0<b_1\le a$ at $v>0$ by the decrease of
$\mu(v)/v$. Also $va'=a+b_1$ and
$vb_1'=a+b_1-2ab_1$. For $F=(2+a)b_1-2a$ this gives
\[
                    vF'=(a-b_1)^2-2a^2 b_1 .
\]
Wherever $F>0$ we have $0\le a-b_1<ab_1/2$ and
$a-b_1\le a$, so $F'<0$. Since $F(0)=0$, this
proves $F\le0$. With $h\le a/2$ it implies
$b_1(1+h)\le a$. Now $vh'=b_1$ and $vg'=a-b_1$.
Thus $g-h^2/2$ is increasing from zero.

For $\theta>0$, completing the square in $h$ gives
\begin{align*}
 (\xi y+\theta)^2 h-\theta^2 a/2
 &\le(2\theta\xi y+\xi^2y^2)h-\theta^2h^2/4\\
 &\le (2\xi y+\xi^2y^2/\theta)^2.
\end{align*}
Integrating on $y>0$ gives
\begin{align}
 \int_0^\infty(\xi y+\theta)^2\dd\nu_r
  &\le \frac{\theta^2}{2}\PP_r(y>0)
     +\frac{8\xi^3}{\kappa}
             (1+3\xi/\theta+3\xi^2/\theta^2).          \label{eq:posbound}
\end{align}

\subsection{The part with negative coordinate}

Here $v^2\le U_0^2\le8/15$ by \eqref{eq:halfmass}.
From \eqref{eq:Besscompare} we have
$w(v)\ge1/2-v^2/16$ and $w'(v)\ge-v/8$, so
$\mu'(v)\ge1/2-3v^2/16\ge2/5$. Write
\[
   p_r(-x/\xi)=\sum_{i=0}^r c_i L_i(x),\qquad
                    c=c_r=r!p_r^\natural/\xi^r .
\]
Restricting the integral in \eqref{eq:monicres}
to $y\le0$ and then minimizing for Laguerre weight,
\begin{equation}\label{eq:subres}
      \cD_r\ge \frac{\xi^2(p_r^\natural)^2}{C}\,
          \frac{2((r+1)!)^2}{5\xi^{2r+3}}
                =\frac85\,\frac{(r+1)^2c^2}{4\kappa}.
\end{equation}
This uses the minimum norm of a monic polynomial,
attained by $(-1)^{r+1}(r+1)!L_{r+1}$ in the
$x$ variable.

Let $J$ be the tridiagonal matrix of \eqref{eq:Lagmatrix}
on indices $0,\ldots,r$, and $E$ zero except for a one
in the last diagonal position. The squared Laguerre norm
of $(x-\theta)p_r(-x/\xi)$ has matrix
$(J-\theta I)^2+(r+1)^2E$ on the $c_i$, with the last
term from $L_{r+1}$. Choose
\begin{equation}\label{eq:theta}
 \theta=\begin{cases}
  5/3,\ 31/10,\ 93/20,\ 63/10,\ 8
                         &\text{for } r=1,2,3,4,5\text{ respectively},\\
  2r                     &\text{for }r\ge6.
 \end{cases}
\end{equation}
Then
\begin{equation}\label{eq:psd}
            2\theta J-J^2+\tfrac1{10}(r+1)^2E\succeq0 .
\end{equation}
For the five small matrices, the least pivots in ordinary
symmetric elimination in the displayed index order are
\[
       1/15,\quad 21/362,\quad 1326/128795,\quad
             818047/560174,\quad 42348/10055 .
\]
They can be checked by subtracting at each step the
outer product of the remaining part of the pivot column
divided by the pivot. For $r\ge6$ even the norm bound
by $\theta^2\sum c_i^2$ holds. Indeed the quadratic form
\[
   \int_0^\infty(x-2\theta)P(x)^2 x\e^{-x}\dd x
\]
is nonpositive for $\deg P\le r$. In the orthonormal
Laguerre basis of index one, multiplication by $x$
compressed to this space has diagonal $2i+2$ and
off-diagonal moduli $\sqrt{(i+1)(i+2)}$, by the
recurrence for $-L'_{i+1}/\sqrt{i+1}$.
The absolute row sums are at most $4r$. This proves
the assertion and hence \eqref{eq:psd}.

Since $h(v)\le a(v)/2\le v^2/4$, the negative part
of the integral in \eqref{eq:freesquare} is at most
the squared norm above divided by $4\kappa$.
By \eqref{eq:psd}, the excess over
$\theta^2\sum c_i^2/(4\kappa)$ is at most
$\tfrac{11}{10}(r+1)^2c^2/(4\kappa)$. Subtract
\eqref{eq:subres} and use
$w(v)\ge15/32$ on this half-line. We obtain
\begin{equation}\label{eq:negres}
   \int_{-\infty}^0(\xi y+\theta)^2\dd\nu_r-\cD_r
     \le\frac{8\theta^2}{15}\PP_r(y\le0)
                               -\frac{(r+1)^2c^2}{8\kappa}.
\end{equation}

\subsection{Returning to mass $1/(2\xi)$}

Combine \eqref{eq:posbound} and \eqref{eq:negres}
in \eqref{eq:freesquare}, and apply \eqref{eq:ctrial}.
The change $\kappa_r\to1/2$ adds $\log(2\kappa_r)$
to each mean by Section~\ref{sec:analytic}. The
variance terms, $T_r$ and $\cD_r$ are invariant.
At $\kappa=1/2$ we conclude that
$\mathfrak U_r-\cD_r\le\mathfrak B_r$, with
\begin{align}
 \mathfrak B_r={}&\frac{8\theta^2}{15}-2\delta\xi\theta
        +32(r+1)\xi^3(1+3\xi/\theta+3\xi^2/\theta^2)
                                                          \notag\\
       &+2\delta\xi^2\log(2\kappa_r)
             -\frac{(r+1)^2 C_r^-(\xi,\kappa_r)^2}{8\kappa_r}.
                                                       \label{eq:Br}
\end{align}
For the comparison at large $m$ we can drop both terms
of the second line.

\section{Two Fourier coefficients for large degrees}\label{sec:effective}

We prove $\mathfrak L_m>\mathfrak B_r$ for $m\ge64$
and $0<\xi\le1/10$. By Section~\ref{sec:endpoint}
this contains every possible zero in these degrees.
Work at $\kappa=1/2$ and use
\eqref{eq:cut}--\eqref{eq:twocoeffs}. The explicit bounds we need are
\begin{equation}\label{eq:largeaux}
 \xi b\le0.008m,\quad \log U\le0.005m,\quad
 D_m^\circ\le0.11m,\quad \log(U/C_-)\le0.03m .
\end{equation}
Here $\xi b$ increases with $\xi$ since its derivative
is $b-1/(1+\xi)>0$. Thus the first three bounds
follow as at the end of Section~\ref{sec:endpoint}.
For the fourth use
\[
 -\log C_-=-s\log(1-\xi)+\xi\log4+
   m\xi\log((1+\xi)/(1-\xi))
       \le 0.55\cdot0.106+0.139+0.0201m .
\]
We adapt the Fourier calculation of
\cite[Sections~29--30]{PoulyExtreme} to this cutoff,
retaining explicit constants.

\subsection{Excluding a distant root}

Write $P(x)=p_m(-x/\xi-b)$. Its squared Laguerre
norm is at most $U^2$ and its leading coefficient has
modulus $c/m!$. In $x$ the density of $W_m$ is bounded
both by $\e^{-\xi b-x}P(x)^2$ and by
$2\e^{\delta b+\delta x/\xi}|P(x)|$. We claim every
root of $P$ exceeds $-3m$.

Suppose $-\lambda$ is a root with $\lambda\ge3m$.
The Laguerre norm of $P(x)/(x+\lambda)$ is at most
$U/\lambda$. For $z\ge3m$ we have
\[
                 |P(-z)|\le U\sqrt{m+1}\,\e^{2\sqrt{mz}}
\]
by Cauchy's inequality and
$L_i(-z)\le\sum_{l\ge0}(mz)^l/(l!)^2\le\e^{2\sqrt{mz}}$
for $i\le m$. The quotient has the same bound divided
by $\lambda$. In the second bound for the density
at $x=-z$ use $\xi b\le0.008m$, $\delta/\xi\ge4.5$,
$2\sqrt{mz}\le1.16z$ and
$\log(2U\sqrt{m+1})\le0.05m$. This bounds the density
by $\e^{-2z}$ and the density divided by $|x+\lambda|$
by $\e^{-2z}/\lambda$.

On $x\ge0$ use the first density bound. The recurrence
\eqref{eq:Lagmatrix} gives
$\EE_m(x_+)\le(1+\xi)(4m+3)<5m$. Hence the interval
$[-3m,20m]$ has probability greater than $1/2$.
The expectation of $1/(x+\lambda)$ is strictly positive,
since its positive part contributes at least
$1/(2(\lambda+20m))$ and the negative part has integral
in modulus at most $\e^{-2\lambda}/(2\lambda)$.
This contradicts the root orthogonality of
Section~\ref{sec:analytic} under the linear change of
variable.

\subsection{The sum of the roots}

Let $\alpha$ be uniform on $[0,\pi]$, and put
\[
 X=2m(1+\cos\alpha),\qquad H=\log|P(X)|-X/2,\qquad
 H_0=\EE H,\quad H_1=\EE H\cos\alpha .
\]
For the roots $x_i$ of $P$ write $z_i=x_i/(2m)-1$
and $g_i=\operatorname{arcosh}\max(1,|z_i|)$. Then
\begin{align}
 H_0&=A_0+\sum_i g_i,\qquad
 A_0=\log(c/m!)+m\log m-m
              \ge\log c-1-\tfrac12\log m,\label{eq:cosmean}\\
 \sum_i x_i&=m^2-2mH_1+
                2m\sum_i\sgn(z_i)\sinh g_i .           \label{eq:cosfirst}
\end{align}
The inequality follows by trapezoidal integration of
the concave function $\log x$. For the identities,
factor $\cos\alpha-z_i$ as a product on the unit circle.
More explicitly, for $0<|a|\le1$ with
$z_i=(a+a^{-1})/2$ use
\[
 |\cos\alpha-z_i|=
       |1-a\e^{\ii\alpha}|\,|1-a\e^{-\ii\alpha}|/(2|a|).
\]
Taking logarithms and expanding gives mean
$\log m+g_i$ for $\log|X-x_i|$ and first cosine
integral $-\Re a$. At $|a|=1$ take the radial limit,
valid in $L^1$ by the integrable logarithm at a zero.
Here $\Re a=z_i$ for $|z_i|\le1$ and
$\Re a=\sgn(z_i)\e^{-g_i}$ otherwise. This proves
both formulas, including the contribution of $-X/2$.

For either weight $w=1,1+\cos\alpha$ of mean one,
the density of $X$ is $w/(2\pi m\sin\alpha)$.
Jensen's inequality applied to $\e^{2H}$ divided by
this density gives
\[
 \EE wH\le\log U+
       \tfrac12\EE w\log\frac{w}{2\pi m\sin\alpha}
                              \le\log U-\tfrac12\log m.
\]
Indeed $w\le2$, and $\EE w\log\sin\alpha=-\log2$
by symmetry and the double-angle identity. Thus
\[
 H_1+\tfrac32\sum_i g_i
   =\EE(1+\cos\alpha)H+\tfrac12 H_0-\tfrac32 A_0
   \le\tfrac32(1+\log(U/C_-)).
\]
For $z_i<-1$ the root bound gives $|z_i|\le5/2$,
so $g_i\le8/5$ and $\sinh g_i\le3g_i/2$ by convexity.
For $z_i>1$ the correction in \eqref{eq:cosfirst}
is positive. It follows that
\[
 -\xi S_m=\sum_i x_i+m\xi b
  \ge m^2-3m(1+\log(U/C_-))\ge0.86m^2 .
\]

\subsection{Comparing the two degrees}

By \eqref{eq:largeside}, \eqref{eq:tailmean}
and \eqref{eq:largeaux},
\[
   \mathfrak L_m\ge0.86m^2-0.1(m+0.1)0.11m
                        -0.2(m+0.55)(m+1.5)>0.63m^2.
\]
On the other hand \eqref{eq:Br} with $1\le\theta\le2r$
gives $\mathfrak B_r\le32r^2/15+0.045(r+1)<0.57m^2$
for $r\le(m+1)/2$. By \eqref{eq:boundgamma} this
proves strict positivity of the derivative of
$\delta\Gamma_{m,r}$ on this interval.

\section{The finite inequalities for the crossing}\label{sec:certificate}

We finish the comparison for $2\le m\le63$ and
$0<\xi\le1/4$. Work at $\kappa=1/2$ with
\eqref{eq:cut}--\eqref{eq:twocoeffs}. One can avoid
computing any optimizing polynomial or integrating a
Bessel function numerically.

\subsection{Two lower bounds}

Set
\[
  q=\lfloor(m+1)/2\rfloor,\qquad B=m+s+2\delta\xi,
  \qquad Z=\sqrt{(U/C_-)^2-1}.
\]
At a zero of $\Gamma_{m,r}$, $1\le r\le q$, we have
$\mathfrak L_m\ge\max(H_1,H_2)$, where
\begin{align}
 H_1&=m(m+\xi b-Z)-\xi(m+2\delta\xi)D_m^\circ+A_m,
                                                    \label{eq:Hi}\\
 H_2&=\Phi(\log U,-D_m^\circ),\notag\\
 \Phi(l,P)&=\frac{(m+1)\xi}{\delta}
    \big(\log(m!)-\log 2-(m+1)\log\xi-l\big) \notag\\
        &\hspace{18mm}-m-q-2s+\xi(BP-\delta D_q^\circ)+A_m .
                                                    \label{eq:Phi}
\end{align}
For $H_1$ use $c_{m-1}/c\ge-Z$ in \eqref{eq:twocoeffs},
then \eqref{eq:largeside} and \eqref{eq:tailmean}.
For $H_2$ eliminate $S_m$ using \eqref{eq:atroot}
at a zero. This gives
$\mathfrak L_m\ge\Phi(\log c,M_{m,+})$ since $r\le q$
and $D_r^\circ\le D_q^\circ$. Use $c\le U$ and again
\eqref{eq:tailmean}.

\subsection{Recovering a contribution on the right}

In degrees 2 and 3 a large $c$ forces an improvement
in the estimate on $M_{m,+}$. For $l>0$ let
\begin{align*}
 F_i&=\tfrac32\int_l^\infty(y-a_m)\e^{-\delta y}
                               L_i(-\xi(y+b))\dd y,\\
 W&=\Big(\sum_{i<m}F_i^2\Big)^{1/2},\qquad
            R_l=5(1+l-a_m)\e^{-l}.
\end{align*}
In \eqref{eq:tailmean} we discarded
$\EE_{m,+}(y-a_m)_+$. Retain its part above $l$ and
apply \eqref{eq:tangent5}. Cauchy's inequality and
\eqref{eq:twocoeffs} give
\[
       M_{m,+}\ge P(c)=-D_m^\circ+F_m c-W\sqrt{U^2-c^2}-R_l.
\]
The function $\Phi(\log c,P(c))$ is increasing on
$[C_-,U]$ provided that
\begin{equation}\label{eq:slopeH}
      F_m+\frac{W C_-}{\sqrt{U^2-C_-^2}}-
                         \frac{m+1}{\delta B C_-}\ge0 ,
\end{equation}
as is seen by differentiation. When this holds, add
\begin{equation}\label{eq:Hiii}
                H_3=\Phi(\log C_-,P(C_-))
\end{equation}
to the list of lower bounds. In particular we only
need lower bounds on $\mathfrak L_m$ at a zero.

\subsection{A reproducible interval calculation}

The following algorithm specifies the finite part of
the proof. All evaluations in a cell use closed intervals.
Use $\operatorname{lo}$ and $\operatorname{hi}$ for
their endpoints. For $\xi\in[0,1/4]$ set
$s=(1+\xi)/2$, $\delta=(1-\xi)/2$, and calculate
\begin{align*}
 \log C_j^-(\xi,\kappa)
    &=s\log((1-\xi)2\kappa)-2\xi\log 2
                 +j\xi\big(\log(1-\xi)-\log(1+\xi)\big),\\
 b&=\log(m+1)+\log(1+\xi)-3\log2-\log\xi,\\
 E&=\xi b,\qquad \log U=(\log(1+\xi)+E)/2 .
\end{align*}
On the cell touching zero only $E$ is needed in place
of $b$. Use $[0,\operatorname{hi}(E(1/1000))]$,
since $E'=b-1/(1+\xi)>0$ there and $E(0+)=0$.
One may replace the right endpoint $1/1000$ by its
upward rounding. Use $Z$ from the square root of
$[0,\operatorname{hi}(\exp(2(\log U-\log C_-))-1)]$.
For the other square root use
$\sqrt{\exp(2\log U)-\exp(2\log C_-)}$.
In \eqref{eq:Br} use $\exp(2\log C_r^-)$ for the square
and $2\delta=1-\xi$.

For the integrals in $F_i$ and in Section~\ref{sec:endpoint}
use the sum
\begin{equation}\label{eq:tailsum}
  \e^{-\delta l}\sum_{k=0}^i\binom ik\frac{\xi^k}{k!}
    \sum_{a=0}^k\binom ka(b+l)^{k-a}
                  \frac{a!}{\delta^{a+1}}\,V_a.
\end{equation}
Use $l=4$, $V_a=1$ for $B_i$ and
$V_a=l-a_m+(a+1)/\delta$ for $2F_i/3$. This follows
by expanding at $y=l$. For the two endpoint tests at
$\xi=1/4$ one may use $b=\log(5(m+1)/8)$.

\begin{enumerate}[label=\arabic*.]
\item For each integer $m$ from 2 to 63 and each
$i=0,\ldots,249$ set $\xi=[i,i+1]/1000$.
Form $q$ and the upper bound
$U_{\rm cell}=\max_{1\le r\le q}\operatorname{hi}(\mathfrak B_r)$
from \eqref{eq:theta} and \eqref{eq:Br}.
\item Start a list with $\operatorname{lo}(H_1)$ from
\eqref{eq:Hi}. For $i\ge1$ append $\operatorname{lo}(H_2)$.
\item For $m=2,3$ and $i\ge125$ use $l=7$, except
that $l=13$ for $m=3$ and $i\ge170$. Check that the
lower endpoint in \eqref{eq:slopeH} exceeds 4. Append
$\operatorname{lo}(H_3)$ from \eqref{eq:Hiii}.
\item Subtract $U_{\rm cell}$ from the largest entry
of the list and take the minimum in each row below.
\end{enumerate}

The resulting strict lower bounds for the differences
are given in the last column.
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
$m$ & Cells & Lower bound\\
\midrule
2 &250&0.71\\
3 &250&0.19\\
4--5&500&3.43\\
6--9&1000&11.10\\
10--19&2500&9.99\\
20--39&5000&81.59\\
40--63&6000&415.11\\
\bottomrule
\end{tabular}
\end{center}

Here are details of the rounding, to allow verification
with integers alone. Use endpoints in $2^{-70}\mathbb Z$,
rounding each rational input and operation outwards.
Multiply intervals using the four endpoint products,
divide by a positive interval using the reciprocal and
multiply, and use repeated squaring for nonnegative
integer powers. Division by a positive integer may be
done directly. For square roots take the integer square
root of the numerator in these units times $2^{70}$,
adding one to the upper result. Logarithms and
exponentials need only be evaluated at endpoints.

For $\log x$ extract a power of two leaving $1\le z\le2$,
and put $u=(z-1)/(z+1)$. Use
$2u\sum_{j=0}^{25}u^{2j}/(2j+1)$ by Horner's rule,
also for $\log2$. Add $[0,2^{-70}]$, since the remainder
is at most $2\cdot3^{-53}/(53(1-1/9))$.
For $\exp x$ use a reciprocal if $x<0$ and otherwise
divide by $2^k$ to put the argument in $[0,1)$ with
$k$ minimal. Sum through degree 24 by starting at one
and iterating $v\gets1+(x/2^k)v/j$ for $j=24,\ldots,1$.
Add $[0,2^{-70}]$, using $3/25!<2^{-70}$, then
square $k$ times. The same arithmetic in
\eqref{eq:Glower} with the substitution for $\xi S_m$
after \eqref{eq:tangent5} gives the four endpoint
bounds used there.

The regular grid has $15500$ cells. A single process
using Python 3.12 with arbitrary precision integers took
about seven seconds and less than 25 MiB of resident memory
for this calculation, the endpoint and matrix checks, and
a further check with an adaptive subdivision. No floating
point evaluations or precomputed tables are required.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:crossing}]
By \eqref{eq:nearhalf} and Section~\ref{sec:endpoint}
there is at least one zero. Every zero has
$(\delta\Gamma_{m,r})'>0$ by \eqref{eq:boundgamma},
Section~\ref{sec:effective} and the finite comparison.
Thus every zero crosses from negative to positive,
and there can be only one.
\end{proof}

\section{How far the crossing moves in large degrees}\label{sec:orders}

Here $m$ tends to infinity in the constants alone,
with $1\le r\le(m+1)/2$. We prove the second equivalent
of \eqref{eq:largezero}. Take $0<\xi\le1/2$. For
comparison with \cite[Sections~25 and 31]{PoulyExtreme}
use the mass
\[
    C_0=\int_\R\e^{-\delta y}\mu(\e^{sy})\dd y
                    \asymp \xi^{-1}
\]
of the constant polynomial one. This estimate follows
from $\mu(v)\asymp\min(v,1)$ and $\delta\ge1/4$.
The same bounds with weight $y^2$ give
$V_0\ll\xi^{-2}$. Thus in Section~\ref{sec:common}
we take $\kappa=\xi C_0\asymp1$.

\subsection{Both tails after cancellation}

Uniformly for $j\ge0$ we have
\begin{equation}\label{eq:plusbounds}
            \EE_{j,+} y^2\ll(j+1+\log(1/\xi))^2 .
\end{equation}
Indeed the negative tail satisfies
$\PP_{j,+}(y<-b)\ll(j+1)^2\e^{-b}$ for
$b\ge C_1\log(j+2)$ by \eqref{eq:tailplus}.
Write $p=p_j$ in these coordinates.
For the positive tail, the decrease of $\mu(v)/v$
in Section~\ref{sec:analytic} gives $\mu'(v)\le\mu(v)/v$
for $v>0$. The Bessel equation then gives
$1-\mu(v)^2\le2\mu(v)/v$, hence
$v\mu(v)\ge\sqrt{1+v^2}-1\ge v-1$. Thus
$\int_0^\infty\e^{-\delta y}|p(y)|\dd y\le C_0+1$.
On $[0,j+1]$ the supremum of $|p|$ is at most
$C_2(j+1)\e^{\delta(j+1)}C_0$ by Markov's polynomial
inequality, integrating where the modulus stays above
half its maximum as in \cite[Section~29]{PoulyExtreme}.
Interpolate at $0,1,\ldots,j$. For $y\ge j+1$
the additional factor to bound $|p(y)|$ by the
preceding supremum is at most $(2y)^j/j!$ by the
Lagrange formula. Consequently the density of $W_j$
is $O(\e^{-y/8})$ for $y\ge C_3(j+1)$ with $C_3$
sufficiently large. The density for $W_{j,+}$
is at most $1/\xi$ times this, giving the logarithmic
term in \eqref{eq:plusbounds}. This proves the bound.

\subsection{Position and derivative of the crossing}

By \eqref{eq:G} and \eqref{eq:plus1} we have, uniformly,
\begin{equation}\label{eq:correction}
           \Gamma_{m,r}=G_m-r/\xi
                         +O(r+1+\log(1/\xi)).
\end{equation}
Use $G_m$ at its original mass as always. The term
$r/\xi$ dominates the error as $\xi\to0$ uniformly
for $r\ge1$. By \cite[Sections~26 and 31]{PoulyExtreme}
the unique zero $s_m^0$ of $G_m$ has
$2s_m^0-1\sim1/(2\log m)$, and $\delta G_m$ increases.
Hence for large $m$ we have $\Gamma_{m,r}<0$ up to
and including $s_m^0$. At
$\xi=(1+\epsilon_0)/(2\log m)$ for fixed $\epsilon_0>0$
we have $\delta G_m\gg_{\epsilon_0}m^2\log m$ by
\cite[(31.4)]{PoulyExtreme}. The correction in replacing
$\delta\Gamma_{m,r}$ by $\delta G_m$ at this point
is $O(m\log m)$. Hence by Theorem~\ref{thm:crossing}
the zero lies between the two test points. Since
$\epsilon_0$ is arbitrary, we have
$\xi\sim1/(2\log m)$ throughout the segment joining
$s_m^0$ and $s_{m,r}$.

Consider any sequence on this segment, and take $j=m$.
For the roots in coordinates $-\xi y/j$,
\cite[(31.1)]{PoulyExtreme} gives the mean
$\pi\xi\cot(\pi\xi)+O((\log j)/j)$, applicable since
$1/j\le\xi\le1/2$. Hence $S_j\sim-j^2/\xi$.
From \eqref{eq:plus1} and \eqref{eq:plusbounds},
\[
 M_j\sim-2j/\xi,\quad R_j\sim j^2/\xi,\quad
                    \EE_{j,+}(y-M_j)^2\sim4j^2/\xi^2.
\]
Now \eqref{eq:plus2} gives $V_j\sim2j^2/\xi^2$ and
thus $T_j\sim j^2/\xi^2$.
The derivative formula for $\delta G_m$ in the proof
of Proposition~\ref{prop:speed} gives
$(\delta G_m)'\sim m^2/\xi^2$ throughout the segment
using $V_0\ll\xi^{-2}$.
At $s_{m,r}$, \eqref{eq:correction} gives
$\delta G_m\sim\delta r/\xi$. The mean value theorem
therefore yields $s_{m,r}-s_m^0\sim r/(4m^2\log m)$,
as claimed in \eqref{eq:largezero}.

\section*{AI assistance and verification}

OpenAI Codex (GPT-6) developed the arguments, searched
the literature, wrote and reviewed the manuscript and
prepared the files. No part has been verified and understood
by a human reader. Lean 4.36.0 with Mathlib checked the
coefficient gap for a formal exponential, the triangular
matrix determinant and its cancellation with the first
coefficient after the gap, algebraic inequalities for
the centred cubic moment, the polynomial certificate
and two-square comparison in Section~\ref{sec:second},
algebraic steps of the projection comparison given the
integral identities, and the two differential comparisons
leading to \eqref{eq:entropy} given the derivative
formulas and basic sign conditions. It also checked
the completion of the square, conversions of moments
and the polynomial estimate for \eqref{eq:testquarter}
in degree at least four. For Lemma~\ref{lem:submersion}
it checked the reduction from a separating functional
to a nonzero polynomial $Q$ of degree at most $r-2$
satisfying the cleared form of \eqref{eq:resnewton},
with the rigidity implication of the pushforward
argument assumed in the final surjectivity statement.
The finite elimination for
$d_{2,3}$ was checked separately with exact polynomial
arithmetic.

The proof of Theorem~\ref{thm:crossing} in degrees
2 to 63 uses the integer interval calculation specified
in Section~\ref{sec:certificate}. A second implementation
with Arb \cite{ArbFJ} at 140 bits, mesh $1/4096$ and integration by
parts for \eqref{eq:tailsum} also gave strictly positive
margins. These calculations have not been verified by
Lean. Numerical checks used local models of the
Hermite gaps, chart integrals and low-degree Bessel
optimizations. The tests included the velocity for
opposite Hermite roots by differentiation with a
Lagrange multiplier, and the first two displacements
by solving both perturbed optimizations together
on a truncated integration range. The analytic estimates, transfers to
height, asymptotic counts and distributional limits
are written proofs and have not been formalized.

\phantomsection

\end{document}